\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}

\usepackage{amsmath, amsthm, amsfonts, amssymb}
\allowdisplaybreaks[4]
\usepackage{booktabs}
\usepackage{url}
\usepackage{graphicx}
\usepackage{enumitem}

\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{23,57,83}
\definecolor{sea}{RGB}{0,111,119}
\definecolor{rust}{RGB}{179,68,27}
\definecolor{slate}{RGB}{81,98,110}
\tikzset{paper/.style={font=\small,draw=ink,text=ink,line cap=round,line join=round,>={Stealth[length=4pt,width=4pt]}},
client/.style={circle,fill=ink,draw=white,line width=.35pt,inner sep=0pt,minimum size=5pt},
site/.style={rectangle,draw=ink,line width=.85pt,fill=white,minimum size=6.5pt,inner sep=0pt},
guide/.style={dashed,draw=slate,thin},axis/.style={draw=slate,thin,->}}
\usepackage[
    hypertexnames=false,
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
]{hyperref}

\colorlet{navy}{ink}
\colorlet{amber}{rust}
\definecolor{pale}{RGB}{227,243,240}
\definecolor{meadow}{RGB}{217,239,235}
\definecolor{sand}{RGB}{252,235,215}
\definecolor{mist}{RGB}{230,238,249}
\tikzset{ball/.style={draw=sea,line width=.8pt,fill=meadow},outer/.style={draw=slate,densely dashed,line width=.65pt},optcenter/.style={draw=ink,fill=white,line width=1pt,rectangle,inner sep=2.35pt},selected/.style={draw=rust,fill=rust,rectangle,inner sep=2.4pt},lost/.style={draw=rust,line width=1pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\opt}{\mathrm{OPT}}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\eps}{\epsilon}
\setlist{leftmargin=1.8em,itemsep=2pt,topsep=4pt,parsep=0pt}
\usepackage{array,microtype}
\newcommand{\E}{\mathbb E}

\newcommand{\poly}{\mathrm{poly}}
\newcommand{\cost}{\mathrm{cost}}
\newcommand{\one}{\mathbf 1}
\newcommand{\diam}{\mathrm{diam}}

\newcommand{\polylog}{\mathrm{polylog}}

\hypersetup{bookmarksnumbered=true}

\title{Tight Polynomial-Time Approximation for\\$k$-Median and $k$-Means with Outliers}

\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
In $k$-Median and $k$-Means with Outliers, we may open at most $k$ centers and discard at most $z$ points. We give deterministic polynomial-time $(1+2/e+\eps)$- and $(1+8/e+\eps)$-approximation algorithms for the two problems in general metrics, respectively. Both ratios are optimal up to $\eps$ even for the standard problems without outliers. In metrics of bounded doubling dimension, including fixed-dimensional Euclidean space, we obtain polynomial-time approximation schemes with near-linear running time for fixed dimension and accuracy.

The general metric algorithms have two steps. We first round the natural LP using a constant number of extra centers. We show that any algorithm with this guarantee can be used to meet the center bound with an arbitrarily small loss in our approximation ratios. In doubling metrics we use a related argument to reduce clustering with outliers to standard clustering. The reduction preserves near-linear running time and uses only distances in the original metric.
\end{abstract}

\paragraph{AI Disclosure and Collaboration}

This manuscript is contributed by Tianle Jiang. The proofs in this manuscript were developed primarily by GPT-6.3 Astra, using suggestions from the contributors as starting points. 

This manuscript intentionally does not have human authorship, and the contributor is organizing a collaboration with the goal of understanding the results and ultimately producing a high quality exposition within the next couple of months. 

\section{Introduction}
In the standard $k$-Median problem, we are given a set $X$ of $n$ points and a set $\F$ of candidate centers in a metric space. The goal is to open $k$ centers so as to minimize the sum of distances from the points to their nearest open centers. In $k$-Means we minimize the sum of squared distances instead. Both objectives are sensitive to outliers. For example, a small group of points sufficiently far away from all the other points can force an optimal solution to open a center exclusively for this group. In the variants with outliers, introduced by Charikar et al.~\cite{soda/CharikarKMN01}, we may discard up to $z$ points.

Given the centers, it is easy to find the outliers. We simply discard the $z$ points farthest from their nearest centers. Conversely, given the outliers, we are left with a standard clustering problem. The difficulty is that a small change to the set of centers can change which points we want to discard. Consider two groups of $z$ points each, very far apart, and suppose we can afford only one center for these two groups. Either group can be kept at very little cost, but keeping even one point from each group may be arbitrarily expensive. In particular, two good solutions can disagree on the entire set of outliers.

How much does this additional choice affect the approximability of $k$-Median and $k$-Means? We study this question in general metrics, where the standard problems are hard to approximate within certain constants, and in metrics of bounded doubling dimension, where both standard problems admit polynomial-time approximation schemes (PTASs). We require every solution to open at most $k$ centers and discard at most $z$ points, including when the algorithm is randomized.

\subsection{Our Results}
Write $m=n-z$ and $N=n+|\F|$. For $a=1$ in $k$-Median and $a=2$ in $k$-Means, let
\[
 \opt(k)=\min_{\substack{S\subseteq\F,\ |S|\le k\\ I\subseteq X,\ |I|=m}}
             \sum_{x\in I} d(x,S)^a ,
 \qquad d(x,S)=\min_{v\in S}d(x,v).
\]
We refer to points as demands and candidate centers as sites. We call the points in $I$ the \emph{inliers}. We also say that $S$ serves the points in $I$.

\begin{theorem}\label{th:metric}
For every fixed $\eps>0$, there are deterministic polynomial-time $(1+2/e+\eps)$- and $(1+8/e+\eps)$-approximation algorithms for metric $k$-Median and $k$-Means with Outliers, respectively.
\end{theorem}

Even for $z=0$, improving either constant by any fixed amount is NP-hard~\cite{stoc/JainMS02,siamcomp/AhmadianNSW20,icalp/Cohen-AddadG0LL19}. For the standard problems these ratios have recently been obtained for $k$-Median by OpenAI~\cite{OpenAI26} and reported for $k$-Means by Zhu~\cite{Zhu26}. With outliers, Krishnaswamy, Li and Sandeep~\cite{stoc/KrishnaswamyLS18} gave approximation ratios of $7.081+\eps$ and $53.002+\eps$, respectively. Gupta, Moseley and Zhou~\cite{mp/GuptaMZ25} reported a $(6.994+\eps)$-approximation for $k$-Median. Jiang~\cite{Jiang26} gave a combinatorial $(9+\eps)$-approximation for $k$-Means. Agrawal et al.~\cite{Agrawal23} obtained the ratios of Theorem~\ref{th:metric} in fixed-parameter time with parameters $k,z$ and $\eps$. In our result both $k$ and $z$ may grow with the input.

Recall that a metric has doubling dimension at most $d_0$ if every ball can be covered by $2^{d_0}$ balls of half the radius. For example, the doubling dimension of Euclidean space $\mathbb R^d$ is $O(d)$.

\begin{theorem}\label{thm:main}
For every $0<\eps\le1$, $k$-Median and $k$-Means with Outliers admit $(1+\eps)$-approximation algorithms with the following running times.
\begin{enumerate}
\item For doubling dimension $d_0\ge1$, the expected time is $2^{(2/\eps)^{O(d_0^2)}}N\log^{O(1)}(2N)$ with success probability at least $3/4$. There is also a deterministic algorithm running in $2^{(2d_0/\eps)^{O(d_0)}}$ times a polynomial in the input length.
\item In Euclidean space $\mathbb R^d$, both bounds hold with supplied or freely placed centers. In addition, there is a deterministic algorithm using $N(2\log(2N)/\eps)^{(2d/\eps)^{O(d)}}$ arithmetic operations.
\end{enumerate}
\end{theorem}

Here the near-linear bounds count distance queries and arithmetic operations on indexed locations, and $N=n$ for freely placed centers. For fixed $d$ and $\eps$, the first bound has a universal exponent on $\log N$, whereas the last bound is deterministic. In Euclidean space of arbitrary dimension the optimal polynomial-time approximation ratios remain open even for the standard problems.

For standard clustering, local search gives approximation schemes in doubling metrics~\cite{FRS}, and Cohen-Addad, Feldmann and Saulpic~\cite{CAFS} obtained near-linear running times. With outliers, Friggstad et al.~\cite{FKRS} allow $(1+\eps)k$ centers. They also show that local search with bounded exchanges can have unbounded locality gap when both limits must be respected, even in Euclidean space. Cohen-Addad et al.~\cite{CAFS,CKSS} keep the center bound but allow additional outliers. Theorem~\ref{thm:main} enforces both limits.

\subsection{Two Reductions and the LP Rounding}
How much do we gain if we allow a few more centers? Following Li and Svensson~\cite{LiS16}, we call an algorithm an \emph{$h$-additive $\alpha$-approximation} if, for every opening bound $K$, it opens at most $K+h$ centers and achieves cost at most $\alpha\opt(K)$. We also require it to serve at least $m$ demands in every solution. We refer to such an algorithm as a pseudo-approximation when $h$ is a constant. We always take $\opt(K)$ with the same demands, sites and outlier bound.

\paragraph{From a pseudo-approximation to an approximation.}
Li and Svensson showed that for ordinary $k$-Median a pseudo-approximation gives an $(\alpha+\eps)$-approximation. With outliers, closing just one center can change which demands should be kept. Our first result gives a reduction that allows the entire set of inliers to change.

\begin{theorem}[From pseudo-approximation to approximation]\label{th:transfer}
Fix $a\in\{1,2\}$, $\alpha\ge1$ and a nonnegative integer $h$, all constant. Given a polynomial-time $h$-additive $\alpha$-approximation, for every fixed $0<\eps\le1$ one can open at most $k$ centers and serve at least $m$ demands in polynomial time with approximation ratio
\[
 \max\{\alpha,(1+2^a)/2\}+\eps .
\]
The reduction makes at most one call to the given algorithm and is otherwise deterministic. When every outcome satisfies the count bounds, a cost guarantee in expectation yields the stated bound in expectation. For $z=0$ the ratio is $\alpha+\eps$. For $h\ge1$ the time beyond the call is $(n+|\F|)^{O_\alpha(h/\eps^{a+1})}$ up to polynomial factors in the encoding length.
\end{theorem}

The thresholds $3/2$ and $5/2$ are both below the corresponding hardness thresholds, even when a constant number of extra centers is allowed. Thus the reduction preserves every approximation factor at or above those hardness thresholds up to $\eps$. It uses only the cost and feasibility guarantees of the given algorithm. For example, applying even the elementary version of the reduction to the pseudo-approximation of Gupta et al.~\cite{mp/GuptaMZ25} gives $6.387+\eps$ in expectation for $k$-Median with Outliers (Corollary~\ref{cor:gmz}).

\paragraph{A pseudo-approximation from the natural LP.}
Let $y_i$ denote the extent to which site $i$ is open and $x_{ij}$ the amount of demand $j$ assigned to $i$. The natural relaxation is
\begin{align}
 \min\quad &\sum_{i\in\F,j\in X}d(i,j)^a x_{ij}\notag\\
 \text{subject to}\quad &\sum_i y_i\le k,\qquad \sum_{i,j}x_{ij}\ge m,\qquad \sum_i x_{ij}\le1\quad(j\in X),\label{eq:basiclp}\\
 &0\le x_{ij}\le y_i\le1\quad(i\in\F,\ j\in X).\notag
\end{align}
Our second result bounds the cost directly in terms of this LP.

\begin{theorem}[Rounding partial assignments]\label{th:pseudo}
For every fixed $0<\eps\le1$, given a feasible solution to~\eqref{eq:basiclp} of cost $V$, there is a deterministic polynomial-time algorithm opening at most $k+O_\eps(1)$ centers and serving at least $m$ demands at cost at most
\[
 \left(1+\frac{3^a-1}{e}+\eps\right)V .
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:metric} from Theorems~\ref{th:transfer} and~\ref{th:pseudo}]
For any $K$, solve~\eqref{eq:basiclp} with opening bound $K$ and apply Theorem~\ref{th:pseudo} with accuracy $\eps/2$. The LP value is at most $\opt(K)$. We thus have a pseudo-approximation with $\alpha=1+(3^a-1)/e+\eps/2$. Since $3/2<1+2/e$ and $5/2<1+8/e$, Theorem~\ref{th:transfer} with accuracy $\eps/2$ gives ratio $\alpha+\eps/2$.
\end{proof}

\paragraph{Why the extra centers matter for the LP.}
Take $k=1$ and two sites far apart. Place $m-1$ demands at the first site and $M=m^2$ demands at distance one from the second. Open the second site with probability $p=1/(M-m+1)$ and otherwise open the first. Serve the local group at the chosen site. This gives
\[
 \E[\text{service}]=(m-1)+p(M-m+1)=m,\qquad \E[\cost]=pM=1+o(1).
\]
The marginals are feasible for~\eqref{eq:basiclp}. Yet the cheapest single site serving $m$ demands costs $m$ for sufficiently large separation. This example also shows the limitation of enforcing service in expectation. Every outcome opens one site, but only the expensive outcome serves enough demands. Theorem~\ref{th:pseudo} gives one solution meeting the service requirement. Theorem~\ref{th:transfer} compares the final cost with the integral optimum.

\paragraph{A reduction to standard clustering.}
The geometric algorithm can also use an arbitrary approximation algorithm as a subroutine. Here the input to a call consists of a subset of the points, a set of candidate centers, and an upper bound on the number of centers. The subroutine must serve every point in the call.
\begin{theorem}[Reduction in doubling metrics]\label{thm:overview}
For fixed $d_0$ and any constant $\alpha\ge1$, a standard $\alpha$-approximation gives an $(\alpha+\eps)$-approximation with outliers. The reduction can take either of two forms.
\begin{enumerate}
\item A deterministic polynomial-time reduction retains the entire candidate set in every call.
\item A randomized reduction succeeds with probability at least $3/4$ and uses subsets of both points and candidate centers. Its total input size over all calls and additional expected work are at most $2^{(2d_0\alpha/\eps)^{O(d_0)}}\widetilde O(N)$.
\end{enumerate}
Both use the original distances. The notation $\widetilde O$ suppresses powers of $\log(2N)$ with absolute exponents.
\end{theorem}
Theorems~\ref{thm:ordinary} and~\ref{thm:fast} give the quantitative statements. These statements use candidate sets specified separately from the demands. Section~\ref{sec:continuous} also gives a reduction for freely placed Euclidean centers and quantifies the cost of repeating the full candidate list. The second form preserves near-linear time for fixed dimension and accuracy. For a deterministic oracle, Section~\ref{sec:continuous} removes the probability of error from this reduction, and in Euclidean space makes it deterministic. The first form is useful if the candidate set must stay fixed. In comparing the two near-linear schemes, the black-box reduction has a universal power of $\log N$ outside the oracle, while the deterministic Euclidean scheme allows that power to depend on $d$ and $\eps$.

\subsection{Proof Overview}\label{sec:overview}
The following observation is useful in both settings. Suppose we close a center serving $q$ points. If a second center is at distance $r$, we can reassign each of these points at an additional distance of at most $r$. With outliers there is another possibility. If we can serve $q$ former outliers at distance at most $T$ from the surviving centers, we can discard the entire cluster, even when it is very far from all other clusters. Thus the cost of closing a center depends on both its nearest neighbor and the availability of replacements.

In a general metric we use this observation to remove a constant number of extra centers. In a doubling metric we use it to decide how many assignments we can afford to lose when partitioning the input. The optimal solution and the distances of its outliers are unknown in both cases. Section~\ref{sec:locate} shows how to guess a distance threshold $T$ which controls both the supply of replacements and the number of outliers that can look like inliers.

\paragraph{General metrics.}
We separate the problem into two steps. First we allow a constant number of extra centers when rounding the LP. We then remove this allowance by a reduction that can use any algorithm with the same guarantee. Both steps admit simpler analyses that already give a $(2+\eps)$-approximation for $k$-Median and a $(5+\eps)$-approximation for $k$-Means. The following table gives the factors before adding $\eps$, with $k$-Median listed first. The final ratio is the larger of the two entries in the corresponding row.
\begin{center}\small
\begin{tabular}{@{}lcc@{}}
\toprule
 & Reduction threshold & Rounding factor\\\midrule
Elementary bounds & $2,\ 4$ (Section~\ref{sec:remove-extra}) & $2,\ 5$ (Sections~\ref{sec:single}--\ref{sec:prepare-robust})\\[2pt]
Improved bounds & $3/2,\ 5/2$ (Section~\ref{sec:reservegain}) & $1+2/e,\ 1+8/e$ (Sections~\ref{sec:taper}--\ref{sec:comparison})\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{How to remove the extra centers.}
Suppose the rounding algorithm is allowed $h$ extra centers and $k>h$. Call it with opening bound $k-h$. Its solution is feasible and costs at most $\alpha\opt(k-h)$. This settles the case $\opt(k-h)\le(1+\eta)\opt(k)$ for a small constant $\eta$. In the other case, we construct a solution directly from the instance. We run both procedures and take the cheaper feasible solution. This explains why we take the maximum of the two factors.

Why should the second case be easier? Deleting any $h$ centers of an optimal solution must be expensive. A small cluster near another center could be merged cheaply. With outliers there is a second way to delete a cluster, even an isolated one. We can discard its inliers if we can serve the same number of former outliers cheaply at the surviving centers. Section~\ref{sec:remove-extra} uses both operations to show that almost every center has many demands nearby. We can then find a set of representatives containing a good approximation to each center.

There can also be arbitrarily many spurious representatives, since a dense group of outliers can look like a cluster. To handle them, reserve the balls of a few such representatives closest to the optimum and guess their nearest optimal centers. Assign the remaining demands to the cells of their nearest representatives. If the representative of a cell corresponds to an optimal center, we can serve the inliers of the cell there at little extra cost. Otherwise, we substitute demands from the reserved balls. They are close enough to their guessed centers that substitution costs at most twice the original distance, up to a small error.

Section~\ref{sec:reservegain} improves this last step. A demand far from its representative may be served cheaply by several possible centers. Let these centers compete for the saving over a replacement. Recovering half the possible saving suggests a cost factor $(1+2^a)/2$. The difficulty is deciding which demands should stay in their own cells and which should participate in this competition. We vary the distance cutoff between the two sets and analyze the cost of each demand averaged over cutoffs.

\paragraph{Rounding the LP.}
Consider a partially served demand. It uses $y$ units of fractional opening mass, receives $r$ units of service from sites already open, and leaves $u=1-y-r$ units unserved. Opening a site it uses allows us to serve it fully, gaining $u$. We also erase nearby fractional openings. When the new site lies outside the assignment, we may have to give up service on an erased copy.

Normalize the total rate at which sites erase a given copy to one. Let $w$ be the rate contributed by sites that would serve the demand fully. When one of the other sites is opened, split the erased assignment among the new site, the old site and omission in proportions $y-w$, $r$ and $u$, respectively. These add up to $1-w$. If $w=1$ no split is needed. Otherwise each unit of fractional service is lost at rate $(1-w)u/(1-w)=u$. The demand loses service at total rate $yu$. Direct openings occur at rate $y$ and gain $u$ each, so the two terms cancel. The cost of old service cancels for the same reason. Taking the nearest unit of fractional mass as the possible sources of an erasure gives the factors two and five in Section~\ref{sec:single}.

To enforce service in one solution, we make many proposals at once and leave only a constant number of choices undecided. We can now afford to open every site used by any remaining choice and average the assignments on these sites. Two direct hits to the same demand can recover the missing service only once. We compensate by retaining a small fraction of the proposed omissions. Section~\ref{sec:grid} does this on a fixed grid of fractional openings. Section~\ref{sec:prepare-robust} obtains this grid while preserving the total service.

For the tight factors, Section~\ref{sec:taper} changes the probabilities of erasure and retains cheap assignments on direct hits. The same calculation still accounts for the service. Section~\ref{sec:comparison} gives the common cost analysis for both powers. Appendix~\ref{sec:certificates} verifies the final scalar inequality by exact polynomial calculations.

\paragraph{A shared rounding lemma.}
Two cells may compete for the same demand, just as two simultaneous openings may both try to restore its service. In each case we bound the loss by a sum of products of probabilities. Lemma~\ref{lem:quadratic} lets us preserve a few linear equations while controlling this quadratic cost. It is the only lemma from the reduction used in the LP rounding.

\paragraph{How to partition the points without losing inliers.}
Suppose we partition the points and the candidate centers into regions, and require each point to use a center in its own region. Even if each optimal assignment is cut with very small probability, its cost after the cut can be arbitrarily large. Discarding just the points whose assignments are cut could violate the outlier bound. Opening a new center for each of them could violate the center bound.

We again consider the cost of closing optimal centers. Order the clusters by increasing $q\min\{r,T\}^a$. For some $h$ we can close a constant fraction of the first $h$ centers at small cost, while all remaining clusters satisfy
\[
 q\min\{r,T\}^a=\Omega_\eps\left(\frac{\opt(k)}{h+1}\right).
\]
This time $h$ can be arbitrarily large, so we cannot guess the centers individually. We use this inequality to construct a list of reference sites, as in the general-metric algorithm. The list can be much larger than $k$. What matters is that very few of the sites close to the optimum compete for the same optimal center.

If a demand loses its short connection to its reference site, move the demand there, charging the movement only if the demand is served. If a reference site loses its connection to a center, open the site in the comparison solution. A center chosen by just one site can move there. We use the openings saved by closing centers to pay for the remaining sites. When $h=0$, the bound on the expected number of extra openings is strictly below one. With constant probability we need none.

In a doubling metric we first disconnect different parts of one random partition. Within a part, a small net can identify which demands to serve. We use the net to order demands and let an ordinary clustering algorithm choose their centers. The charge for approximating the order is paid only by demands that enter the solution. This proves Theorem~\ref{thm:ordinary}, a reduction which keeps the original metric and all candidate sites.

\paragraph{Combining both counts in near-linear time.}
Within each part, the net predicts which demands are served and the reference sites predict how many centers are used. We prove a bound on the \emph{sum} of the errors in each prediction. Rounding the deviations gives short lists of ordinary calls.

One difficulty remains even with short lists. Combining two partial solutions requires allocating the openings and the service between them. At a fixed cost level we store the least number of openings for each possible service count. We allow interpolation along the lower convex envelope of this array, charging a constant number of openings for doing so. The array is then close enough to convex for the fast convolution algorithm of Bringmann and Cassis~\cite{BC}. A comparison solution can follow the ordinary entries throughout. If interpolation occurs, we use the extra openings charged at its first occurrence to make the eventual fractional choice integral. The key to rounding is to allow at most one expensive option per part. This is achieved by random restriction after a second, coarser discretization. The combination theorem itself works in arbitrary metrics.

Alternatively we can partition the metric at many scales and route the assignments through a small number of points, called portals, in each region. This gives the deterministic Euclidean scheme. The two approaches use the same bound on the cost of changing assignments (Theorem~\ref{thm:lift}) and the same interpolation argument for combining solutions.

\subsection{Related Work}
\paragraph{The reduction.}
Li and Svensson~\cite{LiS16} remove a constant additive violation for ordinary $k$-Median. Our division into cases uses the stability condition studied for ordinary median by Cohen-Addad et al.~\cite{CGLSS25}. The argument locating optimal centers builds on Jiang's analysis of large opening prices for $k$-Means with Outliers~\cite{Jiang26}. Here the gap between $\opt(k-h)$ and $\opt(k)$ takes the place of an opening price. A threshold on the distances of outliers controls both the number of spurious representatives close to the optimum and the supply of replacements. This lets us use an arbitrary pseudo-approximation, including one for which we have no information about the LP or dual variables used by the algorithm.

\paragraph{Rounding.}
Cohen-Addad et al.~\cite{CGLSS25} obtained $2+\eps$ for ordinary median by interpolating facility-location solutions and treating stable instances separately. We start from the nearest-unit rounding of Byrka et al.~\cite[Algorithm 1 and Corollaries 1.2--1.3]{corr/ByrkaGHLWW26}, which gives both ordinary factors in our first row. In particular, the three-edge path in~\eqref{eq:gridpath} and the constants in Lemma~\ref{lem:gridfirst} come from that argument. Later work on the ordinary problems gives $1.9999$ for median~\cite{Byrka2} and $4.9+\eps$ for means~\cite{Anand26}.

Our sharper rounding uses the grid, simultaneous proposals, tangent potential and tapered probabilities of~\cite[Sections 3--5]{OpenAI26}. The nearest-unit argument also uses the division into $y-w$ and $1-y$ in~\cite[Eq.~(5.24)]{OpenAI26}. Dividing the latter quantity between permanent service and omission lets us handle partial demands. The normalized comparison for median in Section~\ref{sec:comparison} is also available directly from~\cite[Theorem 4.1]{OpenAI26}. Our proof derives it together with the squared comparison. The last rounding of active assignments adapts the iterative rounding of Krishnaswamy, Li and Sandeep~\cite{stoc/KrishnaswamyLS18}.

For $k$-Means, we use the idea of choosing the taper strength separately from the coefficient in the potential, attributed to Zhu~\cite{Zhu26}. We give the full squared-distance calculation in Section~\ref{sec:comparison} and Appendix~\ref{sec:certificates}. Our contribution to this rounding framework is to handle partially served points while preserving the required total service in a single solution.

\paragraph{Doubling metrics.}
Moving points whose assignments are cut is related to the treatment of badly cut points and centers by Cohen-Addad et al.~\cite{CAFS}. We charge the distance moved only for points that are eventually served. The reference sites need not themselves form a feasible solution. This allows us to construct them before we know which points to keep, and without first obtaining a constant-factor approximation with outliers.

\subsection{Organization}
Sections~\ref{sec:remove-extra} and~\ref{sec:reservegain} prove the reduction for general metrics. Sections~\ref{sec:single}--\ref{sec:prepare-robust} give the simpler rounding and Sections~\ref{sec:taper} and~\ref{sec:comparison} improve the approximation ratios. The geometric results start in Section~\ref{sec:structure} and use only the observations about closing centers in Section~\ref{sec:remove-extra}. Sections~\ref{sec:ordinary}--\ref{sec:fastnets} reduce clustering with outliers to standard clustering, and Section~\ref{sec:applications} gives the direct approximation schemes.

\subsection{Preliminaries}
We use unit demands and assume $1\le k\le|\F|$ in the discrete problem. Co-located points have distinct labels. We may merge co-located candidate centers and decrease $k$ accordingly. If $m=0$ the empty solution suffices. We write $\B(v,r)$ for a closed ball of radius $r$ about $v$. Throughout, $0<\eps\le1$ suffices. For bit complexity we use rational distances or rational Euclidean coordinates. The polynomial exponent in Theorem~\ref{th:metric} may depend on $\eps$.
\paragraph{Hardness with extra centers.}
For completeness, consider the standard reduction from Maximum Coverage~\cite{Feige98,stoc/JainMS02,icalp/Cohen-AddadG0LL19}. Give each element a demand and each set a site. Use distance one on incidences, three on nonincidences and two between distinct members of the same side. Set $z=0$. If $k$ sets cover the universe, $\opt(k)=n$. In the other case, any $k$ sets cover at most a $1-1/e+\xi$ fraction for arbitrarily small fixed $\xi>0$.

Suppose $k+h$ sets cover a fraction $\gamma$. Choose a uniform $k$-subset of them. Each covered element has a witnessing set that survives with probability $k/(k+h)$. Thus in the second case
\begin{align*}
 \frac{k}{k+h}\gamma&\le 1-1/e+\xi,\\
 \frac{\cost}{n}=1+(3^a-1)(1-\gamma)
 &\ge 1+(3^a-1)\left(\frac1e-\xi-\frac hk\right).
\end{align*}
The same bound holds with fewer sets by padding with empty sets. For fixed $h$ the last loss vanishes as $k$ grows. Bounded values of $k$ can be handled by enumeration. This proves the stated hardness for pseudo-approximation, and hence also for ordinary approximation.

\section{From Pseudo-Approximation to Approximation}\label{sec:remove-extra}
We first prove a combinatorial version of Theorem~\ref{th:transfer}. This already suffices for the factors two and five and for the application to the rounding algorithm of Gupta et al.~\cite{mp/GuptaMZ25}. Section~\ref{sec:reservegain} improves the factors using the same representatives and the same supply of outliers.

\begin{theorem}\label{thm:remove-extra}
Under the hypotheses of Theorem~\ref{th:transfer}, one can achieve ratio $\max\{\alpha,2^a\}+\eps$ by one call to the pseudo-approximation and a deterministic combinatorial algorithm. For $z=0$ the ratio is $\alpha+\eps$.
\end{theorem}

\subsection{When Is It Expensive to Close Centers?}\label{sec:stable}
Let $P=\opt(k)$. For $h=0$ call the pseudo-approximation at $k$. For $k\le h$ enumerate all sets of at most $k$ sites. We can decide whether $P=0$ by taking the $k$ sites with the largest co-located populations, which are disjoint. Hence assume $k>h\ge1$ and $P>0$.

The following observation isolates the only case in which we need to do any work beyond calling the pseudo-approximation. We say that the instance satisfies the \emph{gap condition} for $h,\eta$ if
\begin{equation}\label{eq:gap}
 \opt(k-h)>(1+\eta)P .
\end{equation}
For $h=1$ this is the stability condition used in~\cite{CGLSS25}, with strict inequality.

\begin{lemma}\label{lem:gap-transfer}
Suppose that for every sufficiently small fixed $\eta>0$ we can find, in polynomial time, a solution opening at most $k$ centers and serving $m$ demands at cost at most $(\beta+O(\eta))P$ whenever~\eqref{eq:gap} holds. Then an $h$-additive $\alpha$-approximation gives a $(\max\{\alpha,\beta\}+\eps)$-approximation for every fixed $\eps>0$.
\end{lemma}
\begin{proof}
Call the pseudo-approximation at $k-h$, and run the algorithm for~\eqref{eq:gap} on the original instance. Keep the cheaper feasible answer, ignoring a failure of the latter algorithm. Both procedures can run without knowing $P$ or testing the gap. The first always opens at most $(k-h)+h=k$ centers and serves at least $m$ demands. Thus even with a cost guarantee in expectation we have
\[
 \E[\cost]\le
 \begin{cases}
 \alpha\opt(k-h)\le\alpha(1+\eta)P,&\opt(k-h)\le(1+\eta)P,\\
 (\beta+O(\eta))P,&\opt(k-h)>(1+\eta)P .
 \end{cases}
\]
Choose $\eta$ sufficiently small. For a deterministic pseudo-approximation the same calculation bounds the actual cost.
\end{proof}

\subsection{Locating the Optimal Centers}\label{sec:locate}
Assume~\eqref{eq:gap} for $0<\eta\le 10^{-3}$. We will find representatives, one close to each optimal center, together with possibly many others. We can afford to guess a constant number of exceptional centers. We first show why the rest must have many demands nearby.

\paragraph{How much does it cost to replace an inlier?}
Fix an optimal set $O=\{c_1,\ldots,c_k\}$, adding unused sites if necessary. Write $b_x=d(x,O)$, and break ties consistently when assigning points to centers and choosing the $m$ closest points. Let $Z$ be the set of outliers, $I=X\setminus Z$ and $P_i$ the set of inliers assigned to $c_i$. Write
\[
 q_i=|P_i|,\qquad f_i=\sum_{x\in P_i}b_x^a,\qquad
 r_i=\min_{j\ne i}d(c_i,c_j),
\]
where $r_i=\infty$ for $k=1$. Guess $U$ with $P\le U\le2P$. Indeed the largest individual inlier cost $w$ satisfies $w\le P\le nw$. It suffices to try each positive cost $d(x,v)^a$ times $2^j$ for $0\le j\le\lceil\log_2 n\rceil$.

Suppose we want to replace $j$ inliers by $j$ outliers. If the distances of the outliers to $O$ are $d_1\le\cdots\le d_z$, then the first $j$ cost at most $jd_j^a$ in total. We want to know the scale at which this bound first reaches $U$. To allow for jumps in the sequence of costs, define
\begin{equation}\label{eq:high-dual}
 t=\min_{1\le j\le z}\max\{d_j^a,U/j\},\qquad T=t^{1/a}.
\end{equation}
We can guess $t$ by trying all positive input costs and all $U/j$. We have
\begin{equation}\label{eq:high-out}
 |\{x\in Z:b_x<T\}|\le U/t\le |\{x\in Z:b_x\le T\}| .
\end{equation}
Indeed, a minimizer $j$ satisfies $d_j^a\le t$ and $j\ge U/t$. Conversely, if $i>U/t$ outliers had $b_x<T$, then $\max\{d_i^a,U/i\}<t$, a contradiction. Both inequalities are useful. The second guarantees a supply of replacements, while the first bounds the number of outliers that can be mistaken for inliers. For $z=0$ take $T=4(1+\diam(\F))$ and $t=T^a$. We use only the first inequality in this case.

\paragraph{Closing several centers at once.}
Even if each center can be closed cheaply by itself, closing two of them together may be expensive. For example, each of the two may be the nearest neighbor of the other. We record a simple observation which we will also use in Section~\ref{sec:structure}.

\begin{lemma}\label{lem:simclose}
Let $L\subseteq O$ and $Y\subseteq Z$. Assign each point of $Y$ to a nearest center in $O$. We can close at least $\lfloor |L|/6\rfloor$ centers in $L$ so that each closed center has a nearest other center that remains open and at least half of $Y$ keep their assigned centers.
\end{lemma}
\begin{proof}
For $k=1$ close no center. Otherwise, direct an edge from each center to a nearest other center. Every induced subgraph has at most as many edges as vertices. Thus we can remove vertices of degree at most two in the underlying undirected graph and color them in reverse order with three colors. Take the largest color class in $L$, of size $s\ge |L|/3$. Close the $\lfloor s/2\rfloor$ centers in this class with the fewest assigned points of $Y$. The designated neighbor of each closed center survives. By averaging, at most half of $Y$ lose their centers.
\end{proof}

Let $p=\eta U/(2h)$, $\sigma=\eta/10$ and $M=\sigma^a p/8$. Think of $p$ as the cost we can afford per deleted center.

\begin{lemma}\label{lem:exceptional}
Under~\eqref{eq:gap}, fewer than $6h$ centers have both low assignment cost and few inliers relative to the smaller of $r_i$ and $T$. More precisely,
\begin{equation}\label{eq:high-price}
 \bigl|\{i:f_i\le M,\ q_i\min(t,r_i^a)<p/4\}\bigr|<6h .
\end{equation}
\end{lemma}
\begin{proof}
Suppose there are at least $6h$ such centers. Apply Lemma~\ref{lem:simclose} with these centers and $Y=\{x\in Z:b_x\le T\}$. Close exactly $h$ of the centers given by the lemma.

For a deleted center with $r_i\le T$, its chosen neighbor survives. Moving $P_i$ there costs at most
\[
 \sum_{x\in P_i}(b_x+r_i)^a\le 2^{a-1}(f_i+q_i r_i^a)\le 2(M+p/4).
\]
For the deleted centers with $r_i>T$ the total number of retained demands is at most $hp/(4t)=\eta U/(8t)$. If there is any such center, then $z>0$, and by~\eqref{eq:high-out} at least $U/(2t)$ outliers within distance $T$ keep their assigned center. Replace the retained demands of these deleted centers by distinct such outliers at total cost at most $hp/4$. This serves $m$ demands with $k-h$ centers at cost at most
\[
 P+2h(M+p/4)+hp/4\le P+hp=P+\eta U/2\le(1+\eta)P,
\]
where $M\le p/8$. This contradicts~\eqref{eq:gap}.
\end{proof}

\paragraph{Finding representatives.}
Call a center exceptional when $q_i\min(t,r_i^a)<p/4$ or $f_i>M$. By~\eqref{eq:high-price} and $\sum_i f_i=P$ there are at most $6h+P/M$ exceptional centers.
Enumerate their locations, and analyze the correct guess. Start the representative list with these sites, assigning them radius zero. For every remaining site $v$ find the least $s_v$ with
\[
 s_v^a\,|X\cap\B(v,s_v)|\ge M .
\]
It is the minimum over positive integers $q\le n$ of the maximum of the $q$th nearest demand distance and $(M/q)^{1/a}$. Consider sites with $s_v\le\sigma T$ in increasing order of $s_v$. Add a site if it is farther than $4s_v$ from all current representatives. Two different representatives $v,w$ have $d(v,w)>4\max\{s_v,s_w\}$. In particular the balls of their designated radii are disjoint.

Map each optimum center $c_i$ to its nearest representative $v_i$, breaking ties consistently. For a nonexceptional center take $s=\sigma\min(T,r_i)$. Each demand of $P_i$ outside $\B(c_i,s)$ contributes at least $s^a$ to $f_i$, so
\[
 s^a |X\cap\B(c_i,s)|\ge q_i s^a-f_i\ge2M-M=M .
\]
Thus $s_{c_i}\le s$ and a representative lies within $4s$. For an exceptional center the distance is zero. In particular
\begin{equation}\label{eq:high-close}
 d(c_i,v_i)\le \eta\min(T,r_i).
\end{equation}
These representatives are distinct, since two centers mapped to the same representative would have distance at most $\eta(r_i+r_j)\le2\eta d(c_i,c_j)$. Call these $k$ representatives selected.

\subsection{Reserving Outliers for Replacements}\label{sec:reserving}
In the analysis, the $k$ selected representatives tell us where to open centers. The algorithm does not know which representatives are selected. With outliers there can be many unselected representatives. We distinguish those near the optimum, which we can enumerate, from those farther away, whose balls contain many outliers.

\paragraph{Removing nearby unselected representatives.}
Let $u$ be any unselected representative. Since each $v_i$ was chosen by nearest distance,
\[
 2d(u,c_i)\ge d(u,v_i)>4s_u \qquad\text{for every }i .
\]
Write $D_u=\min_i d(u,c_i)$ and let $N$ consist of the unselected representatives with $D_u<T/4$. For $u\in N$ every demand in $\B(u,s_u)$ satisfies $s_u<D_u-s_u\le b_x\le D_u+s_u<T/2$. An unselected representative has positive radius since every exceptional center represents itself. Disjointness of the balls and~\eqref{eq:high-out} now give
\[
 M|N|\le\sum_{u\in N}s_u^a|X\cap\B(u,s_u)|\le\sum_{x\notin Z} b_x^a+t|\{x\in Z:b_x<T\}|\le P+U .
\]
Guess $N$ and remove its representatives, keeping their demands. Every remaining unselected representative has $D_u\ge T/4$.

\paragraph{A supply of replacement demands.}
In order of increasing $D_u$ reserve the first
$H=\lceil 3200h/\eta\rceil$ remaining unselected representatives, or all of them if fewer exist. Guess these representatives and a nearest optimum center for each, which is possible by enumeration since $H$ is constant. Set aside the demands in their disjoint balls $\B(u,s_u)$, and remove these representatives from the list before partitioning the remaining demands by their nearest surviving representative.

Each reserved ball has at least $M/(\sigma T)^a=p/(8t)$ demands. Every one of them has $b_x\ge D_u-s_u\ge T/5$. Thus even counting all reserved balls together at most $25P/t$ of their demands were optimum inliers. Send these inliers to the guessed nearest center of the ball. Their new distances are at most
\[
 D_u+s_u\le b_x+2\sigma T\le(1+10\sigma)b_x .
\]
If some unselected representative survives, all $H$ balls were reserved and together they contain at least
\[
 Hp/(8t)-25P/t\ge (200U-25P)/t\ge 175P/t
\]
optimum outliers, since $p=\eta U/(2h)$. These can replace inliers whose cells will have no selected center. We record two consequences for later use. The dynamic program uses only the contents of the reserved balls and their prescribed centers. It can choose the cheapest demands in them without knowing which ones were outliers. Also, for $z=0$ every unselected representative has $D_u<T/4$ by our choice of $T$, so the preceding enumeration already leaves just the selected representatives.

\subsection{A Solution with Both Bounds Enforced}\label{sec:serve-cells}
Partition the demands outside the reserved balls by nearest remaining representative. We will serve inliers of selected cells near their original cost, and substitute points from the reserved balls for inliers of unselected cells.

\paragraph{Serving selected cells.}
If an optimum inlier $x\in P_i$ in the remaining partition lies in the cell of a selected $v_j$, send it to $c_j$. When $j=i$ there is no loss. Otherwise
\begin{align*}
 d(x,c_j)&\le d(x,v_i)+d(v_j,c_j)\le b_x+\eta(r_i+r_j)\\
 &\le b_x+2\eta\, d(c_i,c_j)
 \le b_x+2\eta\bigl(b_x+d(x,c_j)\bigr).
\end{align*}
The new distance is therefore at most $(1+2\eta)b_x/(1-2\eta)$.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[sea,thick,fill=pale] (.72,.2)circle(.69);
\draw[amber,thick,fill=sand](6.02,.27)circle(.68);
\draw[amber,thick,fill=sand](10.07,.98)circle(.52);
\draw[sea,thick,fill=pale](13.38,-.12)circle(.58);
\foreach \x/\y in {.62/.73,.45/.42,1.2/.13,.48/-.23,.57/.03,5.6/.64,6.18/-.14,6.33/.54,6.48/.24,5.64/-.04,9.75/1.12,9.89/.69,10.28/1.32,10.4/.77,13.23/-.53,13.08/.04,13.74/-.17,13.52/-.28}
 \fill[navy](\x,\y)circle(1.55pt);
\draw[navy,dashed](.74,.26)--node[above,sloped]{$b_x$}(3.82,1.15)--node[above,sloped]{$d(x,u)$}(6.02,.27);
\fill[navy](3.82,1.15)circle(2.1pt)node[above]{$x$};
\draw[navy,<->](.74,-.91)--node[below]{$D_u$}(6.02,-.91);
\draw[navy,<->](10.07,-.91)--node[below]{$D_w\le D_u$}(13.38,-.91);
\draw[amber,->,thick](10.43,1.06)--(13.38,-.12);
\fill[amber](10.43,1.06)circle(2.3pt)node[above right]{$y$};
\foreach \x/\y/\s in {.74/.26/c_i,13.38/-.12/c_j}{
 \fill[sea] (\x-.08,\y-.08) rectangle ++(.16,.16);
 \node[sea,above]at(\x,\y+.64){$\s$};}
\fill[amber](6.02,.27)circle(2pt)node[above=17pt]{$u$};
\fill[amber](10.07,.98)circle(2pt)node[above=14pt]{$w$};
\draw[navy,->,thick](7.35,.45)--(8.55,.45);
\node[navy]at(3.38,-1.8){An inlier in an unselected cell};
\node[navy]at(11.62,-1.8){A replacement from a reserved ball};
\end{tikzpicture}
\caption{The cell of $u$ wins the nearest-representative test for $x$. Here $c_i$ is also a nearest optimal center of $u$. In general $D_u\le d(x,u)+b_x$. A reserved representative $w$ is at least as close to the optimum, so a point $y$ in its ball can be served at distance at most $D_u+s_w$. Ball sizes are enlarged for visibility.}
\label{fig:reserve}
\end{figure}

\paragraph{Replacing inliers of unselected cells.}
For each remaining optimum inlier $x\in P_i$ in the cell of an unselected representative $u$,
\[
 T/4\le D_u\le d(u,x)+b_x\le d(v_i,x)+b_x\le2b_x+\eta T .
\]
In particular $b_x\ge T/10$, so there are at most $100P/t$ such inliers. Replace each by a different optimum outlier from a reserved ball. If its ball is at $w$, then $D_w\le D_u$ by the order of reservation. Sending the replacement to the guessed center nearest to $w$ costs distance at most
\[
 D_w+s_w\le D_u+\sigma T\le2b_x+(\eta+\sigma)T\le(2+11\eta)b_x .
\]
The replacement is charged only once. Figure~\ref{fig:reserve} illustrates where the factor two arises. Using the original demand and routing it via its cell representative would incur an additional distance $d(x,u)$, which can be as large as $b_x$.

\paragraph{Completing the algorithm.}
Since $1+10\sigma\le (1+2\eta)/(1-2\eta)\le 2+11\eta$, the assignments above retain $m$ demands at total cost at most $(2+11\eta)^aP$. Each reserved ball uses its guessed center and all other served demands lie in at most $k$ distinct cells, each served by a single center. To ensure that the reserved balls' centers use no extra openings, also guess which representative $v_i$ corresponds to each distinct one of those centers. For each guessed pair insist on using the specified center in that cell, opening it even if the cell itself is empty. On the correct guess these requirements are consistent.

For each cell, try each permissible site and each number of demands served. Take the nearest demands in the cell for that site. An unconstrained cell may also stay closed. For each reserved ball take prefixes in order of distance to its prescribed center, counting no additional opening. These options have disjoint demand sets.

For clarity, let $F_i(b,s)$ be the minimum cost of opening $b$ sites and serving $s$ demands in the first $i$ cells and reserved balls in any fixed order. Initialize $F_0(0,0)=0$ and other entries to infinity. For every option of the next cell or ball, let $b',s',C'$ be its opening count, service count and cost. Use
\[
 F_{i+1}(b,s)=\min_{\text{options with } b'\le b,\ s'\le s}
          \{F_i(b-b',s-s')+C'\}.
\]
Take the minimum at $s=m$ and $b\le k$ after all entries are processed. Identifying duplicate openings preserves feasibility. The assignment constructed above witnesses cost at most $(2+11\eta)^aP$. When every remaining representative is selected the same argument gives the sharper bound $((1+2\eta)/(1-2\eta))^aP$.

\paragraph{What the algorithm guesses.}
The analysis refers to the selected representative of every optimal center. The dynamic program needs these identities only for centers prescribed by the reserved balls. The following table lists all the information guessed after fixing $U$ and $t$.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Information enumerated & Number of entries\\\midrule
Exceptional centers used to start the list & $\le 6h+U/M$\\
Unselected representatives removed before reservation & $\le 2U/M$\\
Reserved representatives and their nearest optimal centers & $\le H$ pairs\\
Prescribed centers and their selected representatives & $\le H$ pairs\\
\bottomrule
\end{tabular}
\end{center}
The first row determines the entire list of representatives by the greedy rule. Remove the representatives in the second row, set aside the demands in the balls of the third row, and form the cells. The last row specifies all forced openings. The dynamic program chooses the remaining cells, sites and demands. If fewer than $k$ representatives remain or prescribed pairs conflict, discard the guess. On the correct guesses there are at least $k$ representatives and the prescribed pairs agree.

Since $U/M=16h/(\eta\sigma^a)$ and $H=\lceil3200h/\eta\rceil$, these bounds are constant for fixed $h,\eta$. The remaining guesses of $U,t$ have polynomially many possibilities. Comparisons of radii and distances use their $a$th powers, which are rational. We keep the cheapest feasible solution.

\begin{proof}[Proof of Theorem~\ref{thm:remove-extra}]
The enumeration and dynamic program give $\beta=2^a$ in Lemma~\ref{lem:gap-transfer}. For $z=0$ every remaining cell is selected on the correct guess, giving $\beta=1$. Applying the lemma proves both claims.
\end{proof}

\subsection{An Application to Structural Iterative Rounding}
Gupta, Moseley and Zhou~\cite[Theorem 13]{mp/GuptaMZ25} give a pseudo-approximation for generalized $k$-Median. In their application to outliers, rounding the last few fractional facilities raises the factor from $6.387$ to $6.994+\eps$~\cite[Theorem 20]{mp/GuptaMZ25}. Theorem~\ref{thm:remove-extra} lets us preserve the first factor up to $\eps$.

\begin{corollary}\label{cor:gmz}
The pseudo-approximation of Gupta et al.\ and Theorem~\ref{thm:remove-extra} give a randomized polynomial-time $(6.387+\eps)$-approximation in expectation for $k$-Median with Outliers. Every outcome opens at most $k$ centers and serves at least $m$ demands.
\end{corollary}
\begin{proof}
For opening bound $K$ use one packing constraint $\sum_i y_i\le K$ and one covering constraint $\sum_{i,j}x_{ij}\ge m$. The cited theorem returns a feasible solution to~\eqref{eq:basiclp} at this bound, with only $O(1)$ fractional openings and expected cost at most $6.387\opt(K)$. Open every site in $S=\{i:y_i>0\}$. Since at most $K$ openings equal one, $|S|\le K+O(1)$.

In every realization put $s_j=\sum_i x_{ij}$. We have $0\le s_j\le1$ and $\sum_j s_j\ge m$. The cheapest $m$ demands therefore satisfy
\begin{align*}
 \min_{I:\,|I|=m}\sum_{j\in I}d(j,S)
 &=\min_{\substack{0\le t_j\le1\\ \sum_j t_j\ge m}}\sum_j t_j d(j,S)\\
 &\le\sum_j s_j d(j,S)\le\sum_{i,j}x_{ij}d(j,i).
\end{align*}
The equality follows by serving the closest points first, with at most one unit of service per point. Take expectations and use Theorem~\ref{thm:remove-extra} with $\alpha=6.387>2$.
\end{proof}
This application uses only the pseudo-approximation guarantee. For fixed $h$ our elementary median reduction enumerates $O(1/\eps^2)$ sites and pairs, compared with an exponent of $O(1/\eps)$ in~\cite[Theorem 20]{mp/GuptaMZ25}.

\section{Improving the Reduction by Sharing Demands}\label{sec:reservegain}
We now prove Theorem~\ref{th:transfer}. By Lemma~\ref{lem:gap-transfer}, it suffices to consider instances satisfying~\eqref{eq:gap}. Our goal in this section is a deterministic algorithm for these instances with cost at most
\[
 \left(\frac{1+2^a}{2}+O(\eta)\right)P,\qquad P=\opt(k).
\]
The argument of Section~\ref{sec:remove-extra} pays up to $2^a$ times the cost of an inlier when its cell is closed. This loss occurs because assigning a demand to its nearest representative can hide another good choice. If we could retain half the saving from the best of these other choices, we would pay the average of the original cost and the replacement cost.

We use a distance cutoff to decide which demands can be shared among several cells. For a fixed cutoff the new algorithm consists of a single LP followed by deterministic rounding. We will first bound its cost for every cutoff, then choose the best cutoff by enumeration.

\subsection{A Uniform Cost for Replacements}
Use the guesses in Sections~\ref{sec:locate} and~\ref{sec:reserving}. As in Section~\ref{sec:serve-cells}, prescribe the center serving each reserved ball in the cell of its own representative. If exactly $k$ representatives remain, use the same dynamic program. On the correct guesses every remaining representative is then selected and we obtain a factor $1+O(\eta)$. Otherwise let $R$ be the largest distance $D_w$ of a reserved representative to the optimum. We know this distance from the guesses of the serving centers. Thus
\[
 R\ge T/4,\qquad D_u\ge R
 \quad\text{for every remaining unselected representative }u .
\]
Choose a rational $\bar T\in[T,2T]$. Every reserved demand can be served at its ball's guessed center for at most $B=(R+\sigma\bar T)^a$. Here $\bar T$ ensures rational coefficients even for squared distances. It can be chosen by comparing powers of two with $T$.

Fix a rational cutoff $1/3\le c\le 1/2$. Outside the reserved balls call a demand \emph{private} if its distance to the nearest remaining representative is less than $cR$. Keep it in that representative's cell. All other demands outside the reserved balls form one shared set $Y$. Consider the following four counts in the optimum.
\begin{enumerate}
\item Let $r$ be the number of retained demands in reserved balls.
\item Let $l$ be the number of retained private demands in selected cells.
\item Let $u$ be the number of retained private demands in unselected cells.
\item Let $q$ be the number of retained shared demands.
\end{enumerate}
Guess these four integers with $r+l+u+q=m$. Write $P_r,P_l,P_u,P_q$ for the respective contributions to $P$.

The first $r$ demands can be served for $(1+O(\eta))P_r$ at the prescribed centers, by the argument for reserved balls. Use the cheapest $r$ demands there. For a private inlier in the cell of an unselected representative $v$ we have
\[
 b_x\ge D_v-d(x,v)\ge(1-c)R .
\]
For a shared inlier, the representative $v_i$ of its own center is still present, so
\[
 cR\le d(x,v_i)\le b_x+\eta T,\qquad b_x\ge(c-4\eta)R .
\]
In particular all $u+q$ demands in these two classes have $b_x\ge T/13$, so $u+q\le169P/t$. The reserved balls contain at least $r+u+q$ demands. Indeed the supply bound in Section~\ref{sec:reserving} gives at least $Hp/(8t)-25P/t\ge175P/t$ optimum outliers there. After serving the first $r$ we can therefore fill any $u+q$ unused positions with distinct substitutes. We have
\begin{align}
 uB &\le \left((1-c)^{-a}+O(\eta)\right)P_u,\notag\\
 qB &\le \left(c^{-a}+O(\eta)\right)P_q .\label{eq:reserveuniform}
\end{align}
For the private demands in unselected cells we may use replacements outright. On the shared demands we shall save almost half the difference between this upper bound and their original cost.

\subsection{Choices in the Cells}
Each cell at $v$ has the option of closing or of opening one site within $\eta\bar T$ of $v$ and serving any prescribed number of private demands in its cell. Sort the distances to obtain the cheapest prefix of each length. Impose the prescribed openings and sites for the guessed pairs. The choices of the optimum centers in their respective cells are available by~\eqref{eq:high-close}. By the argument for selected cells there is a choice opening $k$ sites and serving $l$ private demands at cost
\[
 C^*\le (1+O(\eta))P_l .
\]
Here and below counts refer to openings before identification of duplicate sites.

For each $j\in Y$ and cell $v$ put
\[
 g_{jv}=\bigl(B-(d(j,v)+\eta\bar T)^a\bigr)_+ .
\]
When $g_{jv}>0$, any opening in this cell can serve $j$ at a saving of at least $g_{jv}$ compared to a replacement. A shared inlier $j$ assigned to $c_i$ in the optimum satisfies
\[
 d(j,v_i)+\eta\bar T\le b_j+3\eta T\le(1+39\eta)b_j .
\]
Consequently the same choice witnessing $C^*$ admits assignments of at most $q$ shared demands with total saving
\begin{equation}\label{eq:reservecomparison}
 G^*\ge qB-(1+O(\eta))P_q .
\end{equation}
To see this, assign each shared inlier $j\in P_i$ provisionally to $v_i$ and discard zero savings. The total is at least
\[
 \sum_{j\in Y\setminus Z}\big(B-(1+39\eta)^a b_j^a\big)
   =qB-(1+39\eta)^aP_q .
\]

\paragraph{A linear program.}
Fix a small constant $\delta\in(0,1/10)$ and put $\lambda=1/2-\delta$ and $L=\lceil 20/\delta\rceil$. Use the same guess $U\in[P,2P]$ and put $E=\delta U/L$. Guess and fix the entire option in each cell contributing more than $E$ to $C^*$ or more than $E$ to $G^*$. The number of such cells is at most $(C^*+qB)/E=O_\delta(1)$ by~\eqref{eq:reserveuniform}. For every cell whose site was prescribed by a reserved ball, also guess and fix its entire option including its private count. This adds at most $H$ guesses. In every cell still unfixed discard options costing more than $E$.

In each cell use a probability distribution over its options. Let $y_v$ be the total probability of opening, and let $C$ be the expected private cost. Require exactly $k$ openings and at least $l$ private demands in expectation. Use variables $x_{jv}$ for the shared assignments, with
\[
 0\le x_{jv}\le y_v,\qquad
 \sum_v x_{jv}\le1,\qquad
 \sum_{j,v}x_{jv}\le q,\qquad
 \sum_j g_{jv}x_{jv}\le E y_v\quad\text{outside the guessed cells}.
\]
Maximize $\lambda G-C$, where $G=\sum_{j,v}g_{jv}x_{jv}$. On the correct guesses the comparison choices and assignments are feasible. Write $G_0,C_0$ for the values returned. In particular
\begin{equation}\label{eq:reservelp}
 \lambda G_0-C_0\ge \lambda G^*-C^* .
\end{equation}

\subsection{Rounding a Quadratic Cost Under Linear Constraints}\label{sec:gridcompression}
Two choices in different cells can both claim a saving on the same shared demand. We will bound the resulting loss by a quadratic function of the choice probabilities. We need a rounding procedure that controls this function while preserving three linear equations. The same lemma will later control the simultaneous openings in Sections~\ref{sec:grid} and~\ref{sec:taper}.

\begin{lemma}\label{lem:quadratic}
Let $x$ consist of probability distributions on disjoint sets of options, subject to $d$ additional linear equations. Let $W$ be symmetric with zero diagonal and nonnegative entries. Suppose $D_i\ge0$ satisfy $W+\operatorname{diag}(D)\succeq0$. For fixed $d$ and $\delta>0$, we can make all but at most $d+\lfloor d(1+1/(2\delta))\rfloor$ distributions integral, preserving the equations, keeping zero entries zero and never increasing
\begin{equation}\label{eq:quadratic}
 L(x)+\sum_{i<j} W_{ij}x_ix_j+\delta\sum_i D_i x_i(1-x_i)
\end{equation}
for any affine $L$. The algorithm is deterministic and polynomial-time for rational inputs.
\end{lemma}
\begin{proof}
In each fractional distribution choose two positive entries and consider transferring probability from one to the other. The last term supplies negative curvature for these transfers. We show that some combination preserving the equations still has nonpositive curvature.

For a transfer from $i$ to $j$ put $b=D_i+D_j$. If more than $d$ transfers have $b=0$, use just $d+1$ of them. The corresponding rows of $W$ vanish, since a zero diagonal entry of a positive semidefinite matrix forces its entire row to vanish. Any nonzero combination preserving the equations gives an affine objective along the line.

Otherwise take $s=\lfloor d(1+1/(2\delta))\rfloor+1$ transfers with $b>0$, if available. Divide each transfer vector by $\sqrt b$, and let $R$ have the resulting columns. They have disjoint supports, so $R^\top\operatorname{diag}(D)R=I$. In these coordinates the Hessian is
\[
 H=R^\top W R-2\delta I\succeq-(1+2\delta)I.
\]
Each diagonal entry is $-2W_{ij}/b-2\delta\le-2\delta$. If at most $d$ eigenvalues were negative we would get
\[
 -d(1+2\delta)\le\operatorname{tr}H\le-2\delta s<-d(1+2\delta).
\]
Hence some negative direction survives the $d$ equations. In either case move to the better endpoint. By concavity the objective does not increase. At least one positive entry vanishes.

The normalization is only for the proof. Use ordinary transfer vectors, take a rational basis of the kernel of the equations on them and diagonalize the restricted form by congruence using rational row and column operations. A negative diagonal entry gives a direction. This calculation uses a bounded number of coordinates with fixed input coefficients. Directions can be scaled to integers of polynomial bit length. Each endpoint move increases the bit length of a common denominator by at most the bit length of a direction entry, and there are at most as many moves as options.
\end{proof}

One choice is $D_i=\sum_j W_{ij}$, since the quadratic form of $W+\operatorname{diag}(D)$ is then $\sum_{i<j}W_{ij}(v_i+v_j)^2$ on a vector $v$.

\subsection{Recovering Half the Savings}\label{sec:recover}
We show how to obtain at least $\lambda G_0-C_0-O(\delta P)$ in actual savings less private cost. Set $a_{jv}=x_{jv}/y_v$ at the optimum of the linear program, with value zero for closed cells. Keep these numbers fixed. For a new vector of opening probabilities we provisionally assign mass $a_{jv} y_v$ at $v$. During rounding preserve the expected number of openings, the expected private count, and the expected total shared mass $\sum_{j,v}a_{jv}y_v$. All three are linear equations in the option probabilities. A zero option probability stays zero.

Write $A_v=\sum_j a_{jv}g_{jv}$, so $A_v\le E$ outside the guesses, and define the conflict cost
\[
 Q(y)=\sum_{v<w} y_vy_w \sum_j a_{jv}a_{jw}\min(g_{jv},g_{jw}) .
\]
Initially $Q(y)\le G_0/2$. Indeed using $\min(s,t)\le(s+t)/2$ gives
\[
 Q(y)\le\frac12\sum_{j,v}g_{jv}x_{jv}\sum_{w\ne v}x_{jw}\le\frac12G_0 .
\]
At any later state, the tentative masses for a demand could sum to more than one. Keep them in order of decreasing gain, stopping at total one. If a mass $z\le1$ is preceded by total mass $s$, the amount discarded from $z$ is at most $sz$. For $s\le1$ this follows from $(s+z-1)_+\le sz$, and for $s>1$ from $z\le sz$. Thus the gain lost in this truncation is at most $Q(y)$, by charging every discarded portion to preceding masses at the smaller of the two gains.

Use the potential
\begin{equation}\label{eq:reservepotential}
 \sum_v A_v y_v-C-Q(y)-\delta\sum_v A_v y_v(1-y_v).
\end{equation}
It starts at least $\lambda G_0-C_0$. We increase it weakly until at most $L$ cells have fractional choices.

Apply Lemma~\ref{lem:quadratic} with the three equations above to the negative of~\eqref{eq:reservepotential}. To check the matrix hypothesis, define
\[
 W_{vw}=\sum_j a_{jv}a_{jw}\min(g_{jv},g_{jw})
\]
including the diagonal. This matrix is positive semidefinite, since
\[
 x^\top W x
 =\sum_j\int_0^\infty
      \left(\sum_{v:\,g_{jv}\ge t}x_v a_{jv}\right)^2\,dt\ge0 .
\]
Its diagonal satisfies $W_{vv}\le A_v$ since $0\le a_{jv}\le1$. Write $y_v=1-x_v$ where $x_v$ is the probability of closing. Expanding $Q(y)$ gives off-diagonal coefficients $W_{vw}$ on the closing options and zero on all others. Adding diagonal $A_v$ at the closing options yields a positive semidefinite matrix by the preceding calculation. The correction in the lemma is exactly $\delta\sum_v A_v y_v(1-y_v)$. We may include a closing option of probability zero in a prescribed cell. At most $3+\lfloor 3(1+1/(2\delta))\rfloor\le L$ cells remain fractional.

\paragraph{Finishing the choices.}
Keep all integral cells. In each remaining cell take its largest private count among positive opening options as its weight. The residual number of openings is integral. Open this many cells of largest weight, taking the indicated options. This serves at least the expected private count since the fractional contribution was bounded by the sum of these weights times the opening probabilities. The private cost increases by at most $LE$.

Use shared assignments only from the previously integral cells. Dropping the others loses at most $LE$ from the provisional gain, since no guessed cell is fractional. The conflict cost can only decrease. Truncation to one unit per demand now loses at most the old $Q(y)$, and the retained shared mass is at most $q$ by the third equation. Selecting the best available gain for each demand and then the $q$ largest positive gains, or all if fewer, is at least as good as this fractional assignment. Thus the resulting shared savings minus the private cost are at least
\[
 \lambda G_0-C_0-2LE\ge\lambda G^*-C^*-4\delta P .
\]

\paragraph{The cost for a fixed cutoff.}
Keep the first $r$ reserved demands and exactly $l$ of the private demands just obtained, dropping any excess assignments. Serve up to $q$ shared demands with positive savings. Fill all remaining positions from the reserved balls. The supply bound allows all these choices simultaneously. Using~\eqref{eq:reservecomparison} gives
\begin{align}
 \cost
 &\le(1+O(\eta))P_r+uB+qB+C^*-\lambda G^*+4\delta P\notag\\
 &\le P_r+P_l+uB+\tfrac12(qB+P_q)+O((\eta+\delta)P).\label{eq:cutoffcost}
\end{align}
Indeed $-\lambda G^*\le-(1/2-\delta)qB+(1/2+O(\eta))P_q$ and $\delta qB=O(\delta P)$ by~\eqref{eq:reserveuniform}. The four classes in this bound depend on the cutoff. The guesses of the representatives and of the reserved balls are fixed throughout.

One simple choice already suffices for Theorem~\ref{th:metric}. Substituting $c=5/12$ into~\eqref{eq:reserveuniform} and~\eqref{eq:cutoffcost} gives
\[
 \cost\le \max\left\{\left(\frac{12}{7}\right)^a,\frac{1+(12/5)^a}{2}\right\}P+O((\eta+\delta)P).
\]
The maximum is $12/7$ for median and $169/50$ for means. Both are below the target ratios. We next obtain the stronger reduction in Theorem~\ref{th:transfer} by charging each inlier separately.

\subsection{Choosing the Cutoff}\label{sec:average}
A larger cutoff keeps more inliers in their own cells. This helps in a selected cell but can be costly in an unselected cell, where a private inlier is always replaced. We derive a distribution of cutoffs by bounding the expected loss in a selected cell, and then show that the same distribution suffices in unselected cells.

Fix the guesses for the representatives and reserved balls. For each optimal inlier $x$ outside those balls, let $v$ be its nearest remaining representative and put $s=d(x,v)/R$. The representative of its own center lies within $\eta T$ of that center. Thus
\[
 b_x\ge sR-\eta T,\qquad
 b_x\ge D_v-sR\ge(1-s)R\quad\text{if $v$ is unselected}.
\]
By~\eqref{eq:cutoffcost}, apart from the common error, a private inlier contributes $b_x^a$ in a selected cell and $B$ in an unselected cell. A shared inlier contributes $(B+b_x^a)/2$ in either case.

If $s<1/3$, the inlier is always private. In the unselected case $B\le((3/2)^a+O(\eta))b_x^a$, and $(3/2)^a\le(1+2^a)/2$ by convexity. If $s>1/2$, the inlier is always shared and $B\le(2^a+O(\eta))b_x^a$. Both bounds use $B=(R+\sigma\bar T)^a$ and $T\le4R$.

Consider $1/3\le s\le1/2$. Write $F(s)=\Pr[c\le s]$ for the probability that the inlier is shared. In a selected cell $B/b_x^a\le s^{-a}+O(\eta)$, so the expected excess cost divided by $b_x^a$ is at most
\[
 \frac{F(s)}2\,(s^{-a}-1)+O(\eta).
\]
Equating the leading term to $(2^a-1)/2$ gives the distribution
\[
 F(s)=
 \begin{cases}
 0 & s<1/3,\\
 (2^a-1)s^a/(1-s^a) & 1/3\le s\le1/2,\\
 1 & s>1/2.
 \end{cases}
\]
This is increasing on $[1/3,1/2]$ and has an atom at $1/3$. For an unselected cell, $B/b_x^a\le(1-s)^{-a}+O(\eta)$. Now the expected excess fraction is at most
\[
 \left(1-\frac{F(s)}2\right)\bigl((1-s)^{-a}-1\bigr)+O(\eta).
\]
To see that the same bound holds, use the convexity of $v^a/(1-v^a)$ on $0<v<1$. At $s$ and $1-s$ it gives
\begin{align*}
 \frac{s^a}{1-s^a}+\frac{(1-s)^a}{1-(1-s)^a}
 &\ge \frac{2}{2^a-1},\\
 1-\frac{F(s)}2
 &\le\frac{2^a-1}{2}\cdot\frac{(1-s)^a}{1-(1-s)^a}.
\end{align*}
Multiplication by $(1-s)^{-a}-1$ proves the desired inequality.

We can realize the average guarantee deterministically. Try $1/3$, $1/2$ and every ratio of an input distance to $R$ in this interval. Rounding any cutoff up to the next value on the list preserves the condition $s<c$ for every demand. The guesses of the four counts and of the expensive cells may vary with the cutoff. For each cutoff the correct guesses give~\eqref{eq:cutoffcost}, so the cheapest answer costs at most the average of those bounds. Summing over the inliers and taking $\delta=\eta$ gives the promised cost. The list has polynomial size.

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Apply Lemma~\ref{lem:gap-transfer} with $\beta=(1+2^a)/2$ using the preceding algorithm. When $z=0$, use Theorem~\ref{thm:remove-extra} directly.

To make the dependence on the number of extra centers explicit, suppose $h\ge1$. Section~\ref{sec:serve-cells} enumerates $O(U/M+H+h)=O(h/\eta^{a+1})$ locations and prescribed pairs. In Section~\ref{sec:reservegain} we also fix at most
\[
 H+(C^*+qB)/E=O(h/\eta+\eta^{-2})
\]
cell options, since $C^*+qB=O(P)$ and $E=\delta U/\lceil20/\delta\rceil$ with $\delta=\eta$. Each guess has polynomially many possibilities. All other counts and cutoffs take only polynomially many values. For $N=n+|\F|$, choosing $\eta$ proportional to $\eps$ with a sufficiently small constant depending on $\alpha$ gives $N^{O_\alpha(h/\eps^{a+1})}$ time beyond the call, up to polynomial factors in the input bit length.
\end{proof}

\begin{corollary}[Stable instances]\label{cor:stable}
Fix an integer $h\ge1$ and a constant $\rho>0$. On instances with $k>h$ and $\opt(k-h)>(1+\rho)\opt(k)$, there are deterministic polynomial-time $(3/2+\eps)$- and $(5/2+\eps)$-approximations for median and means with outliers, respectively, for every fixed $\eps>0$. For full coverage both problems admit a PTAS under the same assumption.
\end{corollary}
\begin{proof}
Choose $\eta\le\rho$ sufficiently small for the desired accuracy. Condition~\eqref{eq:gap} holds, so we can use the construction of this section alone. For $z=0$ use the final bound of Section~\ref{sec:serve-cells} with every remaining cell selected.
\end{proof}

\section{Why the Factors Are Two and Five}\label{sec:single}
We now prove the LP rounding guarantee of Theorem~\ref{th:pseudo}. We start with any fractional solution to~\eqref{eq:basiclp} of cost $V$. In this section we open one site at a time, imposing the two counts in expectation. This isolates the distance calculation. The following two sections will ensure the service requirement in every outcome at the expense of a constant number of extra sites. Write $A_0=(3^a+1)/2$.

\begin{theorem}\label{th:mean}
Given a feasible LP solution of cost $V$, one can deterministically find in polynomial time a distribution on at most three integral solutions such that
\[
 \E[\#\text{ sites}]\le k,\qquad \E[\#\text{ demands served}]\ge m,\qquad \E[\cost]\le A_0 V .
\]
\end{theorem}

\subsection{A Single Opening}
View each positive $y_i$ as an interval and each assignment to it as an initial subinterval. Split the interval at all assignment endpoints. We get polynomially many copies, each at the original location. An active copy $i$ has mass $g_i>0$ and each demand uses either all or none of this mass. We will also maintain a set of permanently open sites. Count an active copy as $g_i$ openings and a permanent site as one. We may count a site several times and identify coincident openings at the end.

Fix a demand. Let $d_i$ be its distance to copy $i$, let $S$ be the set of its assigned active copies, and let $b$ be the cost of a unit at its nearest permanent site. Write $b=\infty$ if there is none, using $0\cdot\infty=0$. If the demand receives $r$ units at that site, its service is $y+r$ and its charge at coefficient $A\ge A_0$ is $A V_S+rb$, where
\[
 y=\sum_{i\in S}g_i,\qquad V_S=\sum_{i\in S}g_i d_i^a,\qquad u=1-y-r .
\]
Here $u$ is the amount left unserved. Initially $r=0$.

Suppose the total active mass $Y$ is at least one. Following Byrka et al.~\cite[Algorithm 1]{corr/ByrkaGHLWW26}, take the nearest unit of active mass to each target $i$, beginning with $i$ itself. Write $q_{hi}$ for the fraction of source $h$ included. Thus $q_{ii}=1$ and $\sum_h g_h q_{hi}=1$. Open a source $h$ with probability $g_h/Y$ and erase each target $i$ with conditional probability $q_{hi}$. Only the marginals matter, so we may use a single uniform threshold for all erasures.

On a direct hit $h\in S$ serve the whole demand at $h$, releasing all its active assignments and its former permanent service. On an outside opening $h\notin S$ keep all surviving assignments and the previous permanent service. Suppose $i\in S$ is erased. The total source mass that can erase $i$ is one. Direct sources account for $w_i=\sum_{t\in S}g_t q_{ti}\le y$. Following the cap calculation in~\cite[(5.24)]{OpenAI26}, divide the remaining mass $1-w_i$ into $y-w_i$ and $1-y$. Here the inactive mass $1-y$ consists of $r$ units of permanent service and $u$ units of omission. This gives a simple rule. Divide the erased assignment of size $g_i$ in the proportions
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
At the new opening & At the old permanent site & Dropped\\\midrule
$\displaystyle\frac{y-w_i}{1-w_i}$ & $\displaystyle\frac{r}{1-w_i}$ & $\displaystyle\frac{u}{1-w_i}$ \\[6pt]
\bottomrule
\end{tabular}
\end{center}
An outside erasure requires $1-w_i>0$. The three fractions sum to one even when the active service is full. Only a demand already using a permanent site can require additional service there.

\begin{lemma}\label{lem:gridfirst}
The expected changes in counted openings and service to each demand are zero. The expected change in its charge is at most $-(A-A_0)V_S/Y$.
\end{lemma}
\begin{proof}
Multiply expectations by $Y$, so that each source has weight $g_h$. The new opening contributes $Y$, and each target loses its mass with total weight one. This cancels the opening count. For each $i\in S$, outside erasures have total weight $1-w_i$. This cancels the denominator in the table. The weighted amounts added to new service, old service and omission are therefore
\[
 g_i(y-w_i),\qquad g_ir,\qquad g_i u,
\]
respectively. This also holds if $w_i=1$, since then $y=1$ and $r=u=0$. Summing over $i$, outside openings lose $yu$ service and add $yrb$ of permanent cost. Each direct opening gains $1-y-r=u$ service and releases the old cost $rb$. As the total weight of direct openings is $y$, both quantities cancel.

The distance argument uses the nearest unit. If $q_{hi}>0$ and $q_{ti}<1$, then
\begin{equation}\label{eq:gridpath}
 d_h\le d_i+d(i,h)\le d_i+d(i,t)\le2d_i+d_t .
\end{equation}
The total mass sent from $i$ to outside openings is $g_i(y-w_i)=\sum_{t\in S}g_i g_t(1-q_{ti})$. Charge it in these proportions to $t$. At coefficient $A_0$, the excess per unit over the erased charge is at most
\[
 (2d_i+d_t)^a-A_0d_i^a\le
 \begin{cases}
 d_t & a=1,\\
 d_i^2+3d_t^2 & a=2.
 \end{cases}
\]
For the second line use $(2d_i+d_t)^2\le6d_i^2+3d_t^2$. The two upper bounds are nonnegative, so we may sum them over \emph{all} ordered pairs. In either case this gives at most $(A_0-1)y V_S$.

Direct hits cost $V_S$ and release $yA_0 V_S$ in active charge. On outside erasures the portions sent to old service and omission release a further $(r+u)A_0 V_S$. Thus
\begin{align*}
 Y\E[\text{change at }A_0]
 &\le V_S-yA_0V_S-(r+u)A_0V_S+(A_0-1)yV_S\\
 &=-(A_0-1)(1-y)V_S\le0.
\end{align*}
At $A>A_0$ the extra coefficient saves at least $(A-A_0)V_S$ in these weighted sums, since each original assignment disappears whenever its copy is erased. Permanent costs can only decrease on moving to the nearest open site.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mean}]
Iterate at $A=A_0$. Every step removes at least its source. When $Y<1$, open each remaining copy $i$ with probability $g_i$, choosing at most one. Serve a demand fully when a copy of its $S$ opens. Otherwise serve $r/(1-y)$ at its old permanent site. This fraction is feasible since $y+r\le1$. Expected service is $y+(1-y)r/(1-y)=y+r$ and expected cost is at most $V_S+rb$.

The last assignments to a fixed set of sites can be made integral in expectation. Sort the demands by cost at their nearest open site and mix the prefixes whose lengths round the total service down and up, preserving its mean. Their average cost is the minimum fractional cost for that service. If no sites are open the service is zero.

To construct a short list, start with the single initial state. At each step expand each state by all its one-step outcomes, leaving finished states unchanged. For each possible source the common threshold has only linearly many distinct outcomes. On the resulting list minimize expected charge subject to normalization and the two expected count bounds. The old mixture followed by the indicated transitions is feasible with no larger charge. A vertex therefore suffices and uses at most three states. We can even enumerate the supports and solve the resulting systems of at most three equations. Iterate until every state is integral.

The number of steps is at most the initial number of copies plus two. Every active mass is an original piece length. The update of permanent service on a miss is multiplication by $1+\sum_{i\text{ erased in }S}g_i/(1-w_i)$, whose encoding length is polynomial in the original input. On a hit the service becomes one, and a miss with $y=1$ adds no old service. Hence the state descriptions have polynomial bit length. Each list reduction uses the original count bounds and the current states, so the preceding probabilities need not be carried through the computation.
\end{proof}

The example in the introduction explains why Theorem~\ref{th:mean} cannot by itself establish the desired approximation. For a single output we must control how much service is lost at the same time as we control the number of openings.

\section{Rounding Partial Assignments on a Fixed Grid}\label{sec:grid}
Our next goal is to obtain the two guarantees on a single set of sites. We first allow a constant number of extra sites and assume all opening masses are multiples of $g=1/\Delta$ for a fixed integer $\Delta\ge1$. As in Section~\ref{sec:single}, $V$ denotes the cost of the LP solution.

\begin{theorem}\label{thm:grid}
Given any feasible solution with openings in $g\mathbb Z$, there is a deterministic algorithm serving at least $m$ demands with at most $k+O_{\eps,\Delta}(1)$ sites, of cost at most
\[
 \left(\frac{3^a+1}{2}+\eps\right)V .
\]
For fixed $\eps,\Delta$ the running time is polynomial. The assignments in the input need not be on the grid.
\end{theorem}

This is a rounding theorem. The integral optimum is on every grid, but finding low-cost openings on the grid is a separate question. The approximation factors here are $2+\eps$ and $5+\eps$. Arbitrarily many demands can receive partial service. Even losing a single unit of service in aggregate can be costly.

If we opened all sites that occur in a distribution of one-step outcomes, the extra openings could accumulate over a linear number of steps. We use a constant number of batches, following the approach of~\cite{OpenAI26}. We show how to keep only constantly many proposal decisions uncertain per batch. An extra proposal near each target lets us balance the number of erasures, and we compensate for coincident direct hits by serving a small fraction of proposed omissions.

\subsection{The Single-Opening Estimate on a Grid}
Cap the total opening at each location at one, redistributing assignments there. Split the openings into copies of mass $g$, fixing a tie order. For a fixed charge coefficient $A\ge A_0$ choose the cheapest assignment of $m$ units. For each demand list its cheapest unit of available service, using active mass at coefficient $A$ and permanent sites at coefficient one. If less than one unit is available, list all of it. Take the cheapest $m$ units over all these lists. Since $m$ is integral and each offer can be divided into units of $g$, we can take every active assignment to be zero or $g$. The initial charge is at most $AV$.

Use $S,y,r,u,b,V_S$ as in Section~\ref{sec:single}. Write $\mu=u/(1-y)$ for the fraction of inactive service that is omitted, setting $\mu=0$ when $y=1$. Here $s=|S|\le\Delta$ and $y=sg$. If $s=0$ the assignment stays unchanged. If there are at most $\Delta$ active copies we can open them all. Otherwise let $M_i$ be the $\Delta$ nearest active copies to $i$, including itself. The nearest-unit rule is now deterministic given the source. It uses $q_{hi}=\one_{\{h\in M_i\}}$ and $w_i=g|M_i\cap S|$. Write $D_h$ for the single-opening charge change at this demand, using the split of Section~\ref{sec:single}. With $N'$ active copies the source is uniform and $Y=gN'$, so Lemma~\ref{lem:gridfirst} gives
\begin{equation}\label{eq:grid-uniform}
 \sum_h D_h\le-\Delta(A-A_0)V_S .
\end{equation}
The service changes sum to zero. We will preserve the sum over all demands of these service changes as we round.

\subsection{Making Several Proposals at Once}\label{sec:proposals}
We use Lemma~\ref{lem:quadratic} to control the probability that two proposals compete for the same assignment. In this application the initial probability of any one proposal is small. This will let us make almost all proposal decisions deterministic while keeping the total cost of conflicts small.

\begin{corollary}\label{lem:gridcompress}
Partition the proposals into sets, each permitting at most one proposal, with different sets acting independently. Write $Z_i$ for the indicators, initially of probabilities at most $p$. Fix a constant number of linear statistics and a constant number of sums of products of distinct proposal probabilities, with nonnegative weights. Given $\gamma>0$ and sufficiently small $p$, we can preserve the linear expectations and make all but a constant number of sets deterministic, with final probabilities $x_i$ satisfying for every such sum
\[
 \E\sum_{i<j}w_{ij}Z_i Z_j\le\sum_{i<j}w_{ij}x_i x_j\le\gamma p\sum_{i<j}w_{ij}.
\]
The constants depend only on $\gamma$ and the numbers of statistics and sums.
\end{corollary}
\begin{proof}
Include a no-proposal option with zero pair weights in each distribution. Normalize each nonzero sum to total weight one and add the resulting weights to obtain $W_{ij}$ for $i<j$, extending symmetrically. Use the row sums $D_i$ and take $L=0$. If there are $q>0$ nonzero sums, then $\sum_iD_i=2q$. For $\delta=\gamma/(8q)$ and $p\le\gamma/(2q)$, the initial value in~\eqref{eq:quadratic} is at most $qp^2+2q\delta p\le\gamma p$. All terms are nonnegative, so Lemma~\ref{lem:quadratic} gives the second inequality. For $q=0$ use zero weights. The first inequality follows from independence between sets and mutual exclusion within a set.
\end{proof}

In the elementary algorithm the sets will have at most $\Delta$ copies. Start with probability $p$ per copy, with $\Delta p\le1$. Only constantly many sets remain fractional, so all their joint outcomes can be enumerated.

\subsection{The Geometry of Simultaneous Openings}
Call a nonempty set of at most $\Delta$ active copies isolated if its distance to its complement is greater than twice its diameter. The maximal such sets partition the copies. Indeed, two intersecting isolated sets are nested, as one with at least as large a diameter must contain the other. A location with multiplicity at most $\Delta$ is itself isolated, and an isolated set cannot split a location. All isolated sets can be enumerated as nearest prefixes from their members.

Write $C_i$ for the member of the partition containing $i$. We have $C_i\subseteq M_i$. Let $h_i$ be a $(\Delta+1)$st nearest copy to $i$. Call $S$ protected if it lies in one set of the partition. Otherwise
\begin{equation}\label{eq:gridlocal}
 d_h^a\le L_\Delta V_S\qquad(i\in S,\ h\in M_i\cup\{h_i\})
\end{equation}
for a constant $L_\Delta$. To see this, start with the ball of radius $R=2\max_{j\in S}d_j$ at $i$, which contains $S$. If this ball has at most $\Delta$ copies it cannot be isolated. An outside copy lies at distance at most $R+2\cdot2R=5R$ from $i$. Repeat with radius $5R$ until the ball has at least $\Delta+1$ copies, in at most $\Delta$ expansions. As $\max d_j^a\le \Delta V_S$, we can take $L_\Delta=\Delta(1+2\cdot5^\Delta)^a$.

Let $0<\theta<1/100$ be a small constant. Apply Corollary~\ref{lem:gridcompress} to the statistics specified below, with $\gamma$ sufficiently small depending on $\Delta,\theta$. Expectations in the following construction refer to the compressed distribution. It has constant support and all expectations are computed exactly. In each outcome temporarily consider only the proposed sources open. Write
\[
 I_i=\sum_{h\in C_i} Z_h,\quad
 T_i=\sum_{h\in M_i} Z_h,\quad
 L_i=T_i+\theta Z_{h_i}\one_{\{|C_i|<\Delta\}} .
\]
The preliminary extent of erasure is $\min(1,L_i)$. In particular $I_i\in\{0,1\}$ and $I_i\le\min(1,L_i)$. For $|C_i|=\Delta$ there is never a collision. Otherwise the loss $L_i-\min(1,L_i)$ is bounded by the sum of the pair products of distinct proposals in $M_i\cup\{h_i\}$. Pairs in the same set vanish.

\paragraph{Balancing the erasures.}\label{par:balance}
For protected demands define weights on the targets by
\[
 \omega_i=\sum_{\substack{j:\ S_j\text{ protected}\\i\in S_j}} g\mu_j .
\]
We will choose erasure extents $e_i$ depending on the outcome such that
\begin{align}
 I_i\le e_i&\le\min(1,L_i),&
 e_i&\ge(1-4\theta)\min(1,L_i),\notag\\
 \sum_i\E e_i&=\Delta p\,N',&
 \sum_i\omega_i\E e_i&\le\Delta p\sum_i \omega_i,\label{eq:gridbalance}
\end{align}
where $N'$ is the current number of active copies. In addition the expected number of proposed sources is $pN'$, by preserving this linear statistic.

Here are the details of the balancing step. Process separately every class with $|C_i|=c$, of size $N_c$. Preserve the sums of $I_i$ both with and without weights $\omega_i$. For $c=\Delta$ take $e_i=I_i$. For $c<\Delta$, set $d=\Delta-c$. Divide the class into a lower and an upper half by weight, splitting a median in half when necessary. Let $\omega_*$ be a median and write $f_i=\min(1,L_i)-I_i$. For the sums of $L_i-I_i$ over each half preserve both the unweighted aggregate and the aggregate with weights $|\omega_i-\omega_*|$. Each expectation is $(d+\theta)p$ times the corresponding total weight. Also control the sums of pair products bounding collisions, using those same weights. By Corollary~\ref{lem:gridcompress} with $\gamma\binom{\Delta+1}{2}\le\theta/4$, the aggregates of $\E f_i$ are between $(d+3\theta/4)p$ and $(d+\theta)p$ times the corresponding weight.

The excess $D=\sum_i\E f_i-dpN_c$ is between $3\theta pN_c/4$ and $\theta pN_c$, where sums here are over the class. Reduce $f_i$ in the upper half by the common fraction $\lambda=D/\sum_{\rm upper}\E f_i$. We have
\[
 \frac{\theta}{d+\theta}\le\lambda\le\frac{2\theta}{d}\le4\theta .
\]
Take $e_i=I_i$ plus the remaining part of $f_i$, averaging the two parts of a split median. The total external erasure is now $dpN_c$ in expectation. Its positive deviation-weighted sum above $\omega_*$ is at most $dp\sum_{\rm upper}(\omega_i-\omega_*)$ by the lower bound on $\lambda$. Its absolute deviation-weighted sum below $\omega_*$ is at least $dp\sum_{\rm lower}(\omega_*-\omega_i)$. Adding back the median times the total yields~\eqref{eq:gridbalance}.

\subsection{The Charge and the Service of a Batch}\label{sec:gridbatch}
In an outcome the residual active mass at $i$ is $g(1-e_i)$. With a direct hit send the whole demand to one direct source. Otherwise retain the surviving assignments and the old backup. If an ordinary source in $M_i$ was proposed, apply the single-opening split to $ge_i$ using one such source. If only the extra source triggered the erasure, send all of $ge_i$ there for an unprotected demand. For a protected demand send $ge_i(1-\mu)$ to the old backup and drop the rest. This last case requires $y<1$, since a full protected set has $M_i=C_i=S$ and uses no extra trigger.

Make one small change to this rule. For an unprotected demand keep a $\theta$ fraction of the service that the ordinary split would drop and send it to the triggering source. This pays for direct hits that coincide. The source is near the demand by~\eqref{eq:gridlocal}.

\paragraph{Service of protected demands.}
For a protected $S$, all members of $S$ are in $M_i$ for each $i\in S$. Thus $w_i=y$ and every external split uses only backup and omission. If $y=1$ then $S=C_i=M_i$ and there are no external erasures. On any direct hit all its targets have $I_i=1$. Thus the service change is exactly
\[
 \left(u+\mu y\right)\sum_{h\in S}Z_h -\mu g\sum_{i\in S}e_i .
\]
Preserve the sum of the first terms as a linear statistic. Its original expectation equals $p\Delta\mu y$ per demand, since $s(u+\mu y)=\Delta\mu y$ when $y<1$, and both sides vanish when $y=1$. The bound with weights $\omega_i$ in~\eqref{eq:gridbalance} suffices to guarantee that the total expected service does not decrease.

\paragraph{Service of unprotected demands.}
Let $G$ and $L$ be the sums of the gains and the absolute losses of service in the individual proposals, before keeping the extra fraction $\theta$. Both are linear in the indicators, with $G=u\sum_{h\in S}Z_h$. Without a direct hit the loss is at most $(1-\theta)L$ since we use at most one split at each target, on mass at most $g$. With $b'$ direct hits the gain is $u$ if $b'>0$. Since $b'-1\le\binom{b'}2$ when $b'>0$, in either case the service change is at least
\begin{equation}\label{eq:gridservice}
 G-(1-\theta)L-u\sum_{\{v,w\}\subseteq S}Z_vZ_w .
\end{equation}
Preserve the aggregate linear terms over unprotected demands, and control the sum of the pair terms by Corollary~\ref{lem:gridcompress}. Initially $\E G=\E L=psu$ by Lemma~\ref{lem:gridfirst}. Hence the expected total change after compression is at least $p(\theta-\gamma\binom{\Delta}{2})\sum_{j\text{ unprotected}}u_j\ge0$ for sufficiently small $\gamma$. We use $s\ge1$ for every such demand.

\paragraph{Charge of all demands.}
We give the explicit error estimate to account for demands whose permanent distance is much larger than all active distances. Write $H=\bigcup_{i\in S}(M_i\cup\{h_i\})$, $B=A V_S+rb$ for the old charge, and $P_H=\sum_{\{v,w\}\subseteq H}Z_vZ_w$. Denote by $D_h$ the change in charge of a single opening. There is a constant $C_\Delta$ depending only on $\Delta$ such that the actual change at coefficient $A$ is at most
\begin{equation}\label{eq:gridcost}
 \sum_{h\in H} Z_hD_h+
 C_\Delta B\left(\theta\sum_{h\in H}Z_h+P_H\right).
\end{equation}
If no source is proposed in $H$, nothing changes. For one source, the direct case is exact. In the other cases an ordinary trigger erases extent between $1-4\theta$ and one, so the possible loss of the previous saving on active mass is at most $4\theta A V_S$. An extra trigger erases at most $\theta$. For unprotected demands, its cost and the cost of the additional service at an ordinary source are bounded using~\eqref{eq:gridlocal}. For protected demands an extra trigger pays from the old backup, at most $\theta rb/(1-y)\le\Delta\theta rb$ in total if $y<1$. These are all first-order errors. For two or more sources each single-opening change is bounded below by $-B$ and the actual positive charge is at most a constant times $B$. Indeed a direct assignment costs at most $\Delta V_S$, every ordinary replacement sent to a new source obeys~\eqref{eq:gridlocal}, and all old-backup increments together cost at most $\Delta rb$. The other assignments use~\eqref{eq:gridlocal}. Thus, for example, $C_\Delta=100(\Delta+1)^3(L_\Delta+10)$ suffices. This proves~\eqref{eq:gridcost}.

Preserve both summed linear terms in~\eqref{eq:gridcost} and bound the aggregate of $BP_H$ by Corollary~\ref{lem:gridcompress}. With $\gamma\le\theta$ and using~\eqref{eq:grid-uniform}, the expected charge of the batch is bounded by
\begin{equation}\label{eq:gridphase}
 (1+C'_\Delta\theta p)\sum_j B_j
          -p\Delta(A-A_0)\sum_j V_{S_j},
\end{equation}
where $C'_\Delta=2C_\Delta(\Delta+1)^4$ suffices. All statistics used here and in~\eqref{eq:gridbalance} and~\eqref{eq:gridservice} are aggregated over demands or one of $\Delta$ classes. Their number depends only on $\Delta$. Thus the compression is simultaneous.

\subsection{Returning to an Integral Set of Copies}\label{sec:return}
Increase $A$ to $A'=A+p\Delta(A-A_0)$. Since retained active cost never increases during the tentative updates,~\eqref{eq:gridphase} shows that the expected charge at the new coefficient is at most $(1+C'_\Delta\theta p)\sum_j B_j$.

Open every source with positive probability in the compressed distribution. Relative to the expected number of proposed sources, this costs only $O_{\theta,\Delta}(1)$ additional sites, even if one uncertain source is near many demands. Average the assignments and the erasures. The active opening left at $i$ is $g(1-\E e_i)$ for each demand. By linearity the new assignments are feasible with total service at least $m$. By~\eqref{eq:gridbalance} the active mass removed is exactly $pN'$, which pays for the expected number of proposals.

Let $\bar z_i$ be the average active mass, $\bar l_{ij}$ the corresponding assignment and $\bar r_j$ the service now given at a nearest permanent site. To vary the masses $z_i$ in $[0,g]$, keep two proportions fixed, taking zero when the denominator vanishes.
\begin{equation}\label{eq:gridratios}
 \kappa_{ij}=\frac{\bar l_{ij}}{\bar z_i},\qquad
 \tau_j=\frac{\bar r_j}{1-\sum_i\bar l_{ij}},\qquad
 l_{ij}=\kappa_{ij}z_i,\qquad r_j=\tau_j\left(1-\sum_i l_{ij}\right).
\end{equation}
These assignments agree with the averages at $\bar z$. They are feasible throughout the box, since each demand has at most $\Delta$ active neighbors and $\Delta g=1$. Total service and charge are affine. Minimize charge preserving total service and $\sum_i z_i$. A vertex has at most two interior coordinates, since any three admit a nonzero direction preserving both sums. Open those copies permanently, transferring their assignments at coefficient one. Keep the copies of mass $g$, delete the zeros and optimize the assignments again. This restores the grid at no extra charge.

\subsection{Finishing with a Constant Number of Phases}
Here we need a residual rounding bound that pays full price for active assignments but leaves assignments to permanent sites at coefficient one.

\begin{lemma}\label{lem:gridfinish}
For any such state with at least one permanent site there is a deterministic algorithm using at most the current number of permanent sites plus the ceiling of the active mass plus two sites, serving $m$ demands at cost at most
\[
 \sum_j b_j r_j+100\sum_j V_{S_j}.
\]
\end{lemma}
\begin{proof}
We detail the modification of the iterative rounding argument of Krishnaswamy, Li and Sandeep. Round each positive distance up to a power of two and keep zero fixed. Give an active edge with rounded distance $D$ charge $25D^a$, so this incurs at most $100$ times its initial cost. Permanent assignments retain their original costs. We may assume at least one permanent site, as this lemma is used after the first phase.

For each partial demand keep a support $F_j$ of active copies and a permanent assignment variable $r_j$. Its service is $y(F_j)+r_j\le1$, its charge the sum of edge charges times openings on $F_j$ plus $b_jr_j$. Start with $F_j=S_j$, dropping all active edges with charge at least $b_j$ into the permanent assignment. Here $y(F)=\sum_{i\in F}y_i$ with $0\le y_i\le1$. Impose the active mass bound rounded up, require total service at least $m$, and always minimize the charge at a vertex.

When a partial demand reaches one, commit to full service. Its first backup charge is $b_j$, guaranteed by a permanent site, its inner set is the remaining $F_j$, and its new objective term is
\[
 \sum_{i\in F_j}25 D_{ij}^a y_i+(1-y(F_j)) b_j .
\]
Drop $r_j$, retaining $y(F_j)\le1$. In general a committed demand has an inner set with this inequality and a backup charge. Whenever that set has mass one, take its largest rounded distance $D$ after deleting zero copies. Make the whole set its support of radius $D$ and set the backup charge to $25D^a$. Its new inner set consists of the copies strictly closer in rounded distance, again with mass at most one. Use the same expression with the new inner set and backup charge. Removing the outer shell preserves the current cost exactly.

Maintain a disjoint collection of representative supports with mass exactly one. On making a new support remove its own previous representative equation if present. If it intersects a different current representative of radius at most $D$, keep that representative and do not insert the new one. Otherwise displace every intersecting representative and insert the new support. All changes preserve the current point of the LP. Delete zero copies when found, reoptimize after changes, and stop when no rule applies. The number of changes is polynomial since each demand is committed once, its supports shrink strictly after the first, and a deleted variable never returns.

A representative of radius $D$ that is displaced by a different demand goes to a representative of radius $D'\le D/2$, at distance at most $D+D'$. Shrinking its own support has the same or a smaller distance bound. At zero radius a displacement to a strictly smaller radius cannot occur. Following displacements gives an opening within $3D$ once all remaining positive copies open, by induction from $D+D'+3D'\le3D$. A demand initially blocked by another representative travels at most $2D$ first, so it finds an opening within $5D$. If a representative shrinks and is then blocked, the new blocking support intersects the shrunken set and has radius at most half the old radius, giving the same displacement bound. Hence every committed demand can use all positive inner assignments and pay at most its backup charge for the rest. For a demand still at its original backup the permanent site is available. These statements hold also at zero distances.

At termination all remaining inner and partial inequalities are slack. On the strictly fractional active variables the disjoint representative equations touching them each use at least two such variables. If the total opening row is tight, subtract the representative rows. The remaining independent row, if any, has integral positive right side after integral entries are removed and also uses at least two remaining variables. The only additional row is total service. Permanent variables with positive entries for partial demands have no tight bounds of their own. Thus with $f$ fractional active entries the rank bound gives $f\le f/2+1$. Open all positive copies. The partial fractional assignments are feasible at their stated charges and the committed demands are served as just shown. The cheapest integral choice of $m$ demands at the actual costs is no more expensive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Take $0<\eps\le1$ and start at $A=A_0+\eps/3$. In each batch the gap $A-A_0$ is multiplied by $1+p\Delta$. If at any time there are at most $\Delta$ active copies, open them all and terminate with the cheapest $m$ assignments, adding at most $\Delta$ sites and never increasing the charge. Otherwise at least one batch is executed and creates a permanent site. Stop when $A\ge100$ and apply Lemma~\ref{lem:gridfinish}. For $p\Delta\le1$ the number $T$ of batches satisfies
\[
 pT\le 1+2\log(300/\eps).
\]
Choose $\theta$ small enough that
\[
 (A_0+\eps/3)\exp(C'_\Delta\theta(1+2\log(300/\eps)))
 \le A_0+\eps .
\]
Then choose $\gamma$ as required by the collision bounds and finally a sufficiently small rational $p>0$. These are fixed constants depending only on $\Delta,\eps$. Each batch adds a constant number of openings. Multiplication of the charge bounds proves the claimed cost. All supports, geometric grids and LP descriptions have polynomial size. The number of batches is bounded by a constant, so the bit sizes remain polynomial for rational input and fixed parameters.
\end{proof}

\section{Preparing a Common Grid with Partial Service}\label{sec:prepare-robust}
The input to Theorem~\ref{thm:grid} can be obtained at a small additional cost. For the full-service case, the preparation in~\cite{OpenAI26} uses separated representatives and coordinates the mass missing from their bundles with the sites that supply it. We retain that idea. For partial service we change the grid in small steps and preserve only one global service equation. Demands of small mass can use every rounded copy of their old assignments. For the other demands we use nested prefixes at a representative, allowing several different target amounts at one representative. The cost comparison uses the original assignment for short distances and these prefixes for the tail.

\begin{theorem}\label{thm:prepare-robust}
For every fixed $\xi>0$ there is an integer $\Delta_0=\Delta_0(\xi)$ with the following property. From an arbitrary feasible solution to the natural LP of cost $V$ we can deterministically obtain a solution satisfying all assignment and service constraints, of cost at most $(1+\xi)V$ with openings in $(1/\Delta_0)\mathbb Z$ and total opening at most $k+O(1)$. This takes polynomial time for fixed $\xi$.
\end{theorem}

We assume $m\ge1$. Cap each site's opening at one and round every positive opening up to an initial mesh $1/D$, with $D\ge|\F|$. This adds at most one unit in total. We may increase $D$ to any fixed threshold. If the resulting opening is below one, pad it to one with further grid copies at any site, staying within the original bound since $k\ge1$. After every change of mesh we may likewise cap each opening at one and pad to a total of at least one. This preserves the grid and feasibility because a demand uses at most one unit at a site. At each step reoptimize the assignments at fixed openings. Split the openings into copies of mass $g=1/D$. A demand $j$ can be served by a nearest prefix $F_j$ of whole copies, of total mass $t_j\le1$, using $\sum_j t_j=m$. This follows by sorting the marginal costs of all these prefixes, since $m/g$ is integral. Use a common tie order. Write $V_j=g\sum_{i\in F_j}d(j,i)^a$ and choose a rational $v_j$ with $V_j^{1/a}\le v_j\le2V_j^{1/a}$, taking zero if $V_j=0$.

\subsection{One Change of Mesh}
Change from $g$ to $g'=1/D'$ with $5/4\le g'/g\le4/3$. We assume that both meshes are sufficiently small. Take a dyadic $\eta\in[(g')^{1/16},2(g')^{1/16}]$ with $\eta\le 1/100$ and put $M=100/\eta$. Our aim is to add $O(g')$ opening, keep total service, and multiply the assignment cost by at most $1+O(\eta)$.

Call a demand dense if $t_j>3/4$. Process dense demands by nondecreasing $v_j$, selecting $j$ as a representative unless an earlier representative $s$ satisfies $d(j,s)\le Mv_j$. Attach $j$ to such an $s$, or to itself if selected. For a representative $s$ let $L_s$ be its distance to the nearest other representative, or $\infty$ if there is none. We have $L_s>Mv_s$. Take as $P_s$ the nearest copies to $s$ within radius $\eta L_s$, up to a total mass of one. These sets are disjoint since intersection would imply $d(s,t)\le\eta(L_s+L_t)\le2\eta d(s,t)$. Their masses $p_s$ satisfy
\[
 p_s\ge t_s-\frac{V_s}{(\eta L_s)^a}\ge0.74 .
\]
For the single representative we have $p_s=1$. Write $U$ for copies outside all $P_s$.

For each $s$ append to $P_s$ its next nearest copies of total mass
\[
 d_s=\min\{1-p_s,\ g\lfloor0.03/g\rfloor\}.
\]
The notation $d_s$ denotes an amount of opening. These copies exist since total opening is at least one. Each appended copy is a slot at $s$. Let $b_s$ be $p_s+d_s$ rounded up to a multiple of $g'$. Add a dummy slot of initial mass $b_s-p_s-d_s$ when this is positive. Thus $b_s\le1$. Dummy slots are never used by demands.

\paragraph{Variables for the rounding.}
Give every copy a variable $w_i$ initially $g$, and every slot a variable $q_{si}$ initially its mass. All variables have bounds $[0,g']$. We impose the local equations
\begin{equation}\label{eq:slot-supply}
 \sum_{i\in P_s}w_i+\sum_{i\text{ a slot at }s}q_{si}=b_s .
\end{equation}
A slot associated with $i\in U$ must be supplied by that copy. Initially we tie $q_{si}=w_i$ at every such occurrence. The only times we will untie them are when we buy all $g'$ of that copy. A slot associated with $i\in P_t$ for $t\ne s$ can use any opening of $P_t$. In fact the total mass of real slots at $s$ is always at most $(4/3)d_s\le0.04$. Every core $P_t$ has available mass at least $0.74-0.04-g'>0.68$ by~\eqref{eq:slot-supply}. Each demand can use the same opening mass, so we test the supply separately for each demand. The distance between a slot $i\in P_t$ and any member of $P_t$ is at most
\[
 2\eta L_t\le\frac{2\eta}{1-\eta}d(s,i)\le3\eta d(s,i).
\]

\paragraph{A new amount of service.}
Define $t'_j$ as a linear or constant expression in these variables.
\begin{enumerate}
\item If $j$ is not dense, take $t'_j=w(F_j)=\sum_{i\in F_j}w_i$. This is at most $(4/3)t_j\le1$.
\item For dense $j$ attached to $s$ with $t_j\le p_s+d_s$, take the first $t_j/g$ copies in the order at $s$. Use their $w_i$ inside $P_s$ and their $q_{si}$ in the appended slots. Let $t'_j$ be the sum of these values. Equation~\eqref{eq:slot-supply} gives $t'_j\le1$. This prefix indeed supplies $t'_j$ since all its slots outside $P_s$ use other locations or copies in $U$ and each such copy occurs just once in the prefix.
\item For all other dense $j$ take $t'_j=t_j$. Here $d_s\ge0.02$ and there is another representative. The core $P_s$ together with the core of a nearest other representative supplies a whole unit. We bound the distance to both in Lemma~\ref{lem:grid-trunc}.
\end{enumerate}
Initially $t'_j=t_j$ in all cases. The three global linear equations in the rounding preserve $\sum_j t'_j$, the total mass $\sum_i w_i$, and a linear cost defined next.

\subsection{Paying for the New Service}
For a dense demand $j$ define $H_j=1000 M v_j/\eta$. Its truncated linear cost is
\[
 \sum_{i\in F_j} w_i\min\{d(j,i)^a,H_j^a\}.
\]
If $j$ uses a prefix at $s$ in case 2, add a linear tail cost. For each copy $i$ of that prefix, let $z_{ji}$ be the variable used there, either $w_i$ or $q_{si}$. Set
\[
 R_{ji}=d(j,s)+(1+3\eta)d(s,i),\qquad
 \text{tail cost}=\sum_{i\text{ in prefix}} z_{ji}(R_{ji}^a-H_j^a)_+ .
\]
For case 3 the tail cost is zero. A demand in case 1 has linear cost $\sum_{i\in F_j} w_i d(j,i)^a$. Let $C$ be the sum of all these linear costs.

\begin{lemma}\label{lem:grid-trunc}
Initially $C\le(1+O(\eta))\sum_j V_j$. At any later state satisfying the above supply conditions, the total cost of serving $t'_j$ units per demand is at most
\[
 C+\sum_{j\text{ dense}} H_j^a\bigl(|t'_j-t_j|+|w(F_j)-t_j|\bigr).
\]
\end{lemma}
\begin{proof}
In case 2 write $D_\ell$ for the distance of the $\ell$th copy in the original order at $j$. The $\ell$th copy $i$ in the order at $s$ has $d(s,i)\le D_\ell+d(j,s)$, so
\[
 R_{ji}\le(1+3\eta)D_\ell+(2+3\eta)M v_j .
\]
If $R_{ji}>H_j$ this implies $R_{ji}\le(1+5\eta)D_\ell$, including when $H_j=0$. Therefore
\[
 (R_{ji}^a-H_j^a)_+
 \le (D_\ell^a-H_j^a)_+ + ((1+5\eta)^a-1)D_\ell^a .
\]
Initially the prefix weights are $g$ and its length is $|F_j|$. Adding the truncated cost proves the first bound.

For the second bound serve each demand by the cheapest available $t'_j$ units. This one assignment minimizes both the cost truncated at $H_j^a$ and the excess above $H_j^a$, since both are nondecreasing in distance. For the truncated cost we could take the available $w_i$ on $F_j$, drop excess mass or fill the missing $(t'_j-w(F_j))_+$ units at truncated cost at most $H_j^a$ each. For the excess we could instead use the guaranteed prefix, whose distances are bounded by the $R_{ji}$. In case 3, at least $d_s$ original mass in $F_j$ lies outside $P_s$ and $p_s<1$. Thus
\[
 V_j\ge d_s(\eta L_s-d(j,s))_+^a,\qquad
 L_s\le (M+50)v_j/\eta .
\]
The maximum distance from $j$ to either supplying core is at most $Mv_j+(1+\eta)L_s\le H_j$, proving the zero tail bound. Combining these estimates proves the lemma.
\end{proof}

\subsection{Two Rounds of Linear Moves}
We give the rounding with its variance estimate explicitly. Let
\[
 Q=\sum_{j\text{ dense}} V_j\bigl((t'_j-t_j)^2+(w(F_j)-t_j)^2\bigr).
\]
We will end with $Q=O(g')\sum_j V_j$ and at most a constant number of exceptional opening variables.

Here is the calculation used in each round. Suppose each of the two deviations for $j$ is affine in the current coordinates $x_l\in[0,g']$, with coefficient $a_{jl}$ for one such deviation. Suppose a move touches at most $h$ coordinates. Add to the squared deviation the term
\[
 h\sum_l a_{jl}^2 x_l(g'-x_l).
\]
The result is concave on the line of the move, since for its direction $u$,
$(\sum_l a_{jl}u_l)^2\le h\sum_l a_{jl}^2u_l^2$. Use these corrections for all deviations in $Q$ with their weights $V_j$. At each move choose the better of the two endpoints of its feasible interval. This never increases the corrected sum. If the coefficients of each deviation have absolute value and sum of absolute values bounded by constants, the initial correction is $O(h(g')^2)\sum_j V_j$ for that deviation. The weaker bound $O(hg')\sum_j V_j$ also holds if their magnitudes are bounded and their absolute sum is $O(1/g')$.

\paragraph{First round.}
Use one independent coordinate per copy of $U$, shared by all slots at that copy. Each slot supplied by a different core and each dummy slot has its own coordinate. Define the $w_i$ inside a core by distributing its mass in~\eqref{eq:slot-supply} equally over its original copies. This is feasible for every point of the box, since the mass is between $0.68$ and $p_s+0.03+g'$ and
\[
 \frac{g}{p_s}(p_s+0.03+g')\le g'.
\]
The distribution is initially the original one. A single coordinate may occur in many cores, but at most once in each. For either $w(F_j)$ or $t'_j$, the absolute coefficient coming from all the rescaled core pieces is at most
$\sum_s g |F\cap P_s|/p_s\le1/0.74$, where $F$ is the corresponding prefix. Any additional direct coefficient is at most one. Summing the absolute coefficients over all coordinates contributes at most $O(1/g')$ since each core row has at most $0.03/g+1$ slot terms and the explicit prefix itself has at most $1/g$ terms. These bounds apply also to the constant expression in case 3.

While more than three coordinates are interior, choose any four. A nonzero direction on them preserves the three global equations. Move as above with $h=4$ until at most three coordinates are interior. The starting $Q$ was zero, so at this point $Q=O(g')\sum_j V_j$. Materialize each exceptional interior $U$ copy at mass $g'$, provisionally using only its old fractional $w_i$ in the accounting. This adds at most $3g'$ to the actual opening mass. Its individual slot variables may now vary independently in $[0,g']$.

\paragraph{Second round.}
Fix $w_i$ on $U$ and all slot variables tied to nonexceptional $U$ copies. Use the remaining slot variables and the $w_i$ inside cores as coordinates. Keep~\eqref{eq:slot-supply} as an equation in each core. The coefficients of each deviation now have magnitude at most one and at most $1/g$ nonzero entries. In a core with $h_s$ interior coordinates the local degrees of freedom are $(h_s-1)_+$ and a basis is given by transfers between two such coordinates. Whenever the total degrees of freedom exceed three, take four such independent transfers, solve the three homogeneous global equations on their span and move in a nonzero direction. At most eight coordinates change. Using a fresh correction with $h=8$ again gives $Q=O(g')\sum_j V_j$. At termination each row with interior coordinates has at least two, because $b_s$ is a multiple of $g'$. Thus at most six coordinates are interior. Round each remaining interior core opening up to $g'$ while using its former value in the assignment. This costs at most $6g'$ in additional opening. The slot amounts themselves may remain fractional since they describe assignments on available openings.

The three preserved global equations give total service $m$, linear cost equal to its initial value, and actual total opening at most the old total plus $9g'$. By Cauchy--Schwarz,
\begin{align*}
 \sum_{j\text{ dense}} H_j^a
     (|t'_j-t_j|+|w(F_j)-t_j|)
 &\le O(\eta^{-2a})\sqrt{Q\sum_j V_j}\\
 &\le O(\eta^{-4}\sqrt{g'})\sum_j V_j
 \le O(\eta)\sum_j V_j .
\end{align*}
Lemma~\ref{lem:grid-trunc} proves the required bound for one change of mesh.

\begin{proof}[Proof of Theorem~\ref{thm:prepare-robust}]
Start with a sufficiently large fixed denominator $\Delta_0$, depending on $\xi$, and generate larger denominators by replacing $D'$ with $\lfloor4D'/3\rfloor$ until reaching at least $|\F|$. Use the largest as the initial denominator and run the changes in reverse order. All the mesh ratios lie in $[5/4,4/3]$. The sum of the added opening masses after the initial rounding is $O(1/\Delta_0)$ and the sum of the errors $\eta$ is $O(\Delta_0^{-1/16})$, by geometric series. Thus the product of the cost factors is at most $1+\xi$ for sufficiently large $\Delta_0$.

There are $O(\log(2|\F|))$ changes and only polynomially many copies. Each move in a round eliminates an interior coordinate. Directions use at most eight coordinates and a fixed matrix of rational constraints within the round, so common-denominator growth is polynomial as in Lemma~\ref{lem:quadratic}. After each change reoptimize at the new grid, retaining only its integer counts of copies. The bit lengths for the next step therefore depend only on the original distances and the mesh. This proves the theorem.
\end{proof}

\subsection{The Elementary Approximation Guarantees}
We can now obtain both intermediate ratios. Only the combinatorial version of the reduction is needed here. From Section~\ref{sec:reservegain} we use only the general rounding lemma, Lemma~\ref{lem:quadratic}.

\begin{corollary}\label{cor:full-robust}
For every fixed $\eps>0$, there are deterministic polynomial-time $(2+\eps)$- and $(5+\eps)$-approximations for metric $k$-Median and $k$-Means with Outliers, respectively. Both algorithms open at most $k$ sites and serve at least $m$ demands.
\end{corollary}
\begin{proof}
Given any solution of~\eqref{eq:basiclp} of cost $V$, use Theorem~\ref{thm:prepare-robust} and Theorem~\ref{thm:grid} with accuracy $\eps/20$. Round the opening bound of the prepared solution up to the next integer if necessary. The two additive violations sum to $O_\eps(1)$, and the cost is at most
\[
 (A_0+\eps/20)(1+\eps/20)V\le (A_0+\eps/2)V ,
 \qquad A_0=(3^a+1)/2\le5 .
\]
Solving the LP at any opening bound gives an $O_\eps(1)$-additive $(A_0+\eps/2)$-approximation. Since $2^a\le A_0$ for both powers, Theorem~\ref{thm:remove-extra} with accuracy $\eps/2$ gives the claim.
\end{proof}

\section{Tapered Rounding for Both Objectives}\label{sec:taper}
To prove Theorem~\ref{th:pseudo} it suffices to improve Theorem~\ref{thm:grid}, the rounding on a fixed grid. The preparation of the grid, the handling of partial service and the final rounding of the remaining assignments will be the same for both powers.

\begin{theorem}\label{th:sharpgrid}
For $a\in\{1,2\}$ and any fixed $\eps>0$, take $\Delta$ to be a sufficiently large constant integer. Given a feasible LP solution with openings in $(1/\Delta)\mathbb Z$ and cost $V$, one can deterministically serve $m$ demands with at most $k+O_{\eps,\Delta}(1)$ sites at cost at most $(1+(3^a-1)/e+\eps)V$ in polynomial time.
\end{theorem}

Two changes to the nearest-unit rule account for the improvement. First, on a direct hit we can retain a cheap assignment that would otherwise be given up. Second, we decrease the chance of erasing a copy as the source gets farther away. To take advantage of these changes we use the tangent potential of~\cite{OpenAI26}. Its coefficient varies with both the time and the amount of active service left at a demand.

The one-opening estimate, Lemma~\ref{lem:t-ideal}, is the only part of this section that needs a sharper distance inequality. We prove it in Section~\ref{sec:comparison}. In the meantime we use it to implement simultaneous proposals. The technical issue is that averaging assignments changes a quadratic charge even if it preserves each assignment in expectation.

\subsection{The Potential and the Source Sets}
Use the grid state of Section~\ref{sec:grid} with $g=1/\Delta$. Open an arbitrary permanent site initially if necessary. For a demand $j$ let $S$ consist of its active copies, write $c_i=d(j,i)^a$ for the unit cost at any copy $i$, and let $b$ be its unit cost at the nearest permanent site. The quantities needed for this demand are
\[
 y=g|S|,\qquad V=g\sum_{i\in S} c_i,\qquad r=\text{permanent service},\qquad u=1-y-r .
\]
As before let $\mu=u/(1-y)$, taking zero when $y=1$. Start with a cheapest assignment of $m$ units to the initial grid. In this section we carry the assignments from one step to the next.

At time $\xi$ put $x=e^{-\xi}$. Write $A$ for the coefficient as a function of $x$ and $\alpha$ for the value of its tangent at $y$. Specifically, let
\begin{align}
 A(x)&=3^a-(3^a-1)\int_0^1 e^{-tx}\,dt,\qquad B(x)=A'(x),\notag\\
 \alpha&=A(x)+B(x)(y-x),\qquad f=\alpha V+rb .\label{eq:sharp-charge}
\end{align}
Thus $f$ is the charge of this demand. We suppress the argument $x$ of $A,B$. The function $A$ is concave and increasing with $A(0)=1$. Consequently $0<B\le(3^a-1)/2\le4$ and $1\le\alpha\le 1+(3^a-1)/2$. For the latter upper bound use $A(x)\le1+xB(0)$ and distinguish $y\le x$ and $y>x$. At time zero we have $x=1$, so the initial charge uses at most
\[
 \alpha\le A(1)=3^a-(3^a-1)(1-e^{-1})=1+(3^a-1)/e .
\]
For fixed assignments $\dot f=-x(y-x)B'(x)V$. At the end we add a small increasing coefficient of $V$ to pay for the final rounding.

The taper parameter $P$ determines the width of the range in which the erasure probability drops from one to zero. Set
\[
 P=\begin{cases}
 B/2& a=1,\\
 cB/8& a=2,\quad c=4/5 .
 \end{cases}
\]
Both choices satisfy $0<P\le1/2$. Section~\ref{sec:comparison} explains why we decrease the taper for squared costs. In fact the proof holds for every $c\in[4/5,9/10]$. In both cases we use ordinary distances between copies to determine the erasure probabilities.

Use a rational $\widehat P$ with $0<\widehat P\le P$ and $P-\widehat P\le\zeta<1/4$. One-sided rounding will preserve the lower bound on the distance to a source that can be missed. The integral for $B$ gives such a choice by alternating Taylor bounds. For target $i$, let $N_i$ be the smallest radius for which
\[
 q_{hi}=\min\{1,(1-d(i,h)/N_i)_+/\widehat P\},
 \qquad \sum_h gq_{hi}=1.
\]
If $\Delta$ copies are co-located at $i$, take $N_i=0$ and use them directly. There are never more than $\Delta$ active copies at a location. We stop and open all remaining copies when their total number is at most $\Delta$. Otherwise these radii exist by continuity and can be computed by a linear search over the breakpoints in $1/N_i$. We use
\begin{equation}\label{eq:taper-radii}
 \begin{aligned}
 d(i,h)&\le N_i(1-\widehat P q_{hi}) &&\text{if }q_{hi}>0,\\
 d(i,h)&\ge N_i(1-\widehat P q_{hi}) &&\text{if }q_{hi}<1 .
 \end{aligned}
\end{equation}
Choose a set $M_i$ of exactly $\Delta$ sources with these inclusion probabilities, independently for different targets. Such sets exist since the vertices of the unit cube intersected with the equation fixing an integer sum are integral. We use these choices for analysis and describe their deterministic implementation below.

Every possible $M_i$ contains the isolated set $C_i$ of Section~\ref{sec:grid}. If $|C_i|<\Delta$, the radius must exceed twice its diameter to reach the other sources needed. Then every member has marginal one. If $|C_i|=\Delta$ and its diameter is positive, the smallest admissible radius is at most twice the diameter and no outside source is needed. Also $N_i$ is at most twice the distance to the $\Delta$th nearest copy. Consequently~\eqref{eq:gridlocal} still holds for unprotected demands after increasing $L_\Delta$ to $\Delta(1+4\cdot5^\Delta)^a$. For each $i$ with $|C_i|<\Delta$, take the extra source $h_i$ to be any copy among the $\Delta+1$ nearest that is absent from $M_i$.

\subsection{The Effect of One Opening}\label{sec:effect}
Open one source $h$ and erase the copies $i$ with $h\in M_i$. We use $\mathcal D_h$ for an upper bound on the change of $f$ at the current time.

\paragraph{Direct hit.}
If $h\in S$, retain each surviving assignment with $\alpha c_i<c_h$ and serve the rest of the demand at $h$. The active mass can only decrease, so the new tangent coefficient is at most $\alpha$. Relative to serving the entire demand at $h$, each retained assignment saves at least $g(c_h-\alpha c_i)$. We can thus take
\begin{equation}\label{eq:t-direct}
 \mathcal D_h=c_h-f-\sum_{i\in S:\ h\notin M_i}g(c_h-\alpha c_i)_+ .
\end{equation}
The increase in service is still $u$.

\paragraph{Outside opening.}
Use exactly the split from Section~\ref{sec:single}. Its probabilities are computed from the marginal probabilities of the source sets, before choosing these sets. For $i\in S$ write
\[
 w_i=\sum_{t\in S}gq_{ti},\qquad \rho_i=\frac{1-y}{1-w_i}
\]
with $\rho_i=0$ when $w_i=1$, in which case an outside erasure is impossible. Keep the old permanent service. For each erased assignment, the fractions sent to $h$, sent to the old site and dropped are respectively
\[
 1-\rho_i=\frac{y-w_i}{1-w_i},\qquad
 \rho_i(1-\mu)=\frac r{1-w_i},\qquad
 \rho_i\mu=\frac u{1-w_i}.
\]
Let $\delta_h$ and $Y_h$ denote the total mass and cost of the erased assignments of this demand. Their disappearance changes the active charge by
\[
 (\alpha-B\delta_h)(V-Y_h)-\alpha V=-\alpha Y_h-B\delta_h(V-Y_h).
\]
Thus for $h\notin S$ we take
\begin{equation}\label{eq:t-out}
 \mathcal D_h=\sum_{i\in S:\ h\in M_i}g\big[(1-\rho_i)c_h+\rho_i(1-\mu)b\big]
       -\alpha Y_h-B\delta_h(V-Y_h).
\end{equation}
If $S$ is protected then $w_i=y$, so no outside erasure requires service at the new source.

Give each opening rate $g$ and average over the source sets. Since the outside sources erase $i$ at total rate $1-w_i$, the calculation of Lemma~\ref{lem:gridfirst} applies. Outside openings lose $yu$ service and add $yrb$ in permanent cost, both canceled by direct hits. The remaining costs satisfy the following estimate.

\begin{lemma}\label{lem:t-ideal}
For either power, the changes at a single demand satisfy
\begin{equation}\label{eq:drift}
 \dot f+\E\sum_h g\mathcal D_h\le(4g+40\zeta)V .
\end{equation}
\end{lemma}
The errors come from the discreteness of the copies and the rational approximation of $P$. The proof in Section~\ref{sec:comparison} only uses the rule for one opening.
\subsection{Making the Simultaneous Proposals}
We give the implementation, as a bound on expected service alone would leave open the possibility that every low-cost outcome serves too few demands. In what follows subscripts $j$ distinguish different demands and $c_{ij}=d(j,i)^a$. Use a step of length $\ell$ and let $p=g\ell$. The constants implicit in $O_\Delta$ may depend on the grid, but never on the input size or on the distances. Denote the total active cost by $V_{\rm tot}=\sum_j V_j$, and put $Q_j=V_j+r_jb_j$, $Q_{\rm tot}=\sum_jQ_j$.

\paragraph{A short list of graphs.}
For a fixed target, decompose the marginals into at most a polynomial number of sets of size $\Delta$ by the following construction. Arrange the marginal lengths consecutively in $[0,\Delta)$ and take the intervals containing the numbers $u,u+1,\ldots,u+\Delta-1$ for uniform $u\in[0,1)$. Only the intervals between consecutive fractional breakpoints for $u$ matter.

We can reduce the choices to two graphs using just one service equation. Process targets in order. Keep at most two weighted choices for the source sets fixed so far, leaving all later targets independent. Extend each choice by every possible outcome of the next target's interval construction, multiplying the probabilities. For each extension compute the conditional expected total single-opening service change and charge bound, summed over demands and sources with rates $g$. These quantities are explicit since \eqref{eq:t-direct} and \eqref{eq:t-out} have degree at most two in the edge indicators. For an unfixed target only one edge can occur in a term for a given source, and repeated indicators satisfy $I^2=I$.

Preserve the expectation of the first quantity, which is zero, and minimize the expectation of the second over distributions on the extensions. The current distribution is feasible and a vertex uses at most two extensions by normalization and the one service equation. Thus after the last target there are at most two complete graphs. Every target has exactly $\Delta$ incoming sources in either graph. Throughout this construction $\rho_i$ is calculated from the original marginals.

The cost objective uses rational approximations of $\alpha,B$, and direct assignments use the same rational test. With absolute precision $\kappa$ for the coefficients this changes the summed bound at rates $g$ by $O(\kappa)V_{\rm tot}$. Indeed the direct threshold comparison costs at most $\kappa V$ per direct source and their rates sum to $y\le1$. The terms in $Y_h$ and $\delta_h(V-Y_h)$ have summed rates at most $V$ each, in every graph. All service statistics are exact. We keep writing the real coefficients in the estimates, allowing this error.

\paragraph{Options and pair products.}
Each source has one proposal option for each graph in the reduced list. If a graph has weight $\omega$, propose its option at the source with probability $p\omega$. As before, each isolated set permits at most one proposal. A proposal uses the incoming sets and extra sources of its own graph. An erasure is triggered by the source at the tail of the corresponding edge.

Apply Corollary~\ref{lem:gridcompress} to the options. We will need its bound on products of final probabilities even for two options in the same isolated set. There are at most $2\Delta$ nonempty options per set.

Apply the balancing step of Section~\ref{sec:grid} with $I_i,T_i,L_i$ computed from these options. For instance $T_i$ counts proposals whose own graph has an edge to $i$, and $L_i$ adds $\theta$ for every proposal naming the extra source of its graph at $i$ when $|C_i|<\Delta$. Each proposal has at most one of the two roles at $i$. In every graph there are $|C_i|$ internal, $\Delta-|C_i|$ other ordinary, and $\one_{\{|C_i|<\Delta\}}$ extra sources. Thus the original linear expectations in that balancing step are identical. The pair counts used to bound collisions are now at most $\binom{2(\Delta+1)}2$ per target. Choose $\gamma$ sufficiently small. The same calculation gives~\eqref{eq:gridbalance} and preserves the expected proposal count.

For a demand with $S\ne\varnothing$ let $H$ contain the proposal options at sources in $S$, all ordinary options that erase any of $S$, and all extra options at those targets. Thus $|H|\le 2\Delta(\Delta+1)$. All the relevant distances for an unprotected demand have the bound~\eqref{eq:gridlocal}. Demands with $S=\varnothing$ retain their permanent service and need no proposals.

\paragraph{Assignments.}
Use the extents $e_i$ from balancing. On a direct hit choose one direct source and apply the retention test of~\eqref{eq:t-direct} on all residual masses $g(1-e_i)$. Serve the rest there. Without a direct hit retain the residual masses. At each target with an ordinary trigger apply the split of~\eqref{eq:t-out} to the amount $ge_i$ using one such source. If there are only extra triggers at the target, replace $ge_i$ completely at an extra source for an unprotected demand. For a protected demand use the same rule as in Section~\ref{sec:grid}, reserving $ge_i(1-\mu)$ at the old site. As in Section~\ref{sec:gridbatch}, for an unprotected demand send a $\theta$ fraction of the service that an ordinary erasure would drop to the triggering source. This is $\theta g e_i\rho_i\mu$ at target $i$.

For protected demands $C_i\subseteq M_i$ and $\rho_i=1$ whenever an outside erasure is possible. Thus their single-opening service changes sum to zero in each graph separately, and the protected service calculation of Section~\ref{sec:gridbatch} applies without change. For unprotected demands the two-graph distribution therefore still has $\sum_j \E G_j=\sum_j \E L_j=p\sum_j |S_j|u_j$, with gains and losses as in~\eqref{eq:gridservice}. That inequality holds with the pair sum over direct options. Preserving the aggregate linear terms and bounding the sum of pair products ensures nondecreasing expected service for $\gamma\binom{2\Delta}2\le\theta$.

\paragraph{Quantities preserved.}
In addition to all the balancing and service statistics, preserve the aggregate linear bound from the $\mathcal D_h$ and the following two linear statistics, for weights $W_j=Q_j,V_j$:
\[
 \sum_j W_j\sum_{v\in H_j}Z_v.
\]
Control the pair products in these same neighborhoods with weights $Q_j$, as above. For $x_v$ the compressed option probabilities write
\[
 p_j=\sum_{v\in H_j}x_v,\qquad
 P_j'=\sum_{\{v,w\}\subseteq H_j}x_v x_w.
\]
Then $\sum_j W_j p_j=O_\Delta(\ell)\sum_j W_j$ and $\sum_j Q_j P_j'=O_\Delta(\gamma\ell)Q_{\rm tot}$. Finally preserve the two aggregate sums
\begin{equation}\label{eq:t-rate}
 \sum_j\sum_{i\in S_j} g c_{ij}T_i,\qquad
 \sum_j\sum_{i\in S_j} g c_{ij}L_i .
\end{equation}
The first has expectation $\ell V_{\rm tot}$ and the second at most $(1+\theta)\ell V_{\rm tot}$. Control also the sum, weighted by $g c_{ij}$, of all pairs of distinct triggers at $i$ over these incidences. Its expected value is $O_\Delta(\gamma\ell)V_{\rm tot}$. We have imposed only a constant number of aggregate requirements. Thus we can compute the updated assignments on the entire constant support of the compressed distribution.
\subsection{Averaging the Assignments}
Open every source having a positive option after compression. Compared to the expected number of openings, this uses at most a constant number of extra sites. The expected openings are paid for exactly by the erasures in~\eqref{eq:gridbalance}. Write $z_i=g(1-\E e_i)$ and let $l_{ij}\le z_i$ be the average remaining assignment of demand $j$ on copy $i$. Average the permanent assignments as well, moving them to the nearest site now open. Write $\bar V_{\rm tot}$ and $\bar f_j$ for the active cost and the charges on this average assignment at the old time.

\begin{lemma}\label{lem:t-average}
With the choices above,
\begin{align*}
 \bar V_{\rm tot}
 &\le\big(1-\ell+O_\Delta((\theta+\gamma)\ell)\big)V_{\rm tot},\\
 \sum_j\bar f_j
 &\le\sum_j(f_j-\ell\dot f_j)
       +(4g+40\zeta+O_\Delta(\kappa))\ell V_{\rm tot}
       +O_\Delta((\theta+\gamma)\ell)Q_{\rm tot}.
\end{align*}
\end{lemma}
\begin{proof}
For the first bound use $l_{ij}\le g(1-\E e_i)$, and observe that $e_i$ is at least $1-4\theta$ times $T_i$ minus the number of pairs of triggers at $i$. This follows from~\eqref{eq:gridbalance} and the integer inequality $\min(1,T_i)\ge T_i-\binom{T_i}2$. The estimates for~\eqref{eq:t-rate} prove the claim.

First consider the expected charge before averaging the assignments. Fix a demand and its set $H$. When a single option in $H$ occurs the charge change is bounded by its single change estimate with error $O_\Delta(\theta)Q_j$. In detail, the mass retained at a target differs from its full single update by at most $4\theta g$ on an ordinary trigger and by at most $\theta g$ on an extra trigger. The active charge changes by at most $O(\theta)V_j$ since its coefficient has slope at most four. A direct source costs at most $\Delta V_j$ per unit, and extra service and outside assignments of an unprotected demand use~\eqref{eq:gridlocal}. Additional service at the old permanent site costs at most $\Delta r_j b_j$ per unit of erasure because $1-\mu=r_j/(1-y)$ when $y<1$. At $y=1$ there is no such payment. For a direct source use the same rational retention test as in the single change estimate.

With multiple options the error is at most $O_\Delta(Q_j)$ times their number of pairs. Indeed each charged assignment has the same distance bounds and every single change is bounded below by $-O(Q_j)$. With no relevant option the old assignment remains available. The aggregate error is therefore at most
\[
 O_\Delta(1)\sum_j Q_j(\theta p_j+P_j')=O_\Delta((\theta+\gamma)\ell)Q_{\rm tot}.
\]
After compression the error from replacing a coefficient by its rational approximation is $O(\kappa)V_j$ per relevant option. This costs $O(\kappa)\sum_j V_jp_j=O_\Delta(\kappa\ell)V_{\rm tot}$ in all. The preserved aggregate linear bound and Lemma~\ref{lem:t-ideal} give the desired estimate for the mean of the charges.

\paragraph{Why the charge at the mean also works.}
The only nonlinear term is $B y V$. Write $d,W$ for the actual decreases of active mass and active cost in one outcome, suppressing the demand index. They lie in $[0,1]$ and $[0,V]$. For each option $v\in H$ write $d_v,W_v$ for the corresponding decreases if it were the sole proposal, using full ordinary erasures and no extra triggers. These are fixed even when other, unrelated sites are opened. For the three variables $d,W,dW$ the approximation by sums of their respective single changes has the following errors:
\begin{align*}
 \left|\E d-\sum_v x_vd_v\right|&\le O_\Delta(1)(\theta p_j+P_j'),\\
 \left|\E W-\sum_v x_vW_v\right|
 +\left|\E[dW]-\sum_v x_vd_vW_v\right|&\le O_\Delta(V)(\theta p_j+P_j').
\end{align*}
For one proposal this follows from the mass differences just bounded. For two or more, each variable and its single values are bounded by $1,V,V$ respectively, and the number of relevant options is bounded. The increase in the product on averaging is consequently
\begin{align*}
 \E d\,\E W-\E[dW]
 &\le \sum_v(x_v^2-x_v)d_vW_v+\sum_{v\ne w}x_vx_wd_vW_w
     +O_\Delta(V)(\theta p_j+P_j')\\
 &\le O_\Delta(V)(\theta p_j+P_j').
\end{align*}
Here the diagonal terms are nonpositive. Products of probabilities from the \emph{same} isolated set occur in the second sum, which is why the stronger form of compression was used. Multiplying by $B\le4$ and summing proves the second bound.
\end{proof}
\subsection{Restoring the Grid for the Quadratic Charge}
We give details for the charge at the new time $\xi+\ell$, allowing any additional bounded nonnegative linear coefficient of active cost. Write the coefficient in the form $a_0+B y_j$ with $a_0\ge1$, $0\le B\le4$. Let $b_j'$ be the unit cost at the nearest site already open. Express the permanent amount as $\tau_j(1-y_j)$ with $0\le\tau_j\le1$, taking $\tau_j=0$ when $y_j=1$. Hold $\tau_j$ fixed in each of the two stages below. The total service is then affine in the active assignments.

\begin{lemma}\label{lem:t-grid}
The averaged state can be returned to the grid with the same total service, up to a constant number of extra openings, increasing the new total charge by at most
\[
 \big(8g+O_\Delta(\theta+\gamma)\big)\ell V_{\rm tot}
\]
apart from coefficient approximation errors specified below.
\end{lemma}
\begin{proof}
Add to the objective the correction
\[
 B\sum_j\sum_{i\in S_j} c_{ij} l_{ij}(g-l_{ij}).
\]
It vanishes on the grid. Its initial value is bounded by $4g(V_{\rm tot}-\bar V_{\rm tot})$ since $B\le4$ and $l_{ij}(g-l_{ij})\le g(g-l_{ij})$. We need an upper bound on the loss of active cost here. Only ordinary erasures, extra erasures and direct hits can remove active assignments. Preserve also the aggregate linear statistic $\sum_j V_j\sum_{h\in S_j} Z_h$, where $Z_h$ includes every label at $h$. Its original expectation is at most $\ell V_{\rm tot}$. Using $e_i\le L_i$ and~\eqref{eq:t-rate} gives
\[
 V_{\rm tot}-\bar V_{\rm tot}\le (2+\theta)\ell V_{\rm tot}.
\]
Combining the two bounds, the initial correction is at most $4g(2+\theta)\ell V_{\rm tot}$, as required.

\paragraph{Rounding the physical masses.}
Use the same ratios $l_{ij}=\kappa_{ij}z_i$ as in~\eqref{eq:gridratios}. Hold these ratios fixed. For one demand the corrected active charge expands as
\begin{align*}
 &(a_0+B y_j)\sum_i c_{ij}l_{ij}
       +B\sum_i c_{ij} l_{ij}(g-l_{ij})\\
 &\qquad=(a_0+Bg)\sum_i c_{ij}l_{ij}
       +B\sum_{i<t}(c_{ij}+c_{tj})l_{ij}l_{tj}.
\end{align*}
Thus the objective is affine plus $\sum_{i<t} w_{it}z_i z_t$, with
\[
 w_{it}=B\sum_{j:\ i,t\in S_j}(c_{ij}+c_{tj})\kappa_{ij}\kappa_{tj}\ge0,
 \qquad w_i=\sum_{t\ne i}w_{it}.
\]
Add the temporary correction $\theta\sum_i w_i z_i(g-z_i)$. Its initial value is $O_\Delta(\theta\ell)V_{\rm tot}$. To see this, $z_i(g-z_i)\le g^2\E e_i$, and for each $i\in S_j$,
\[
 g^2\sum_{t\in S_j}(c_{ij}+c_{tj})
 \le g c_{ij}+g V_j\le 2V_j .
\]
Moreover $\E e_i\le(1+\theta)p_j$ for $i\in S_j$, since $H_j$ contains all its triggers. Sum over at most $\Delta$ incidences per demand and use the preserved statistic with weights $V_j$.

Apply Lemma~\ref{lem:quadratic} with the two equations fixing $\sum_i z_i$ and total service. Use binary distributions with first probabilities $z_i/g$. The pair weights on these options are $g^2 w_{it}$. Their row sums give exactly the temporary correction with $\delta=\theta$. At termination drop this nonnegative correction. Open the constantly many strictly fractional copies permanently and transfer all their assignments there. Their cost per unit is at most $c_{ij}$, the coefficient of all remaining active units can only decrease, and their individual correction terms vanish. This preserves service. Recompute the nearest permanent costs and the fractions $\tau_j$ for the next stage.

\paragraph{Rounding the assignments.}
Every remaining active copy now has mass $g$. Vary $0\le l_{ij}\le g$ independently with the sole constraint of keeping the total service fixed. This is a single equation with nonnegative coefficients $1-\tau_j$. The corrected objective is affine in each assignment separately, with nonnegative coefficients on products of different assignments. A variable with zero service coefficient can move by itself. Otherwise choose two interior variables and change them in opposite directions, preserving the equation. The objective is concave along this line, so the better endpoint suffices. If one interior assignment remains, open its copy permanently and transfer its assignments as above. This proves the lemma. The individual bounds $y_j\le1$ are automatic throughout both stages, since each $S_j$ contains at most $\Delta$ copies.
\end{proof}
\subsection{Completing the Rounding for Both Objectives}
\begin{proof}[Proof of Theorem~\ref{th:sharpgrid}]
For a small constant $\nu>0$ use the total potential
\[
 \Phi_\xi=\sum_j f_j+\beta_\xi V_{\rm tot},\qquad
 \beta_\xi=\nu e^{\xi/2}.
\]
Stop at the first time $\xi\ge\Lambda=2\log(100/\nu)$. Use a fixed rational step $0<\ell<1/10$. Throughout, $\beta_\xi\le 200$.

To advance the clock in Lemma~\ref{lem:t-average}, note that $\dot f=-x(y-x)B'(x)V$ is affine in $y$ times $V$, with bounded coefficients. The second time derivative of $f$ is bounded in absolute value by a constant times $V$, by the integral definition of $A$. The average active mass of demand $j$ decreases by at most $p_j$, and its active cost by at most $p_jV_j$. Thus advancing time on the average assignments adds
\[
 \ell\sum_j\dot f_j+O_\Delta(\ell^2)V_{\rm tot}
\]
to their unmodified charge. Also
\[
 \beta_{\xi+\ell}\bar V_{\rm tot}
 \le\beta_\xi e^{\ell/2}(1-\ell+O_\Delta((\theta+\gamma)\ell))V_{\rm tot}
 \le\beta_\xi V_{\rm tot}
\]
for sufficiently small $\ell,\theta,\gamma$ at fixed $\Delta$. Apply Lemma~\ref{lem:t-grid} at the advanced time with $a_0=A(x)-xB(x)+\beta_{\xi+\ell}$, using the new $x$. This is at least one by concavity of $A$.

For rational implementation use a rational approximation of the constant part and slope of each affine coefficient within $\ell^2$, clipped to the bounds $a_0\ge1$ and $0\le B\le4$. Use $\kappa\le\ell^2$ also in the single opening calculations. The grid restoration optimizes the same approximating coefficients from start to finish. Hence only the charges at its two ends need comparison with the true coefficients, incurring $O(\ell^2)V_{\rm tot}$ in all since active assignments are supported on the original copies with individual masses at most $g$. Permanent costs are exact. Combining the estimates and using $Q_{\rm tot}\le\Phi_\xi$ gives
\begin{equation}\label{eq:t-final}
 \Phi_{\xi+\ell}\le
 \left(1+\ell\big[12g+40\zeta+O_\Delta(\theta+\gamma+\ell)\big]\right)\Phi_\xi .
\end{equation}

First choose $\nu$ small enough for the desired accuracy. Then choose $\Delta$ sufficiently large and $\zeta$ small. With these fixed choose $\theta$ sufficiently small, then $\gamma$ sufficiently small for the compression and service inequalities, and finally $\ell$ small enough also for the proposal probabilities. In particular the quantity in square brackets can be made at most $\nu/(\Lambda+1)$. Iterating~\eqref{eq:t-final} multiplies the initial potential by at most $e^\nu$. The initial potential is at most $(1+(3^a-1)/e+\nu)$ times the starting assignment cost. At the last step $\beta_\xi\ge100$, so Lemma~\ref{lem:gridfinish} pays for completion from the final potential. Stopping earlier when at most $\Delta$ copies remain only requires opening all of them. In either case keeping the cheapest $m$ demands at their nearest open sites costs at most the fractional assignment. The total service has never decreased.

The initial grid and the total number of steps depend only on accuracy. Every step adds a bounded number of extra sites. Within a step the reductions of graph lists and proposal probabilities have polynomial bit complexity. At each target the conditional expectations use the original rational marginals, products of at most two such marginals and the fixed prefix. The two mixture weights can be recomputed from these numbers and the zero service equation. In grid restoration the linear constraints are fixed throughout each stage, and each endpoint move uses a bounded number of coordinates and the rational directions of Lemma~\ref{lem:quadratic}. Thus the common-denominator argument of Lemma~\ref{lem:quadratic} applies. Between stages we form ratios of quantities of polynomial bit length, only a constant number of times for fixed accuracy. These operations are deterministic.

Taking $\nu$ small enough that $(1+(3^a-1)/e+\nu)e^\nu\le 1+(3^a-1)/e+\eps$ gives Theorem~\ref{th:sharpgrid}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pseudo}]
Apply Theorem~\ref{thm:prepare-robust} with accuracy $\eps/20$ to the given LP solution of cost $V$. Take the final denominator large enough for Theorem~\ref{th:sharpgrid} with the same accuracy. This is possible by increasing the starting denominator in the geometric sequence of Section~\ref{sec:prepare-robust}. Round the prepared opening bound up to an integer. Theorem~\ref{th:sharpgrid} now gives at most $k+O_\eps(1)$ openings and cost at most
\begin{align*}
 \big(1+(3^a-1)/e+\eps/20\big)(1+\eps/20)V
 &\le \big(1+(3^a-1)/e+\eps\big)V ,
\end{align*}
since $1+(3^a-1)/e<4$ and $\eps\le1$. Both steps preserve the required service. This proves the theorem subject to the single-opening estimate, Lemma~\ref{lem:t-ideal}.
\end{proof}

\section{The Cost of One Opening}\label{sec:comparison}
We prove Lemma~\ref{lem:t-ideal}. A convenient feature of the split in Section~\ref{sec:effect} is that both the omission and the cost of old service have disappeared from the comparison. The remaining calculation concerns only the sites used by one demand and the sources that can erase them. For median, the resulting finite inequality is the one in~\cite[Theorem 4.1, Eq.~(4.4)]{OpenAI26}. We give a common proof for both powers.

\subsection{Collecting the Terms of the Charge}
Fix one demand. Write $d_i=d(j,i)$, so that $c_i=d_i^a$. If $y=0$ nothing happens. If $V=0$ all assigned copies have distance zero, so they are co-located, $w_i=y$, and no outside erasure requires service at the new site. The old service terms cancel, proving the claim. Henceforth suppose $V>0$.

Sum~\eqref{eq:t-direct} over direct hits at rate $g$ and take expectations. A copy $i$ survives a hit at $t$ with probability $1-q_{ti}$. We get
\begin{equation}\label{eq:sum-hits}
 \E\sum_{t\in S}g\mathcal D_t=V-y\alpha V-yrb
             -\sum_{i,t\in S}g^2(1-q_{ti})(c_t-\alpha c_i)_+ .
\end{equation}
On outside openings the old service costs $yrb$. For the payment to the new sources define
\[
 U_i=(1-\rho_i)\sum_{h\notin S}gq_{hi}c_h .
\]
Expanding the last two terms of~\eqref{eq:t-out} gives
\begin{align}
 \E\sum_{h\notin S}g\mathcal D_h
 &=yrb+\sum_{i\in S}gU_i-\sum_{i\in S}g(1-w_i)(\alpha c_i+BV)
         +B\E\sum_{h\notin S}g\delta_hY_h .\label{eq:sum-misses}
\end{align}
Indeed, $1-w_i$ is the total outside rate of erasing $i$. In the last term we need the joint rate of erasing two copies. Set
\[
 K_{it}=\sum_{h\notin S}gq_{hi}q_{ht},\qquad s_i=\frac{K_{ii}}{1-w_i},
\]
taking zero if the denominator vanishes. Then $0\le s_i\le1$. Independence applies to distinct targets only, so
\begin{align*}
 \E\sum_{h\notin S}g\delta_hY_h
 &=\sum_{i,t\in S}g^2 K_{it}c_t+
   \sum_{i\in S}g^2 c_i\sum_{h\notin S}g q_{hi}(1-q_{hi})\\
 &\le \sum_{i,t\in S}g^2 K_{it}c_t+gV .
\end{align*}

To see why the potential has the form in~\eqref{eq:sharp-charge}, integrate the derivative of $t e^{-tx}$ and use $x\int_0^1 e^{-tx}\,dt=1-e^{-x}$. This gives
\begin{align*}
 (1+x)\int_0^1 e^{-tx}\,dt-x\int_0^1 t e^{-tx}\,dt
 &=\big[t e^{-tx}\big]_0^1+1-e^{-x}=1,\\
 (1+x)A+xB-1&=(1+x)3^a-(3^a-1)-1=3^a x .
\end{align*}
Differentiating the second identity gives $A+(2+x)B+xB'=3^a$. Hence
\begin{align*}
 (1+y)\alpha+yB-1+x(y-x)B'
 &= (1+x)A+xB-1+(y-x)\big(A+(2+x)B+xB'\big)+B(y-x)^2\\
 &=3^a y+B(y-x)^2 .
\end{align*}
Adding $\dot f=-x(y-x)B'V$ to~\eqref{eq:sum-hits} and~\eqref{eq:sum-misses} now yields
\begin{align}
 \dot f+\E\sum_h g\mathcal D_h
 &\le BgV-\big[3^a y+B(y-x)^2\big]V
       +\sum_{i\in S}g\big[U_i+w_i(\alpha c_i+BV)\big]\notag\\
 &\quad+\sum_{i,t\in S}g^2\big[BK_{it}c_t-(1-q_{ti})(c_t-\alpha c_i)_+\big].
 \label{eq:collected}
\end{align}

\subsection{Normalizing the Distances}
Let $i,t$ be independent uniform indices of $S$, and write
\[
 \bar d=(V/y)^{1/a},\qquad D_i=d_i/\bar d,\qquad R_i=N_i/\bar d,\qquad r_i=w_i/y .
\]
Then $\E_iD_i^a=1$, $r_i=\E_t q_{ti}$ and, by~\eqref{eq:taper-radii} and $\widehat P\le P$,
\begin{equation}\label{eq:source-radius}
 R_i(1-Pq_{ti})\le R_i(1-\widehat Pq_{ti})\le D_i+D_t
 \qquad\text{whenever }q_{ti}<1 .
\end{equation}

For an outside erasure the triangle inequality gives $d_h\le d_i+N_i(1-\widehat P q_{hi})$. Bound its $a$th power by the chord as a function of $q_{hi}\in[0,1]$. The mean of $q_{hi}$ under weights $gq_{hi}/(1-w_i)$ is $s_i$. Since $(1-\rho_i)(1-w_i)=y-w_i$ and $y\bar d^a=V$, we obtain
\begin{align*}
 U_i/V&\le (1-r_i)\left[(1-s_i)(D_i+R_i)^a+
                 s_i\big(D_i+(1-\widehat P)R_i\big)^a\right].
\end{align*}
The two sides vanish when $w_i=1$. For median this chord is exact. For means the interpolation is between the two squared distances.

Replacing $\widehat P$ by $P$ on the right costs at most $40\zeta$ on average. Indeed, by~\eqref{eq:source-radius} and $P\le1/2$,
\[
 (1-r_i)R_i^a\le 2^a\E_t(1-q_{ti})(D_i+D_t)^a
             \le 2^{2a-1}(D_i^a+1).
\]
For median the error is therefore at most $4\zeta$. For means, the difference of the two squares is bounded by $2\zeta R_i(D_i+R_i)$. The mean of $(1-r_i)R_i^2$ is at most $16$, and the mean of $(1-r_i)D_iR_i$ is at most $4$ by Cauchy--Schwarz.

For the joint term use $2K_{it}\le K_{ii}+K_{tt}$, which follows by squaring $q_{hi}-q_{ht}$. This gives
\[
 \E_{i,t}K_{it}D_t^a
 \le\tfrac12\E_i K_{ii}(1+D_i^a)
 =\tfrac12\E_i s_i(1-yr_i)(1+D_i^a).
\]
Divide the positive sum and the double sum in~\eqref{eq:collected} by $yV$. Since $g/y=1/|S|$, they are bounded, up to $40\zeta$, by the average over $i$ of the interpolation with weights $1-s_i,s_i$ between the following two expressions at $s=0,1$:
\begin{align}
 L_i(s)={}&(1-r_i)\big(D_i+(1-Ps)R_i\big)^a
            +r_i(\alpha D_i^a+By)\notag\\
 &+\tfrac B2s(1-yr_i)(D_i^a+1)-\E_t(1-q_{ti})(D_t^a-\alpha D_i^a)_+ .\label{eq:row}
\end{align}
It remains to show that this average is at most $3^a+B(y-x)^2/y$. After multiplication by $yV$ the negative term in~\eqref{eq:collected} then cancels it, leaving at most $(4g+40\zeta)V$ since $B\le4$ and $y\le1$.

\subsection{Conditioning on Sources That Can Miss a Copy}
Fix $i$. The radius bound~\eqref{eq:source-radius} applies precisely to the sources with $q_{ti}<1$. Write $q=q_{ti}$, $d=D_i$ and, locally in this comparison, let
\[
 \lambda=\Pr_t[q<1],\qquad u=\E_t[q\mid q<1],\qquad z=(R_i(1-Pu)-d)_+ .
\]
If $\lambda=0$ set $u=z=0$. We have $r_i=1-\lambda(1-u)$. When $\lambda>0$, averaging~\eqref{eq:source-radius} and applying Jensen's inequality gives
\[
 z\le \E_t[D_t\mid q<1],\qquad
 \lambda z^a\le \E_t[D_t^a\one_{\{q<1\}}]\le1 .
\]
In the first term of~\eqref{eq:row} we can thus upper bound $R_i$ by $(d+z)/(1-Pu)$ when its coefficient is positive. For the last term,
\begin{align*}
 \E_t(1-q)(D_t^a-\alpha d^a)_+
 &\ge\lambda\E_t\left[(1-q)\big((R_i(1-Pq)-d)_+^a-\alpha d^a\big)_+\mid q<1\right]\\
 &\ge\lambda(1-u)(z^a-\alpha d^a)_+ .
\end{align*}
Both factors in the conditional expectation are nonincreasing in $q$, so their covariance is nonnegative. To see this, take two independent samples and average the product of the two differences. The second factor is also convex, so its mean is at least its value at $u$. When $\lambda=0$ the first and last terms of~\eqref{eq:row} vanish.

The remaining sources have $q=1$. If the other sources already account for most of the moment $\E_tD_t^a=1$, these remaining sources must have small distances on average. For any $H,J\ge0$ write $h(v)=(H-Jv)_+$. Restricting to $q=1$ gives
\begin{align}
 \E_t h(D_t^a)
 &\ge \big((1-\lambda)H-J\E_t[D_t^a\one_{\{q=1\}}]\big)_+\notag\\
 &\ge \big((1-\lambda)H-J(1-\lambda z^a)\big)_+ .\label{eq:transfer}
\end{align}
We will subtract $h(D_i^a)$ at the current index. This costs nothing on average, as $i$ and $t$ have the same distribution.

\begin{lemma}\label{lem:scalar}
Suppose $0\le x,y,u,\lambda\le1$, $s\in\{0,1\}$, $d,z\ge0$ and $\lambda z^a\le1$. Take $\alpha,B,P$ from Section~\ref{sec:taper}, put $X=1-x$ and $r=1-\lambda(1-u)$, and use
\[
\begin{array}{c|ccc}
 a&H&J&\psi(v)\\\hline
 1&0.39-0.10X-0.29X^2&1&0.82+0.18v\\
 2&12/25&2&1
\end{array}
\]
where all decimals are exact. Then
\begin{align}
 &\lambda(1-u)\left[\left(d+(1-Ps)\frac{d+z}{1-Pu}\right)^a-(z^a-\alpha d^a)_+\right]\notag\\
 &\quad +r(\alpha d^a+By)+\tfrac B2s(1-yr)(d^a+1)
       +h(d^a)-\big((1-\lambda)H-J(1-\lambda z^a)\big)_+\notag\\
 &\hspace{10em}\le 3^{a-1}(2d^a+1)+B(y-x)^2\psi(d^a).\label{eq:scalar}
\end{align}
\end{lemma}

Appendix~\ref{sec:certificates} proves this lemma by exact polynomial inequalities. Its right side is chosen so that $\E_i\psi(D_i^a)=1$ and $3^{a-1}\E_i(2D_i^a+1)=3^a$. Applying the lemma and~\eqref{eq:transfer} gives, for either $s$,
\[
 L_i(s)\le 3^{a-1}(2D_i^a+1)+B(y-x)^2\psi(D_i^a)+\E_t h(D_t^a)-h(D_i^a).
\]
The same bound holds for their interpolation. Averaging over $i$ gives $3^a+B(y-x)^2\le3^a+B(y-x)^2/y$, completing the proof of Lemma~\ref{lem:t-ideal}.

\paragraph{Why the two tapers differ.}
The median choice corresponds to $P=\int_0^1te^{-tx}\,dt$. Substituting this same $P$ for squared distances would amount to taking $c=1$. It already fails in~\eqref{eq:scalar}. Set $a=2$, $x=y=d=z=\lambda=1$ and $s=0$. Both correction terms vanish. The left side becomes
\[
 F(u)=(1-u)\left(1+\frac{2}{1-Pu}\right)^2+u(A(1)+B(1)).
\]
The right side is $9=F(0)$. Since $B(1)=8(1-2/e)$, at $c=1$ we have
\[
 F'(0)=12P-9+A(1)+B(1)=12-32/e>0 .
\]
Thus the estimate fails for arbitrarily small positive $u$. This explains the change in the comparison used here.

\section{Closing Centers in the Geometric Algorithms}\label{sec:structure}
We now prove the approximation schemes of Theorem~\ref{thm:main}. Our first goal is to partition a doubling metric and solve a standard clustering problem in each part. If we knew that the optimal assignments never crossed between parts, we would still need to decide how many centers to open and which points to keep in each part. Before addressing these questions, we show how to handle the assignments that do cross.

The starting point is the same as in Section~\ref{sec:locate}. A cluster of size $q_i$ can be moved to another center at additional distance $r_i$ per point, or replaced by $q_i$ former outliers. Previously we knew how many centers we needed to close and could assume that doing so was expensive. Here we need to find out how many centers we can close cheaply. These openings will be used to repair assignments across the partition.

We work with the discrete problem first. Recall the notation of Section~\ref{sec:locate}. The optimal centers $O=\{c_1,\ldots,c_k\}$ serve $I=X\setminus Z$ at cost $P=\opt(k)>0$. The $q_i$ points in $P_i$ have total cost $f_i=\sum_{x\in P_i} b_x^a$, where $b_x=d(x,O)$. Let $r_i$ be the distance from $c_i$ to its nearest other center in $O$, with $r_1=\infty$ for $k=1$. Write $d_1\le\cdots\le d_z$ for the distances $b_x$ of the outliers $x\in Z$ in sorted order. We assume $0<\delta\le10^{-3}$. In this section and the next we need only the triangle inequality.

\subsection{Two Thresholds}
We guess an upper bound $U\in[P,2P]$, the cost $t$ of a replacement, and a bound $H_0$ on the number of centers we might close. We will see in Section~\ref{sec:fastnets} how to try just $O(\log^3(2N))$ triples. Write $B(v,r)$ for the closed ball of radius $r$ about $v$.

\paragraph{The cost of a replacement.}
We use the threshold of~\eqref{eq:high-dual} with two changes. We cap it at $U$, since even the most expensive inlier costs at most $P$, and we round down to a geometric sequence to reduce the number of guesses. For $z>0$ let
\begin{equation}\label{eq:threshold}
 t_*=\min\left\{U,\ \min_{1\le j\le z}\max\{d_j^a,U/j\}\right\}.
\end{equation}
For $z=0$ take $t_*=U$. Choose $t=T^a$ from $U,U/2,U/4,\ldots$ so that $t\le t_*<2t$. Since $t_*\ge U/n$, there are at most $1+\lceil\log_2 n\rceil$ choices. Every inlier has $b_x^a\le t_*$ by the ordering of the distances and $P\le U$. Moreover,
\begin{equation}\label{eq:supply}
 |\{x\in Z:b_x<T\}|\le U/t,
 \qquad |\{x\in Z:b_x^a\le2t\}|\ge U/(2t)\quad\text{if }t<U .
\end{equation}
Indeed, if the count $i$ on the left exceeded $U/t$, both $d_i^a$ and $U/i$ would be smaller than $t$. For $t<U$, a minimizing $j$ in~\eqref{eq:threshold} witnesses the second bound. At $t=U$ we can afford to lose strictly fewer than one demand and need no replacements.

The first inequality limits the contribution of outliers near the optimum. The second lets us serve new demands after changing the centers. Both remain useful when many distances coincide.

\paragraph{How many centers can we afford to close?}
Closing $c_i$ leaves two choices. Its inliers can go to another center at an additional distance of at most $r_i$ each, or they can be replaced at distance at most $(2t)^{1/a}$ when replacements are needed. Order the centers by increasing $w_i=q_i\min\{T,r_i\}^a$. Let $h$ be the largest $j\in\{1,\ldots,k\}$ for which $jw_j\le\delta^a U$, taking $h=0$ if none exists. Guess the least power of two $H_0\ge h+1$ and set
\begin{equation}\label{eq:prices}
 p=\frac{\delta^a U}{H_0}.
 \qquad\text{Then}\qquad
 \sum_{i\le h}w_i\le\delta^a U,\qquad
 |\{i:w_i\le p\}|\le h .
\end{equation}
For $h>0$ the first bound follows from $\sum_{i\le h}w_i\le hw_h\le\delta^a U$. For the second, if $h<k$, maximality of $h$ gives
\[
 w_{h+1}>\frac{\delta^a U}{h+1}\ge\frac{\delta^a U}{H_0}=p.
\] The first bound pays for closing centers, while the second limits the number of centers that will be difficult to locate.

\begin{lemma}\label{lem:close}
There is a set $J\subseteq\{1,\ldots,h\}$ with $|J|+1\ge(h+1)/6$ such that after deleting these centers the survivors $O'$ can serve a set $I'\subseteq I$ with
\begin{align*}
 |I\setminus I'|&\le\delta^a U/t,&
 b'_x&\le3T\quad(x\in I'),&
 \sum_{x\in I'}(b'_x)^a&\le(1+5\delta)P ,
\end{align*}
where $b'_x$ is the new assignment distance. If $t<U$, a set $Y$ of at least $U/(4t)$ original outliers has distance at most $(2t)^{1/a}$ to $O'$. For $t=U$ we have $I'=I$.
\end{lemma}
\begin{proof}
Let $Y_0$ consist of the outliers with $b_x^a\le2t$ when $t<U$, and take $Y_0=\emptyset$ otherwise. Apply Lemma~\ref{lem:simclose} to $Y_0$ and the first $h$ centers. Let $J$ index the closed centers and let $Y$ consist of the points of $Y_0$ whose assigned center survives. Then
\[
 |J|+1\ge\lfloor h/6\rfloor+1\ge(h+1)/6,\qquad
 |Y|\ge |Y_0|/2\ge U/(4t)\quad\text{if }t<U.
\]
For each deleted center with $r_i\le T$, move its inliers to its designated neighbor, which survives. For $r_i>T$ drop its inliers. All others keep their assignments. The number dropped is at most $\sum_{i\le h}w_i/t\le\delta^a U/t$, which is less than one when $t=U$. The distance of every retained demand increases by at most $T$, and Minkowski's inequality gives
\begin{align*}
 \left(\sum_{x\in I'} (b'_x)^a\right)^{1/a}
 &\le P^{1/a}+\left(\sum_{i\in J:\,r_i\le T} q_i r_i^a\right)^{1/a}\\
 &\le P^{1/a}+\delta U^{1/a}\le(1+2\delta)P^{1/a}.
\end{align*}
Since $(1+2\delta)^a\le1+5\delta$, the claim follows.
\end{proof}

Neither $J$ nor the assignments in Lemma~\ref{lem:close} are computed. In particular $h$ can grow with the input. Enumerating the $h$ sites would lose polynomial time.

\subsection{Reference Sites for the Retained Demands}\label{sec:reference-sites}

We need a reference site near each demand that the optimum serves cheaply. There may be many other demands, and the algorithm cannot identify the ones relevant to this estimate. We therefore construct a set of sites using the entire input. The number of these sites can be much larger than $k$. We will only pay for sites near a surviving center, and only when no surviving center can be moved to the site.

We will use the second bound of~\eqref{eq:prices}, together with the local cost bound
\begin{equation}\label{eq:ref-localcost}
 \sum_{x:b_x<T} b_x^a\le P+t\,|\{x\in Z:b_x<T\}|\le P+U\le3P .
\end{equation}

\begin{lemma}\label{lem:reference-sites}
Given $p$ and $T$, one can construct a set $A\subseteq\mathcal F$ in polynomial time with the following properties.
\begin{enumerate}
\item Let $\ell_x$ be any site in $A$ with $d(x,\ell_x)\le2d(x,A)$ and set $L_x=\min\{T/100,d(x,\ell_x)\}$. When $A$ is empty set $L_x=T/100$. Then we have $\sum_{x\in I}L_x^a\le 70000P$.
\item Let $O'$ be any set obtained by deleting at most $h$ optimal centers. Let $H=\{\ell\in A:d(\ell,O')\le T/4\}$ and let $\psi$ map each $\ell\in H$ to a nearest center in $O'$. Then $|H|-|\psi(H)|\le10^9 H_0/\delta^a$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $M=p/10^8$. For each site $v$ consider the least radius $\sigma_v$ such that $\sigma_v^a|X\cap B(v,\sigma_v)|\ge M$. If $d_j(v)$ is the distance to its $j$th closest demand, then
\[
 \sigma_v^a=\min_{1\le j\le n}\max\{d_j(v)^a,M/j\}.
\]
The proof permits approximate radii, approximate one-center solutions and approximate nearest neighbors. This flexibility is used in Section~\ref{sec:fastnets}. Choose $\sigma_v\le s_v\le4\sigma_v$. Process the sites with $s_v\le T/50$ by nondecreasing radius. Reject $v$ if an earlier representative is within $4s_v$, and keep it if none is within $5s_v$. Either decision is allowed between these distances, with a rejecting witness within $5s_v$. Two representatives $v,w$ satisfy $d(v,w)>4\max\{s_v,s_w\}$, so their balls of radii $s_v,s_w$ are disjoint.

The radius test guarantees that a representative has many demands nearby. To locate a site accurately even when their optimal cost is much smaller than $M$, we solve an ordinary one-center problem around each representative. Choose a site $\ell_v$ in $B(v,4s_v)$ attaining at most $32$ times
\[
 \min_{\ell\in\mathcal F\cap B(v,4s_v)}
                  \sum_{x\in X\cap B(v,4s_v)}d(x,\ell)^a .
\]
Take $A$ to be the set of all $\ell_v$. The choice $v$ itself is available, and all the comparisons of radii can be made on their $a$th powers.

\paragraph{Counting representatives near the optimum.}
Write $D_v$ for the distance to the nearest original optimal center. Every $\ell_v\in H$ satisfies $D_v\le4s_v+T/4<T/2$. There are at most $k$ representatives with $D_v\le2s_v$, since their balls of radius $2s_v$ are disjoint. For the rest, let
\[
 \mathcal R=\{v:\text{$v$ is a representative and }2s_v<D_v\le T/2\}.
\]
For $v\in\mathcal R$ and $x\in B(v,s_v)$ we have $s_v<b_x<T$. By disjointness and~\eqref{eq:ref-localcost},
\begin{equation}\label{eq:ref-R}
 M|\mathcal R|\le\sum_{v\in\mathcal R}s_v^a|X\cap B(v,s_v)|
 \le \sum_{x:b_x<T}b_x^a\le 3P,
 \qquad |H|\le k+3P/M.
\end{equation}

\paragraph{A first estimate for each cluster.}
Put $s_i^*=s_{c_i}$. For $q_i>0$ take $s^a=(M+f_i)/q_i$. Each member of $P_i$ outside $B(c_i,s)$ costs at least $s^a$, and hence
\[
 s^a|X\cap B(c_i,s)|\ge q_i s^a-f_i=M,
 \qquad q_i(s_i^*)^a\le16(M+f_i) .
\]
The factor $16$ uses $s_i^*\le4\sigma_{c_i}$. The last inequality holds also for $q_i=0$. If $s_i^*\le T/50$, the greedy rule gives a representative $v$ with $s_v\le s_i^*$ and $d(v,c_i)\le5s_i^*$. Therefore $d(c_i,\ell_v)\le9s_i^*$. If $s_i^*>T/50$, the cap in $L_x$ suffices. In either case
\begin{equation}\label{eq:ref-rough}
 \sum_{x\in P_i}L_x^a
 \le 8f_i+648q_i(s_i^*)^a
 \le 8f_i+10368(M+f_i).
\end{equation}
The first inequality uses $d(x,\ell_x)\le2(b_x+9s_i^*)$ in the first case and $L_x\le T/100$ in the second. The bound still pays a multiple of $M$ for each cluster. We next show that this payment is needed only for a small number of clusters.

\paragraph{Refining the estimate.}
First set aside the indices with $f_i>M$ or $q_i\min\{T,r_i\}^a\le p$. By~\eqref{eq:prices} these number at most $P/M+h$. For every remaining $i$,
\[
 (s_i^*)^a\le\frac{32M}{q_i}<\frac{\min\{T,r_i\}^a}{2500},
 \qquad s_i^*\le\frac1{50}\min\{T,r_i\}.
\]
Fix the representative $v$ given above for this $i$. The entire ball $B(v,4s_v)$ lies within $9s_i^*$ of $c_i$. Hence $c_i$ is the unique nearest optimal center for every point of the ball and $b_x<T$ there. In particular, different such indices use distinct representatives and their enlarged balls are disjoint.

If $d(v,c_i)>2s_v$, then $v\in\mathcal R$. Set aside these indices as well. By~\eqref{eq:ref-R}, we have now set aside at most $h+4P/M$ clusters in total. Using~\eqref{eq:ref-rough} and $hM\le P$, their combined cost is at most
\[
 8P+10368\big((h+4P/M)M+P\big)\le63000P .
\]
For the other indices $c_i$ belongs to $B(v,2s_v)$. Thus we can compare $\ell_v$ to $c_i$ on $B(v,4s_v)$ in the one-center objective. For $x\in P_i$ outside that ball, $b_x\ge2s_v$ and $d(x,\ell_v)\le b_x+6s_v\le4b_x$. Consequently
\[
 \sum_{x\in P_i} L_x^a\le128\sum_{x\in X\cap B(v,4s_v)} b_x^a+64f_i .
\]
Summing over these indices costs at most $448P$ by~\eqref{eq:ref-localcost}. This proves the first assertion.

\paragraph{Counting distinct images.}
Among the indices still under consideration, each surviving $c_i$ has a nearest site in $A$ at distance at most $9s_i^*\le(9/50)\min\{T,r_i\}$. Any such site belongs to $H$ and has $c_i$ as its unique nearest center in $O'$. Thus $\psi(H)$ contains all these centers. There are at least $k-2h-4P/M$ of them. By~\eqref{eq:ref-R},
\[
 |H|-|\psi(H)|\le (k+3P/M)-(k-2h-4P/M)=2h+7P/M\le 10^9 H_0/\delta^a .
\]
\end{proof}

\section{Using a Metric in Which Some Distances Increase}\label{sec:transfer}

Suppose we change the metric so that each fixed short pair usually has nearly the same distance. Rare failures can be arbitrarily costly. For example, if $x$ lies just across a partition boundary from its center, we may lose its entire assignment. We show that two changes suffice. The algorithm moves some demands to their reference sites and includes the distance moved in the cost of serving them. In the analysis we move some optimal centers to those same sites.

Let $D$ be a random metric satisfying the triangle inequality on the locations of $X\cup\F$, possibly induced by mapping them into a larger metric. Allow infinite distances between components. Suppose $D\ge d$ always, and
\begin{equation}\label{eq:pair}
 \Pr[D(v,w)>(1+\kappa)d(v,w)]\le\kappa
 \qquad\text{whenever } d(v,w)\le 3T .
\end{equation}
Call a pair failing the distance test in~\eqref{eq:pair} bad. We may also declare additional pairs bad if each pair at distance at most $3T$ still has probability at most $\kappa$ of being declared bad. No independence is assumed. Take $\kappa=10^{-18}\delta^a$.

\paragraph{The modified instance.}
Use the reference sites $A$ of Lemma~\ref{lem:reference-sites}. For each $x$ with $L_x<T/100$ consider the site $\ell_x$ in that lemma. If $(x,\ell_x)$ is bad, move $x$ to $\ell_x$. Leave all other demands in place. Denote the resulting location by $\widehat x$ and set $l_x=d(x,\widehat x)$. The new cost of serving $x$ at $v$ is
\begin{equation}\label{eq:liftcost}
 \big(l_x+D(\widehat x,v)\big)^a .
\end{equation}
This is an ordinary distance cost if we attach a new leaf by an edge of length $l_x$ at $\widehat x$. A demand costs zero when omitted. By the triangle inequality, every solution of finite cost gives a solution of no greater cost in the original metric, with the same centers and the same inliers.

\begin{theorem}\label{thm:lift}
For the correct guesses, with probability at least $3/4$, the modified instance admits a solution of cost at most $(1+20\delta)P$ with $b$ sites and $s$ inliers, where
\[
 b\le k,\qquad k-b+1\ge H_0/24,\qquad s=m+\lfloor\delta^a U/t\rfloor .
\] Moreover, its sites are within $T/4$ of $O$ in the original metric, and at most $2\delta^a U/t$ members of $I$ have been omitted.
\end{theorem}

\begin{proof}
Fix the comparison of Lemma~\ref{lem:close} before sampling $D$. For $x\in I'$ write $c(x)$ for its assigned center in $O'$. If $t<U$, fix for each $x\in Y$ a center $c(x)\in O'$ within $(2t)^{1/a}$. For $t=U$ take $Y=\emptyset$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small,
    ball/.style={draw=sea!55, fill=pale!60, line width=.6pt},
    fail/.style={densely dashed,amber,thick},
    good/.style={sea,thick,-{Stealth[length=2mm]}},
    site/.style={rectangle,draw=sea,fill=sea,inner sep=2.6pt},
    old/.style={circle,draw=navy,fill=navy,inner sep=2.6pt}]
\begin{scope}
 \draw[ball] (0,0) circle (1.62);
 \coordinate (u) at (-.96,.52);
 \foreach \x/\y in {-.52/.63,-.73/.86,-.49/.26,-1.08/.15,-.79/-.17,.47/-.65,-.34/-.8,.47/-.22,.26/.49,.54/-.10,.94/.22,.88/-.46}
    \fill[navy!52] (\x,\y) circle (1.4pt);
 \draw[fail] (u) -- (0,0);
 \draw[amber,thick] (-.6,.14) -- (-.36,.38) (-.6,.38) -- (-.36,.14);
 \draw[good] (-1.06,-.62) to[bend left=16] (u);
 \fill[navy] (-1.06,-.62) circle (2pt) node[right=1pt] {$x$};
 \node[site,label=left:{$\ell$}] at (u) {};
 \node[old,fill=white,label=below right:{$c$}] at (0,0) {};
 \draw[navy] (-.09,-.09) -- (.09,.09) (-.09,.09) -- (.09,-.09);
 \draw[navy!70] (0,0) -- (43:1.62) node[midway,sloped,above] {\footnotesize $T/4$};
 \node[align=center] at (0,-2.05) {Move $c$ to $\ell$.};
\end{scope}
\begin{scope}[shift={(6.45,0)}]
 \draw[ball] (0,0) circle (1.62);
 \coordinate (u) at (-.97,-.58);
 \coordinate (v) at (.87,.63);
 \foreach \x/\y in {-1.32/-.19,-.80/-.22,-.47/-.61,-.59/-1.03,-.15/-.81,.58/-.61,.85/-.14,.65/.27,.30/.53,.5/1.10,1.16/.32,1.25/.61,.24/1.20,-.48/.84,-.16/.50}
    \fill[navy!52] (\x,\y) circle (1.4pt);
 \draw[fail] (u) -- (0,0);
 \draw[amber,thick] (-.60,-.41) -- (-.36,-.17) (-.6,-.17) -- (-.36,-.41);
 \draw[good] (v) -- (0,0);
 \node[site,label=below:{$\ell$}] at (u) {};
 \node[site,fill=white,label=above:{$\ell'$}] at (v) {};
 \node[old,label=below right:{$c$}] at (0,0) {};
 \node[align=center] at (0,-2.05) {Open $\ell$ and keep $c$ for $\ell'$.};
\end{scope}
\end{tikzpicture}
\caption{A reference site $\ell$ loses its link to the surviving center $c$. Each disk has radius $T/4$ about $c$. The squares are the reference sites choosing $c$. On the left, the center moves and a demand $x$ can use its reference site directly. On the right, an extra opening preserves the good link from $\ell'$ to $c$.}\label{fig:promotion}
\end{figure}

\paragraph{Moving centers.}
Recall $H=\{\ell\in A:d(\ell,O')\le T/4\}$ and let $\psi(\ell)$ be a nearest surviving center. Start with $O'$. For every bad pair $(\ell,\psi(\ell))$, open $\ell$. If $\ell$ is the only site in $H$ mapped to $\psi(\ell)$, close $\psi(\ell)$ at the same time. Otherwise leave it open, as in Figure~\ref{fig:promotion}. We count the openings with multiplicity and identify duplicates at the end. Thus
\begin{enumerate}
 \item each $c\in O'$ is closed with probability at most $\kappa$, and
 \item every $\ell\in H$ is open or has a good link to its still open center $\psi(\ell)$.
\end{enumerate}
Write $C$ for the number of extra openings beyond $|O'|$. A center receiving $j\ge2$ reference sites has $j\le2(j-1)$. Only such sites can add to $C$. Lemma~\ref{lem:reference-sites} therefore gives
\begin{align*}
 \E C &\le 2\kappa\big(|H|-|\psi(H)|\big)
       \le 2\cdot10^9\kappa H_0/\delta^a,\\
 \Pr[C>|J|/2]&\le\frac{2\E C}{|J|+1}\le 5\cdot10^{10}\kappa/\delta^a .
\end{align*}
Here $C>|J|/2$ implies $2C\ge |J|+1$ by integrality. Lemma~\ref{lem:close} gives $|J|+1\ge(h+1)/6\ge H_0/12$, including when $h=0$. In that case the probability bound controls precisely the event that we need any extra opening.

\paragraph{Keeping the inexpensive assignments.}
For $x\in I'\cup Y$ call its assignment disrupted when $x$ moves, $c(x)$ closes in the last step, or $(x,c(x))$ is bad. Each assignment is disrupted with probability at most $3\kappa$. An undisturbed inlier costs at most $(1+\kappa)^a(b'_x)^a$.

Consider a disrupted $x\in I'$ with $b'_x<T/100$ and $L_x<T/100$. We retain it. Indeed $d(\ell_x,O')\le L_x+b'_x<T/4$, so $\ell_x\in H$. If $x$ moved to $\ell_x$ it pays $l_x=L_x$ to get there. Otherwise the link to $\ell_x$ is good. From there it can use the second property above. This bounds its service distance in~\eqref{eq:liftcost} by
\begin{align*}
 l_x+D(\widehat x,\ell_x)+(1+\kappa)d(\ell_x,O')
 &\le(1+\kappa)(L_x+d(\ell_x,c(x)))\\
 &\le(1+\kappa)(2L_x+b'_x).
\end{align*}
In particular the total cost $W$ of these disrupted inliers satisfies
\begin{align*}
 \E W
 &\le 3\kappa(1+\kappa)^a
  \sum_{x\in I'}\big(8L_x^a+2(b'_x)^a\big)
 \le 2\cdot10^6\kappa P .
\end{align*}
The final inequality uses both Lemmas~\ref{lem:close} and~\ref{lem:reference-sites}. Charging $l_x$ only for served demands avoids any need to control movement over the original outliers.
\paragraph{Replacing the remaining disrupted inliers.}
We drop a disrupted $x\in I'$ if $b'_x\ge T/100$ or $L_x\ge T/100$. Let $R$ be the number dropped in this step. Counting all demands meeting either threshold, we get
\begin{align*}
 \E R
 &\le \frac{3\kappa\,100^a}{t}\sum_{x\in I'}\big((b'_x)^a+L_x^a\big)
 \le 3\cdot 10^9\kappa P/t .
\end{align*}
At most $3\kappa |Y|$ members of $Y$ are disrupted in expectation. Markov's inequality and a union bound show that with probability at least $3/4$ we simultaneously have
\[
 C\le |J|/2,\qquad W\le\delta P,\qquad R\le\delta^a U/t,
 \qquad\text{at least $|Y|/2$ members of $Y$ undisturbed}.
\]
In fact the total failure probability is at most
$5\cdot10^{10}\kappa/\delta^a+2\cdot10^6\kappa/\delta+3\cdot10^9\kappa/\delta^a+6\kappa$.

On this event $b\le k-|J|/2$, so $k-b+1\ge(h+1)/12\ge H_0/24$. If $t<U$, replace the lost inliers and add $\lfloor\delta^a U/t\rfloor$ further demands. This uses at most $3\delta^a U/t\le |Y|/2$ undisturbed members of $Y$, each at cost at most $2(1+\kappa)^a t$. If $t=U$ the bounds on all losses and additions are strictly below one. The cost in either case is at most
\begin{align*}
 (1+\kappa)^a\big((1+5\delta)P+6\delta^a U\big)+\delta P
 &\le\big((1+\kappa)^a(1+17\delta)+\delta\big)P\\
 &\le (1+20\delta)P .
\end{align*}
All new sites belong to $H$, proving also the distance assertion.
\end{proof}

\paragraph{The algorithmic consequence.}
The comparison uses the unknown optimum only in the proof. For each guess we construct $A$, sample the new distances and compute~\eqref{eq:liftcost}. It suffices to approximate the modified problem with the original counts. In the next section the two margins in Theorem~\ref{thm:lift} will let us reduce the number of oracle calls.

\section{A Reduction to Ordinary Clustering in Doubling Metrics}\label{sec:ordinary}

We first apply Theorem~\ref{thm:lift} at a single scale. The modified problem splits into regions, and the number of points to serve in each region is unknown. We show how to identify a suitable list of inlier sets using only the geometry of that region.

\subsection{A Family of Partitions}\label{sec:partitions}
Recall that every ball in a metric of doubling dimension $d_0$ can be covered by $2^{d_0}$ balls of half the radius. Hence a ball of radius $R$ contains at most $(4R/s)^{d_0}$ points at mutual distances greater than $s$, provided $R\ge s/2$. Indeed $\lceil\log_2(2R/s)\rceil$ halvings suffice.

In the polynomial-time results a dimension bound need not be supplied with the input. For the near-linear bounds we use the specified dimension bound. For every ball of positive radius $R$ centered at a location and ending at an input distance from it, greedily select a maximal subset at mutual distances greater than $R/2$. The largest cardinality obtained bounds the doubling constant from above, since the selected locations cover by half-radius balls. Intermediate radii have the same contents as smaller tested balls or singletons. Two halvings of $R$ show that the cardinality is at most $2^{2d_0}$. Its binary logarithm rounded up, and increased to at least one, suffices as the dimension bound below.

\begin{lemma}\label{lem:parts}
At any scale $L>0$ we can partition the locations into parts of diameter at most $4L$ such that the probability of separating two locations at distance $b$ is at most $5d_0 b/L$, for $d_0\ge1$. For fixed dimension and any polynomial list of rational scales, a common distribution of polynomial support realizing these bounds at every scale can be constructed deterministically in polynomial time.
\end{lemma}
\begin{proof}
Fix at each scale a maximal set of locations at mutual distances greater than $L$. Process them in random order. Each takes all still unassigned locations within distance $\rho$ for a common radius $\rho$ uniform in $[L,2L]$. Maximality gives coverage.

Fix $x,y$ with $b=d(x,y)\le L$. Order the possible centers $v$ by $\min\{d(v,x),d(v,y)\}$, stopping at $2L$. There are at most $16^{d_0}$ such centers, since they lie within $3L$ of $x$. If the $j$th center separates the pair, the radius lies in an interval of length at most $b$ and that center is first in the random order among the first $j$. These events are independent. Hence the separation probability is at most
\[
 \frac bL\sum_{j=1}^{\lfloor16^{d_0}\rfloor}\frac1j
 \le (1+d_0\ln16)\frac bL\le5d_0 b/L .
\]
The bound is immediate for $b>L$.

\paragraph{A small family of orders.}
Color the net at each scale so that two distinct net points at distance at most $6L$ receive different colors. Greedy coloring uses a palette of $c=\lceil24^{d_0}\rceil+1$ colors by packing. Use a common uniform permutation of the palette at all scales and a fixed order within each color. For any two locations at distance at most $L$ all possible first centers lie within $3L$ of the first location. They therefore have distinct colors. Their relative order is uniform, which is exactly what the proof used. For a common uniform radius ratio $\rho/L$ there are only polynomially many intervals between consecutive breakpoints of the form $d(v,x)/L$. Enumerate the $c!$ orders and one point per interval, with probabilities proportional to interval length. This proves the deterministic support assertion for fixed dimension.

There is also a useful discretization. For a fixed list of $h'$ scales take a common uniform radius ratio from $1+j/q$, $0\le j<q$. In the preceding proof an interval of relative length $b/L$ has probability at most $b/L+1/q$. Consequently the separation probability at a single scale is at most
\[
 5d_0(b/L+1/q).
\]
The resulting family has size at most $c!q$, independently of the number of input locations. We will take $q$ large enough to sum the additive term over all $h'$ scales.
\end{proof}

\subsection{The Reduction}

\begin{theorem}\label{thm:ordinary}
Suppose a metric has doubling dimension at most $d_0\ge1$. Given an ordinary $\alpha$-approximation on subsets of $X$ with the original candidate set and any center bound, one can obtain an $\alpha(1+50\delta)$-approximation with outliers. The number of calls and the additional work are bounded by
\[
 2^{(2d_0/\delta)^{O(d_0)}} (n+|\F|)^{O(1)}
\]
up to polynomial factors in the input bit length. The reduction is deterministic.
\end{theorem}

\begin{proof}
For $z=0$ one call suffices. We can always truncate a returned solution serving more than $m$ demands.

\paragraph{A single partition.}
Choose a dyadic $\bar T\in[T,2T]$. Put $L=20\lceil d_0\rceil\bar T/\kappa$. Apply Lemma~\ref{lem:parts}. Two locations at distance $b\le3T$ are separated with probability at most $5d_0 b/L\le\kappa$. Set $D$ equal to $d$ within each part and to infinity otherwise. This gives~\eqref{eq:pair}.

Assign each original demand $x$ to the part containing $\widehat x$ in Section~\ref{sec:transfer}. This partitions $X$ into sets $X_B$ indexed by parts $B$. Theorem~\ref{thm:lift} gives, for at least one partition in the support, sites $S_B\subseteq B\cap\F$ and inliers $I_B\subseteq X_B$ satisfying
\begin{align}
 \sum_B |S_B|&\le k,\qquad \sum_B |I_B|=m+\lfloor\delta^a U/t\rfloor,\qquad
 \left|I\setminus\bigcup_B I_B\right|\le 2\delta^a U/t,\label{eq:block}\\
 \sum_B\sum_{x\in I_B}d(x,S_B)^a&\le(1+20\delta)P,\qquad
 d(v,O)\le T/4\quad(v\in S_B).\notag
\end{align}
Here we used the original demand locations for the cost, which only lowers~\eqref{eq:liftcost}.

\paragraph{Choosing which points to serve.}
For each part $B$ compute a maximal subset of its candidate sites at mutual distances greater than $\delta\bar T$. Its size is at most $(8L/(\delta\bar T))^{d_0}$. For each nonempty subset $W$ of this set and each $1\le s\le|X_B|$, list the $s$ original demands of $X_B$ closest to $W$. For each $1\le b\le k$ call the ordinary solver on this list with center bound $b$ and candidate set $\F$. Store the cheapest solution for each $(b,s)$, including the empty option $(0,0)$.

To analyze these lists, map every member of $S_B$ to a nearest net point in its part. For $I_B\ne\emptyset$ consider the image $W$ and $s=|I_B|$. Let $I'_B$ be the resulting list. For empty $I_B$ use the empty option. Pair each entering $x\in I'_B\setminus I_B$ with a distinct leaving $y\in I_B\setminus I'_B$. We have
\begin{align}
 d(x,S_B)&\le d(x,W)+\delta\bar T
 \le d(y,W)+\delta\bar T
 \le d(y,S_B)+4\delta T .\label{eq:prefix}
\end{align}
Paying $4\delta T$ on all $m$ assignments could be much too expensive. We only pay on the changed assignments.

Among original inliers, at most $2\delta^a U/t$ can enter by~\eqref{eq:block}. At most $U/t$ original outliers have $b_x<T$. Every other entering $x$ satisfies $d(x,S_B)\ge b_x-T/4\ge3T/4$, so its partner has distance at least $(3/4-4\delta)T$. The number of pairs over all parts is therefore at most
\[
 (1+2\delta^a)U/t+\frac{(1+20\delta)P}{(3/4-4\delta)^a t}\le 5P/t .
\]
Using Minkowski's inequality on~\eqref{eq:prefix} gives
\begin{align*}
 \left(\sum_B\sum_{x\in I'_B} d(x,S_B)^a\right)^{1/a}
 &\le ((1+20\delta)P)^{1/a}+4\delta T(5P/t)^{1/a}\\
 &\le ((1+50\delta)P)^{1/a}.
\end{align*}
For $a=2$ the coefficient of $P^{1/2}$ on the first line is at most $1+19\delta$.

\paragraph{Combining the calls.}
Combine part tables one by one, starting with cost zero at $(0,0)$ and infinity elsewhere. Given the current table $F$ and next table $G$, the new cost at $(b,s)$ is
\[
 \min_{0\le i\le b,\ 0\le j\le s}\{F(b-i,s-j)+G(i,j)\}.
\]
Return the cheapest entry at $s\ge m$, $b\le k$. The demands in distinct parts are disjoint, and repeated openings can be identified. The comparison above uses the calls with $b=|S_B|$ on each nonempty part and proves the claimed cost.

Try every partition in the support supplied by Lemma~\ref{lem:parts}. The only enumeration of nonpolynomial size is that of subsets of the local nets. This proves the running time.
\end{proof}

If the ordinary algorithm succeeds with constant probability, independent repetitions and evaluation of the answers amplify each call. A union bound over the at most $n$ calls in one successful comparison suffices. In particular the ordinary schemes in~\cite{FRS,CAFS} give schemes with both counts enforced. The next application will also give a deterministic efficient PTAS without an oracle.

\section{A Near-Linear Reduction in Doubling Metrics}\label{sec:fast}

There are two sources of overhead in Section~\ref{sec:ordinary}. We call the ordinary solver for every pair of local counts, and then convolve tables indexed by two integers. The first issue can be resolved using the two margins in Theorem~\ref{thm:lift}. The second requires a different use of the geometry of assignments. We prove the necessary result on combining lists in Section~\ref{sec:merge}.

Write $N=n+|\F|$. In this section we count arithmetic operations and constant-time distance queries on indexed locations. The integer convolutions use standard operations on words of logarithmic length. All random choices can use fresh randomness. The notation $\widetilde O$ suppresses powers of $\log(2N)$ with universal exponents. We allow the ordinary algorithm to output an assignment. For an algorithm returning just centers we describe the small additional cost of recovering the assignments.

\begin{theorem}\label{thm:fast}
Let $d_0\ge1$ bound the doubling dimension and let $\alpha\ge1$ be constant. Suppose we have an $\alpha$-approximation for ordinary clustering on subsets of the demands and subsets of the sites, with any center bound. For $0<\epsilon\le1$ we can obtain an $(\alpha+\epsilon)$-approximation with outliers with probability at least $3/4$. Both the total input size of the oracle calls and the expected additional work are at most
\[
 F\cdot\widetilde O(N),\qquad F=2^{(2d_0\alpha/\epsilon)^{O(d_0)}} .
\]
All calls use the original metric. In a single execution each demand or site occurs in at most $F\cdot\polylog(2N)$ calls. Every returned solution respects both counts.
\end{theorem}

If the ordinary time bound is $T(r)$ with $T(r)/r$ nondecreasing, the total expected time is at most $F\cdot\widetilde O(N+T(N))$. Indeed for input sizes $r_j\le N$ we have $\sum_j T(r_j)\le (T(N)/N)\sum_j r_j$. The same reasoning applies to $T(r)=r\log^{O(1)}(2r)$ times a parameter-dependent factor. A subset may have doubling dimension up to $2d_0$ when covering balls must be centered in the subset. Two halvings and recentering at a member suffice.

\subsection{Estimating the Local Counts}
Use $\delta=\epsilon/(1000\alpha)$, so $\delta\le10^{-3}$. Sample the partition in Section~\ref{sec:ordinary}. For each part $B$ and each nonempty choice $W$ of sites from its coarse net, define two integers
\[
 u_B(W)=|\{x\in X_B:d(x,W)\le T/4\}|,\qquad
 v_B(W)=|\{\ell\in A\cap B:d(\ell,W)\le T/5\}| .
\]
We use original demand locations in the first test, even if $x$ was assigned to $B$ by its reference site. For the empty choice take both integers to be zero.

\begin{lemma}\label{lem:counts}
On the event of Theorem~\ref{thm:lift}, take the comparison sites and demands in~\eqref{eq:block} and let $W_B$ be the image of $S_B$ on its net, including when $I_B$ is empty. For $s_B=|I_B|$, $b_B=|S_B|$ we have
\begin{align}
 \sum_B |s_B-u_B(W_B)|&\le 32 U/t,\notag\\
 \sum_B |b_B-v_B(W_B)|&\le 10^{11} H_0/\delta^a .\label{eq:deviations}
\end{align}
\end{lemma}
\begin{proof}
A demand of $I_B$ missed by the first test costs at least $(1/4-2\delta)^a t$ in~\eqref{eq:block}. A demand passing the test is within $T/4+2\delta T+T/4<T$ of $O$. Thus the total number of disagreements is at most
\[
 \frac{(1+20\delta)P}{(1/4-2\delta)^a t}+U/t+2\delta^a U/t\le 32U/t.
\]
Here the second and third terms count original outliers and omitted original inliers, respectively.

For the second estimate match sites to references \emph{in the same part}. In the last paragraph of Lemma~\ref{lem:reference-sites}, at least $k-2h-4P/M$ surviving centers have a reference in $H$ within $9T/50$ choosing them. Disregard centers chosen by two or more references. This loses at most $|H|-|\psi(H)|$ centers. For each remaining such $c$ the unique reference $\ell$ lies in its part if the link is good. Otherwise the comparison opens $\ell$ in place of $c$. In either case the reference and the resulting site belong to the same part, with
\[
 d(\ell,W_B)\le (9/50+2\delta)T<T/5 .
\]
These matches are distinct. Indeed a promoted reference coinciding with another surviving center would have chosen that center at distance zero. Identifying repeated openings therefore preserves the matches.

Conversely, every reference counted in some $v_B(W_B)$ is within $(1/5+2\delta+1/4)T<T/2$ of $O$. There are at most $k+3P/M$ such references. To see this, repeat the counting argument of~\eqref{eq:ref-R} with the range $2s_v<D_v\le 3T/5$. The representative is within $T/2+4s_v<3T/5$ of $O$, and each point of its smaller ball still has $s_v<b_x<T$. The number of unmatched sites plus unmatched references is therefore at most
\[
 k+(k+3P/M)-2(k-2h-4P/M-|H|+|\psi(H)|)
 \le 10^{11}H_0/\delta^a .
\]
This proves the second bound.
\end{proof}

\subsection{Short Lists of Ordinary Instances}\label{sec:short}
For each $W$, order the demands of $X_B$ by distance to $W$. A local option is the output of an ordinary call on a prefix of this order with sites $\F\cap B$. Keep its assigned demands, sites and actual assignments. Remove unused sites. Include the empty choice in every part. For an empty $W$ we only need this empty choice.

First form a list for each predicted count $u_B(W),v_B(W)$ by adding and subtracting zero and geometrically spaced integer magnitudes. More precisely, use zero and $\lfloor(1+\eta)^j\rfloor$ through the first value exceeding $2N$, with
\[
 \eta=10^{-15}\delta^a .
\]
Clip each count to its legal interval $[0,|X_B|]$ or $[0,|\F\cap B|]$. Use the Cartesian product of the two lists, omitting infeasible calls. An upper bound on openings larger than the prefix length can always be truncated to that length for the oracle.

For any integer magnitude $r\ge1$, the largest listed value at most $r$ is short by at most $\eta r$, and the smallest value at least $r$ exceeds it by at most $\eta r$. Indeed, use the power just before reaching $r$ for the upper estimate, and the power just before reaching $r+1$ for the lower estimate. Thus for the comparison we can round the opening counts up and the service counts down, with total errors at most
\[
 \eta\cdot10^{11}H_0/\delta^a\le H_0/1000,\qquad
 32\eta U/t\le\delta^a U/(1000t).
\]
When a prefix becomes empty we may simply use the empty option.

\paragraph{A second list for expensive solutions.}
We will interpolate between competing options. The rounding argument is particularly simple if each part has at most one expensive option. Define
\[
 \theta=\delta^2/10^5,\qquad L_0=\lceil 4\alpha/\theta\rceil .
\]
Call an option expensive if its cost exceeds $\theta U$. In addition to the preceding lists, take uniform steps
\[
 g_b=\max\{1,\lfloor H_0/(1000 L_0)\rfloor\},\qquad
 g_s=\max\{1,\lfloor\delta^a U/(1000tL_0)\rfloor\}
\]
about the same predictions. In each direction go through the first multiple reaching the corresponding right side of~\eqref{eq:deviations}, clipping as before. The number of pairs per $W$ in these second lists is $(\alpha/\delta)^{O(1)}$, independent of $N$. For example, if $g_b=1$ then $H_0<2000L_0$, and otherwise $H_0/g_b\le2000L_0$.

Keep all inexpensive options. Among expensive options keep only those from the second lists for now. For each comparison part whose first call is expensive, use the second list instead, again rounding from the original counts. There are at most $L_0$ such parts. In fact, by~\eqref{eq:prefix} and the estimate following it, the cost for the full comparison prefixes using the comparison sites is at most $(1+50\delta)P$. Shortening any of these prefixes and allowing more sites only improves this comparison. Thus any collection of successful calls on the rounded comparison prefixes has total cost at most
\begin{equation}\label{eq:optioncost}
 (1+\delta)^a\alpha(1+50\delta)P\le \alpha(1+54\delta)P\le 2\alpha U .
\end{equation}
The factor $(1+\delta)^a$ allows recovery of assignments by approximate nearest neighbors. The same bound holds after switching lists. Each switch introduces rounding error strictly less than the respective step, and a unit step incurs zero error. The combined increases in the opening counts and decreases in the service counts are at most $H_0/500$ and $\delta^a U/(500t)$. Both are affordable by Theorem~\ref{thm:lift}, since
\[
 H_0/500< k-\sum_B b_B+1,\qquad
 \delta^a U/(500t)<\lfloor\delta^a U/t\rfloor+1
\]
and the errors are integers. This argument includes instances in which neither count can change by one.

\paragraph{Restricting the lists.}
Independently in each part with expensive options, retain just one of them uniformly at random. Keep all inexpensive options. Write $D_0$ for the maximum of one and the largest number of expensive options in any part. The comparison after the switch survives with probability at least $D_0^{-L_0}$. We have
\[
 D_0\le 2^{(2d_0/\delta)^{O(d_0)}}(\alpha/\delta)^{O(1)} .
\]
Repeat the restriction and the combination algorithm $O(D_0^{L_0})$ times. This number is still $2^{(2d_0\alpha/\epsilon)^{O(d_0)}}$. The same ordinary answers can be reused throughout. This is the reason for having two lists. Restricting among all the first-list options would raise a logarithmic factor to a power depending on the accuracy.

In every retained list the comparison, when present, uses at most $k$ sites, serves at least $m$ demands, and satisfies~\eqref{eq:optioncost}. The next section combines these lists in nearly linear time. The algorithm can reassign demands between the solutions listed for one part. It will always use legal sites.

\section{Combining the Solutions with Both Counts Enforced}\label{sec:merge}
Consider disjoint groups of demands. For each group we are given a list of explicit assignments of some of its demands to some sites, including the empty choice. Sites may be shared between groups, but we count them separately. Opening a site several times only overestimates the number needed. Let $N$ bound the total number of labels and let $D$ be the length of the lists including all assignments. We discard unused centers in every assignment.

\begin{theorem}\label{thm:merge}
Suppose at most one option per group costs more than $\theta U$, where $\theta=\delta^2/10^5$ and $0<\delta\le10^{-3}$. If a choice of one option per group serves at least $m$ demands with at most $k$ openings and cost $V\le2\alpha U$, one can find a clustering meeting both bounds of cost at most
\[
 (1+6\delta)V+2\delta U
\]
in time $\widetilde O((N+D)\poly(\alpha/\delta))$. The result holds in arbitrary metrics for both objectives.
\end{theorem}

The direct dynamic program keeps both counts. The difficulty is the cost of combining the two child tables. We will keep the cost on a grid and store the least number of openings for every service count. Min-plus convolution of the resulting arrays need not be fast. We therefore allow interpolation between two entries, charging twenty-five extra openings each time we use it. This makes each array close to a convex function. The extra charge is internal to the table. A path of ordinary entries pays nothing, and the first interpolation already pays for all rounding needed below it.

\subsection{Rounding a Fractional Choice}\label{sec:options}
A fractional choice is a probability distribution on the options in each group. Its three quantities are the sums of the expected openings, service and cost. Independence is immaterial.

\begin{lemma}\label{lem:mix}
Let the three quantities be $b,s,C$. From such a choice one can construct an integral clustering serving at least $\lfloor s\rfloor$ demands with at most $\lfloor b\rfloor+24$ sites and cost at most $(1+\delta)C+\delta U$. This takes $\widetilde O(N+D)$ operations.
\end{lemma}
\begin{proof}
We will repeatedly use a simple linear algebra observation. Keeping the three sums fixed, the total number of positive options in excess of one per group can be reduced to at most three. Indeed, in each group choose one positive option as a baseline and form the difference vectors in $\mathbb R^3$ of the other positive options. Any four vectors are linearly dependent. Move probability along a dependence, balancing each group at its baseline, until some positive probability vanishes. At each step only constantly many options are involved. Maintaining the positive lists gives linear work. Equivalently, the groups can be processed in a balanced binary tree, reducing at the leaves and again at each merge using the at most six remaining differences.

After this reduction at most three groups are fractional, with at most four positive options each. We first explain how to round a collection of binary choices on disjoint groups. This will let us first combine the inexpensive options in each fractional group and then handle the expensive options together.

\paragraph{Two assignments in one group.}
Call the assignments $L,H$, with costs $C_L,C_H$ and probabilities $1-\lambda,\lambda$. Think of $L$ as the inexpensive option. Use separate labels for its sites and the sites of $H$. Map each site $v$ of $L$ to the nearest site $u$ of $H$ among those sharing at least one demand with $v$. A site with no such neighbor remains separate. For every shared demand $x$ assigned to $v$ by $L$ and to $w$ by $H$, change its $H$ assignment to $u$. This gives
\begin{align*}
 d(x,u)&\le d(x,v)+d(v,u)\le d(x,v)+d(v,w)\le 2d(x,v)+d(x,w),\\
 d(x,u)^a&\le (1+\delta)d(x,w)^a+(8/\delta)d(x,v)^a .
\end{align*}
The second inequality uses $(r+t)^2\le(1+\delta)r^2+(1+1/\delta)t^2$ for squared costs. The modified $H$ has cost at most $(1+\delta)C_H+(8/\delta)C_L$ and unchanged service. The mapping is computed by scanning shared demands.

We now have disjoint stars. Each consists of a site of $H$, its mapped sites of $L$, all their $L$ demands and the demands served only by $H$ at that site. Unmapped $L$ sites form individual groups with an empty $H$ choice. Each star can independently choose its $L$ or $H$ assignment. Initially use the original probabilities on every star. This preserves the expected counts. The expected cost in this group is bounded above by
\begin{equation}\label{eq:star-cost}
 (1+\delta)\lambda C_H+(8/\delta)C_L .
\end{equation}

\paragraph{Rounding the stars.}
Across all binary groups apply the three-sum observation to these stars. Keep the integral choices. In each of the at most three remaining fractional stars open the $H$ site when present, at an increase of at most one opening per star. Split the rest of this star into independent choices, retaining its current probabilities.
\begin{itemize}
\item For each mapped $L$ site either open it and serve all its $L$ demands there, or use the already open $H$ site for just the shared demands. Unmapped sites have the analogous choice with no shared demands.
\item Each demand served only by $H$ can be served there or omitted.
\end{itemize}
The expected service and cost are unchanged. Reduce again to at most three fractional choices preserving all three sums. Round each fractional $L$ site up to open. This adds at most three openings, can only increase service, and adds at most the sum of the $C_L$ over the original binary groups. Finally serve the cheapest remaining fractionally selected individual demands up to the floor of their total fractional service. This costs at most their fractional cost by the ordering of their prices. The resulting service is at least the floor of the original expectation, and the number of sites is at most the floor of its expectation plus six.

\paragraph{Combining the inexpensive options.}
For a single binary group with both choices inexpensive, use the same procedure but serve \emph{all} remaining fractional individual demands. This gives at least the ceiling of the desired service. The cost of the resulting assignment is bounded by the cost of the two complete assignments after remapping, because each demand uses at most one of its two routes. Taking parameter one in the remapping inequality bounds the cost by $2C_H+9C_L$.

For each fractional group from the first reduction, condition on its inexpensive options and combine them two at a time with their relative probabilities. Use the current combination as $H$ and the next inexpensive option as $L$. Each combination preserves at least the desired service and adds at most six to the weighted opening count. Across all groups at most three combinations are needed, because initially there are at most three excess positive options. In any one group the cost bounds in units of $\theta U$ are successively at most $1,11,31,71$. Thus we have a single inexpensive assignment of cost at most $71\theta U$ per fractional group.

\paragraph{Completing the rounding.}
If the group has an expensive option use it as $H$, with its original probability, and use the new inexpensive assignment as $L$. Otherwise take $\lambda=0$ and an empty $H$. Apply the binary procedure jointly, using parameter $\delta$ and rounding the remaining individual service down. There are at most $18+6=24$ extra openings in total. Taking ceilings in the preliminary combinations and a single floor at the end gives the claimed service. Including the previously integral groups, the cost by~\eqref{eq:star-cost} and rounding the $L$ sites up is at most
\[
 (1+\delta)C+3(8/\delta+1)\cdot71\theta U
 \le (1+\delta)C+\delta U .
\]
There are constantly many scans of the assignments, and sorting and the three-sum operations take the claimed time.
\end{proof}

\subsection{A Table with a Constant Deviation from Convexity}
We use the near-convex min-plus convolution theorem of Bringmann and Cassis~\cite[Theorem 3]{BC}, with the deterministic sparse convolution of their Theorem 20. For integer arrays $f,g$ of total length $r$ with polynomially bounded entries, their min-plus convolution can be computed in $\widetilde O(r\Delta)$ time if each array is between a convex function and that function plus $\Delta\ge1$. The arrays can have different lengths. A table lookup will need a witness only during reconstruction.

\begin{proof}[Proof of Theorem~\ref{thm:merge}]
Combine the lists in a balanced binary tree with height at most $H=\lceil\log_2(2N)\rceil+1$, measured in nodes. Use cost levels zero and
\[
 \tau(1+\gamma)^j,\qquad \tau=\delta U/(100N),\quad
 \gamma=\delta/(10H),\qquad j=0,1,\ldots
\]
through the first level at least $4\alpha U$. At a leaf round the cost of an option up to this grid. At an internal node round up the sum of the two child levels. Ignore costs beyond the grid. In the comparison solution each leaf of positive cost incurs at most a multiplicative factor $1+\gamma$ and an additive $\tau$. Above the leaves every positive sum is at least $\tau$. The final comparison level is at most
\begin{equation}\label{eq:costlevel}
 (1+\gamma)^H (V+N\tau)\le (1+\delta)V+\delta U/10<4\alpha U.
\end{equation}

At each node and each cost level store an array indexed by the desired service $s$. Initially, at a leaf, let $f(s)$ be the fewest openings in an option of cost at most that level and service at least $s$. At an internal node let $f$ be the pointwise minimum of all convolutions
\[
 (f_1\star f_2)(s)=\min_{i+j=s}\big(f_1(i)+f_2(j)\big)
\]
of the stored child arrays whose levels fit. Each finite domain is an interval starting at zero. Use just this interval, without an infinite suffix. Discard redundant sites before storing options, so every array entry is bounded by the number of demands in its subtree.

Compute the lower convex envelope $g$ of the points $(s,f(s))$ by a linear scan maintaining the lower hull. Store the array
\begin{equation}\label{eq:cap}
 \widetilde f(s)=\min\big\{f(s),\ \lceil g(s)\rceil+25\big\}.
\end{equation}
It satisfies $g(s)\le\widetilde f(s)\le g(s)+26$, so every child convolution has constant deviation as required in~\cite{BC}. Every ordinary choice is still represented with at most its original number of openings. By induction the least root level with $\widetilde f(m)\le k$ is at most~\eqref{eq:costlevel}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.090cm,y=.046cm,font=\small,>=Stealth]
 \draw[navy,->] (0,0)--(111,0) node[right] {service};
 \draw[navy,->] (0,0)--(0,96) node[above] {openings};
 \foreach \x in {40,69,100} \draw[navy] (\x,0)--++(0,-1.4) node[below] {$\x$};
 \foreach \y in {32,57,80} \draw[navy] (0,\y)--++(-.9,0) node[left] {$\y$};
 \draw[navy!42,densely dotted] (0,32)--(40,32)--(40,80) (0,57)--(40,57) (69,0)--(69,80) (100,0)--(100,80);
 \draw[navy,very thick] (1,80)--(100,80);
 \draw[sea,thick,dashed] (0,0)--(100,80);
 \draw[amber,very thick] (1,26)
 \foreach \i in {2,...,69}{ -| (\i,{min(80,25+ceil(4*\i/5))}) };
 \fill[navy] (0,0) circle (2pt) (1,80) circle (1.5pt) (100,80) circle (2pt);
 \fill[sea] (40,32) circle (2pt);
 \fill[amber] (40,57) circle (2pt);
 \draw[navy,<->] (40,34)--(40,55) node[midway,right,fill=white,inner sep=1.5pt] {$25$};
 \node[navy,above] at (24,80) {listed options $f$};
 \node[sea,below right] at (69,55.2) {lower hull $g$};
 \node[amber,above left] at (29,48.2) {stored count};
\end{tikzpicture}
\caption{A list with the empty choice and an assignment opening $80$ sites to serve $100$ demands. At service $40$ the table can store $57$ openings. Choosing the assignment with probability $0.4$ uses only $32$ in expectation. The difference pays for rounding across all lists.}\label{fig:cap}
\end{figure}

\paragraph{Interpreting an entry.}
If the first term wins in~\eqref{eq:cap}, choose a realizing leaf option or a pair of child entries. In a tie prefer this term. Figure~\ref{fig:cap} illustrates the other case. If the second term wins, express $(s,g(s))$ as a convex combination of the endpoints of its hull segment. Those endpoints are ordinary entries of $f$ at the same cost level. Their weighted service is at least $s$ and their expected opening count is at most $\widetilde f(s)-25$. For a convex combination of child pairs use its two marginal distributions. Therefore expansion all the way to the leaves gives distributions on options with total expected service at least $m$ and cost at most the selected root level. Each use of interpolation saves 25 times the probability with which that entry was reached.

If there is no interpolation we already have an integral clustering. Otherwise the first interpolation in a top-down traversal has probability one. Thus the total expected number of openings is at most $k-25$. Lemma~\ref{lem:mix} now gives at most $k$ openings and at least $m$ served demands. The cost is bounded by
\[
 (1+\delta)\big((1+\delta)V+\delta U/10\big)+\delta U
 \le (1+6\delta)V+2\delta U .
\]
This argument explains why the table need not charge an extra cost at each level. The fractional assignments are rounded just once.

\paragraph{Running time and witnesses.}
There are $O((H/\delta)\log(2N\alpha/\delta))$ cost levels. At any fixed depth the sum of the lengths for one cost level is $O(N)$ because the demand sets are disjoint. Applying the convolution theorem to each pair of levels and taking minima proves the stated time bound. At reconstruction, whenever more than four entries of a node have positive probability, reduce the distribution to at most four by preserving its expected stored openings, requested service and cost level. This is the same three-sum argument with one group. The first interpolation, if needed, still has weight one, since the preceding choices are integral. Witnesses for the constantly many retained entries and hull endpoints at a node can be found by scanning all compatible pairs of levels and all splits of their service indices. The total work has the same bound.

\paragraph{Arithmetic.}
We count arithmetic operations on distances and on the coefficients in the constant-size linear systems. The convolution itself sees only integer arrays with entries between zero and $N$. The time bound makes no assumption on the ratio of the largest and smallest positive distances. It does assume constant-time distance access and arithmetic, and does not bound the bit complexity of exact interpolation at unit cost.
\end{proof}

\section{Implementing the Reduction}\label{sec:fastnets}

We give the details to avoid a dependence on the aspect ratio, an all-pairs distance computation, or a preliminary approximation for the outlier problem. We use the distance-oracle model with the distinct metric locations indexed and the demand and site labels at each location specified. In Euclidean space these lists can be built by sorting.

\paragraph{Preprocessing distances.}
Use the well-separated pair decomposition of Har-Peled and Mendel~\cite[Lemma 5.1]{HM} with a sufficiently small constant separation error. The expected construction time is $2^{O(d_0)}N\log(2N)$. It gives $2^{O(d_0)}N$ pairs of subtrees. For two copies of the same subtree, recurse on each child with itself and on each unordered pair of distinct children once. Ignore identical leaves. For disjoint subtrees use the usual recursion splitting the larger scale until the separation test succeeds. This is the recursion of the cited construction with duplicate pairs suppressed. It partitions the unordered pairs of distinct locations, since a split partitions the pairs under consideration and an accepted pair stops the recursion. In a depth-first leaf order, a subtree is an interval. For two locations $x,y$ in opposite intervals use a common proxy $D_{xy}$ satisfying
\[
 d(x,y)\le D_{xy}\le(5/4)d(x,y).
\]
Indeed, if the interval diameters are at most $1/32$ of the representative distance, the actual distance is between $15/16$ and $17/16$ of that distance. Divide the representative distance by $15/16$. Set the proxy to zero on the diagonal. We use these numbers only for searching and counting.

Here are three operations we need, each taking $2^{O(d_0)}\widetilde O(N)$ time for a fixed scale.
\begin{enumerate}
\item For every location simultaneously count demands or marked locations with proxy distance at most $r$. For each accepted pair add the weight of each interval to every entry of the opposite interval. Prefix sums and interval additions suffice. Include co-located labels separately.
\item Report all neighbors within actual distance $r$ of a query location. Store the intervals of all pairs with proxy at most $5r/4$ in an interval stabbing data structure. For each interval containing the query, scan the opposite interval and filter by the true distance. One can store canonical intervals in a segment tree, with a query visiting a root-to-leaf path. The work beyond the logarithmic overhead is bounded by the number of locations within $5r/4$. Over query locations separated by more than $r/c$, packing bounds the total scan by $(O(c))^{d_0}N$ for $c\ge1$.
\item To build a maximal $r$-separated set, scan locations in order, accepting each unmarked location and marking its true $r$-neighbors using the preceding operation. Here and throughout, separation means distance strictly greater than the specified radius.
\end{enumerate}

For later use we record two consequences of the same construction.
\begin{itemize}
\item For a marked subset of sites, a $(1+\zeta)$-approximate nearest marked site for every demand is obtained by using separation error small enough that $d\le D\le(1+\zeta)d$. For each pair with one interval containing a mark, offer one such mark to the opposite interval at the common upper estimate. Store these offers on canonical intervals in a segment tree, retaining only the least offer at each node. A root-to-leaf minimum gives the answer for each location, including co-located sites separately. The true nearest marked site participates in some offer, so the factor follows. The cost is $(2/\zeta)^{O(d_0)}\widetilde O(N)$.
\item In Euclidean space use instead the deterministic split-tree construction of Callahan and Kosaraju~\cite{CK}. For fixed dimension and separation it constructs the required pairs of subtrees in $O(N\log(2N))$ time. One can also obtain the initial 2-spanner by joining one representative pair per well-separated pair at sufficiently small separation error. Indeed, for any $x,y$ in opposite sets with representatives $u,v$ and diameters at most $d(u,v)/32$, induction on $d(x,y)$ bounds the path length by
\[
 2d(x,u)+d(u,v)+2d(v,y)\le(1+4/32)d(u,v)\le 2d(x,y).
\]
The two distances used for induction are smaller than $d(x,y)$, and zero-length subpaths can be omitted.
\end{itemize}

\paragraph{A logarithmic list of cost guesses.}
Take a 2-spanner of the locations from~\cite[Theorem 5.3]{HM}, with $2^{O(d_0)}N$ edges of their original lengths. For an edge threshold $r$ take the connected components of edges of length at most $r$. Retain components containing a site and add the largest $k$ demand populations, or all populations if fewer. Let $r_0$ be the first threshold reaching $m$. Sorting and binary search suffice. For $P>0$ it is positive. An optimal assignment uses paths of length at most $2P^{1/a}$ in the spanner. Conversely at $r_0$ one site per selected component suffices at distance at most $Nr_0$. Hence
\[
 (r_0/2)^a\le P\le n(Nr_0)^a .
\]
Successive doublings from the lower endpoint give $O(\log(2N))$ guesses for $U$. Together with $t$ and $H_0$ this gives $O(\log^3(2N))$ triples.

\paragraph{Computing reference sites.}
At each scale $r$ count $N_v(r)$ demands at proxy distance at most $5r/4$ from $v$. This count lies between the actual populations at radii $r$ and $2r$. Start at $(M/n)^{1/a}$ and double until at least $T$. At the first scale with $r^aN_v(r)\ge M$, take $s_v=2r$. The true test then succeeds at $2r$. Conversely the first scale at least $\sigma_v$ succeeds, so $\sigma_v\le s_v\le4\sigma_v$. A site still failing at the last scale may be ignored, since $\sigma_v>T$. The scale ratio has $a$th power at most $nt/M\le10^8 nH_0/\delta^a$ up to the final doubling.

At each value of $s_v$, mark all sites with proxy distance at most $5s_v$ from some earlier representative using operation 1. This rejects every site within $4s_v$ and witnesses every rejection within $5s_v$. Process the remaining sites at that value by the exact greedy rule at radius $4s_v$. Report the demands and candidate sites in each retained ball of radius $4s_v$ by operation 2. At that scale the total length of these lists, counting demand multiplicities, is $2^{O(d_0)}N$ by packing.

For each reported ball, compute a constant-factor one-center solution directly. Build a separate pair decomposition of its listed locations and compute $\sum_x D_{xv}^a$ simultaneously for all its sites $v$ by the interval additions of operation 1, now multiplying the opposite population by the common proxy cost. Minimizing this upper estimate loses at most $(5/4)^a<32$. Summing the work over the balls remains nearly linear. Finally recover reference assignments by the simultaneous nearest-neighbor computation above with factor two. If $A$ is empty all demands stay in place.

\paragraph{Local calls and evaluation.}
Use operation 3 for the partition net and operation 2 to report all possible members of each partition ball up to radius $2L$. We can sample the radius by the lengths of the intervals between the reported breakpoints. In each part, the smaller net of candidate sites can even be built by scanning all sites against the currently selected list, whose size is bounded by packing. For every $W$ compute the predictions and sort the original demand locations in $X_B$ by distance to $W$. These operations use at most a parameter-dependent factor times $N\log(2N)$ work per triple, because both the $X_B$ and the site lists partition their respective inputs.

The first lists in Section~\ref{sec:short} use $O(\eta^{-2}\log^2(2N))$ pairs per $W$ and the second lists have parameter-bounded length. Each call has size at most $|X_B|+|\F\cap B|$. This proves a total oracle input bound of
\[
 2^{(2d_0\alpha/\epsilon)^{O(d_0)}} N\log^5(2N)
\]
before any amplification. The sum counts sites as well as demands. If only centers are returned, use simultaneous nearest-neighbor queries on the locations in the call to assign each demand to a $(1+\delta)$-approximate nearest returned center. No exact verification of the oracle ratio is needed. Evaluate actual assignments, rejecting illegal answers. For an oracle with fixed positive success probability, $O(\log(2N))$ repetitions per call suffice by a union bound over at most $2N$ specified comparison calls for the correct guesses. The second-list comparison call can be specified for each part before the first call is run. The retained option of least evaluated cost is at least as good as a successful run.

\begin{proof}[Proof of Theorem~\ref{thm:fast}]
If $z=0$ use a single ordinary call, with amplification as necessary. Otherwise use the preceding preprocessing and calls for every triple, followed by the restrictions of Section~\ref{sec:short} and Theorem~\ref{thm:merge}. Return the cheapest feasible clustering obtained, including any fixed feasible solution as a fallback. Conditional on the comparison surviving, its cost $V$ satisfies~\eqref{eq:optioncost}. The returned cost is at most
\[
 (1+6\delta)\alpha(1+54\delta)P+2\delta U
 \le \alpha(1+70\delta)P\le(\alpha+\epsilon)P .
\]
The comparison event has probability at least $3/4$. The conditional failure probabilities in amplification and restriction can each be made at most $1/10$. Repeating the whole construction a constant number of times gives the claimed probability. Each restriction reuses the same lists. The bound on $D_0^{L_0}$, the total list length and Theorem~\ref{thm:merge} prove the work bound. Expected preprocessing bounds suffice, or one can truncate a run at a constant multiple of its expectation and repeat.
\end{proof}

\subsection{Consequences and Limitations}\label{sec:continuous}
Cohen-Addad, Feldmann and Saulpic~\cite[Theorems 1.1 and 1.2]{CAFS} give ordinary algorithms with separate demands and candidate sites. Their bounds in the distance-oracle model are $2^{(1/\epsilon)^{O(d_0^2)}}N\log^j(2N)+2^{O(d_0)}N\log^9(2N)$, with $j=4,5$ for median and means. Applying Theorem~\ref{thm:fast} with half the requested error for the ordinary solver gives a randomized scheme in time $2^{(2/\epsilon)^{O(d_0^2)}}\widetilde O(N)$, including the work of the ordinary solver.

If the solver requires distinct demand locations, repeated labels in that call can be placed at distinct points of a short path attached at the original location. Test zero cost first. For $r$ labels and minimum positive distance $l$ in the call, give each path total length at most $\delta l/r$. A lower estimate within a factor two for $l$ follows from the shortest spanner edge. Every positive-cost optimum is at least $l^a$. The distance vector changes by norm at most $r^{1/a}\delta l/r$, so the cost factor is at most $(1+\delta)^a$. Mapping the demands back decreases distances. Doubling dimension stays $O(d_0)$, since balls below the minimum original separation meet only one path and at larger radii two extra halvings of the projected ball suffice. Use a correspondingly smaller ordinary accuracy and $\delta$ to absorb this optional loss.

\paragraph{Freely placed Euclidean centers.}
For a near-linear candidate list, compute $r_0$ on the demand locations with all of them available as sites. Zero cost is again recognized directly. If $P_c$ is the continuous optimum, the discrete optimum lies between $P_c$ and $2^aP_c$, by moving each center to a member of its cluster within its root-mean $a$th power distance and applying the triangle inequality in $\ell_a$. Therefore
\[
 (r_0/4)^a\le P_c\le n(Nr_0)^a .
\]
For every input point use dyadic scales from $r_0/(8n)$ through $2nNr_0$, including one further doubling. At each scale $R$ use a grid of mesh at most $\delta R/(2d)$ on the cube of radius $R$ about the point, including its boundary. For an optimal cluster let $r$ be the $a$th root of its average cost. Some member lies within $r$ of its center. Use the first scale at least $r$, or the smallest scale if $r$ is smaller. The grid moves that center by at most $\delta(r+r_0/(8n))$. Over all demands the $\ell_a$ norm of the displacements is at most
\[
 \delta P_c^{1/a}+\delta n^{1/a}r_0/(8n)\le 2\delta P_c^{1/a}.
\]
This proves a factor $(1+2\delta)^a$ with $(O(d/\delta))^d n\log(2n)$ sites. The bound for a supplied list now applies. Precision can be divided by a constant to cover all losses.

\paragraph{If the candidate set has to stay fixed.}
There is a useful intermediate bound for the first oracle interface in Theorem~\ref{thm:overview}. Write $f=|\F|$ and $F=2^{(2d_0\alpha/\eps)^{O(d_0)}}$. Using the same two lists, the number of ordinary calls, the total number of demand occurrences and the total number of site occurrences are bounded, respectively, by
\begin{equation}\label{eq:volume}
 F\min\{n,f\}\log^5(2N),\qquad Fn\log^5(2N),\qquad Ff\min\{n,f\}\log^5(2N)
\end{equation}
before amplification. Indeed, replace the candidate set of every nonempty call by all of $\F$. The comparison sites are still available, so every cost estimate holds. The sites returned may lie outside the part. Theorem~\ref{thm:merge} uses disjointness only for demands, and counts shared openings separately. A part needs a call only if it has both assigned demands and at least one candidate for its net, so at most $\min\{n,f\}$ parts contribute. Each contributes at most $F\log^2(2N)$ calls per triple of guesses. This proves~\eqref{eq:volume}. The expected additional work is $\widetilde O(FN)$ if the full site list is passed by reference and the oracle returns at most one site per served demand. For explicit copies add their total size. The total charge for the solver is at most the sum of the running times on the indicated calls.

In particular, the demand volume is near-linear in both versions. For $r$ distant nonempty regions and $r$ candidate sites, even one full-list call per region has $r^2$ site occurrences. This example concerns repeated presentation of the input. A solver sharing preprocessing across calls may avoid that expense.

Even a deterministic reduction with polynomial additional work achieves the call counts in~\eqref{eq:volume}. Use the complete metric graph for the initial cost guesses and direct distance tests for the reference sites. At the single partition scale enumerate the color orders of Lemma~\ref{lem:parts} with $q=\lceil 20d_0/\kappa\rceil$. The separation probability for $r\le3T$ is at most $5d_0(3T/L+1/q)\le\kappa$. The factor $c!q$ is absorbed in $F$. Make only the first lists and combine the answers by the exact two-count dynamic program of Theorem~\ref{thm:ordinary}. The first rounding errors alone fit the margins of Theorem~\ref{thm:lift}. This version requires neither restricting expensive options nor interpolating.

\paragraph{Removing randomness from the reduction.}
For a deterministic ordinary algorithm we can also guarantee the approximation on every execution of the fast reduction. Its additional work stays $F\widetilde O(N)$ in expectation for doubling metrics, and deterministically in fixed-dimensional Euclidean space. We give details to distinguish the randomness used in making choices from that used in building data structures.

Use the $c!q$ partitions just described, now with restricted candidate lists. It remains to ensure that one restriction of the expensive options always succeeds. Number the parts from $0$ through at most $N-1$. For each part number the expensive options from one to at most $D_0$. We seek a family of restrictions realizing any prescribed choice at any $l\le L_0$ distinct part indices. The choices at all other indices are immaterial.

For indices in $[0,M)$ try reduction modulo each of the first
\[
 r=1+\binom{L_0}{2}\lceil\log_2(2M)\rceil
\]
primes. Some modulus is injective on the prescribed indices, since the product of their nonzero pairwise differences has fewer than $r$ distinct prime factors. Each modulus is at most $32r^2$. Indeed $2^j\le\binom{2j}j\le(2j)^{\pi(2j)}$, where $\pi$ counts primes. The upper estimate follows from $\lfloor 2j/p^i\rfloor-2\lfloor j/p^i\rfloor\le1$, so the entire power of a prime $p$ dividing the binomial coefficient is at most $2j$. Taking $j=16r^2$ proves the bound. These primes can be listed by trial division in time polynomial in $r$.

Apply this construction twice, first with $M=N$ and next with $M=32r^2$. The final range has size $R'=(L_0\log\log(4N))^{O(1)}$ up to a constant. For each pair of moduli enumerate all lists of at most $L_0$ distinct final residues with prescribed option numbers. At unlisted residues, or when a prescribed number is absent, choose any available expensive option if there is one. For a suitable pair of moduli the $l$ comparison indices have distinct residues, so one trial agrees at all of them. The enumeration uses at most $(1+R'D_0)^{L_0}$ lists per pair. For any integer $j\ge1$ we have $(\log\log(4N))^j\le (O(j))^j\log(4N)$ by maximizing $u^j e^{-u}$. Thus all trials together fit $F\polylog(2N)$ with a universal logarithmic exponent. They reuse the existing ordinary answers. For a randomized oracle, the amplification and union bound still apply to just the comparison calls in one successful partition.

\paragraph{An oracle for unrestricted centers.}
In fixed-dimensional Euclidean space an ordinary solver that places centers freely can be used as well. Use the finite grid above to construct the comparison and the nets. Call the solver directly on the selected demand prefixes, with the same center bounds. Each comparison site is still allowed. The star rounding opens only sites appearing in the returned assignments, and all these sites are legal. For $N'$ equal to the number of demand and grid labels, the total number of demand occurrences is at most $Fn\log^5(2N')$ before amplification. Here $\log(2N')=O_{d,\eps}(\log(2n))$. For instance, take $\delta=\eps/(1000\alpha)$ in both steps. The combined factor is at most $\alpha(1+70\delta)(1+2\delta)^a\le\alpha+\eps$. Consequently an ordinary near-linear solver in this model also gives a near-linear scheme with outliers, with no separate candidate-list requirement.

\paragraph{Remaining runtime questions.}
In fixed Euclidean dimension $d\ge2$, the ordinary scheme of Cohen-Addad et al.~\cite[Theorem 1.2]{CKSS} takes $2^{\widetilde O_d((1/\eps)^{d-1})}n\,\polylog n$ time. The reduction above recovers near-linear dependence on the input size with both counts enforced. Matching their dependence on the accuracy remains open.

The linear dependence in the fast result is up to logarithms. Scale guesses, range searching, the short lists and convolution all introduce logarithmic factors. For algorithms returning a cost or explicit assignments, there is a simple obstruction on unrestricted real inputs. In an algebraic computation tree even testing whether a continuous instance has zero optimum for $k=n-1,z=0$ decides element uniqueness on the line~\cite{BenOr}. This also holds with exactly one outlier allowed by adding a point beyond the maximum input coordinate and keeping $k=n-1$ for the $n+1$ demands. The $\Omega(n\log n)$ bound in this model concerns deterministic computation. Strict linear time in stronger models remains open.

\section{A Direct Approximation Scheme Using Portals}\label{sec:applications}

The reduction in Section~\ref{sec:fast} preserves near-linear time, but its running time also depends on the algorithm for standard clustering. We now give a direct algorithm. It yields the deterministic bounds of Theorem~\ref{thm:main}. We use the same reference sites and the same rule for moving points as in Section~\ref{sec:transfer}. This time a center can serve points across different parts by going through a small number of designated locations in each part, called \emph{portals}.

\subsection{A Hierarchy of Partitions}
Take $\delta=\eps/1000$ and $\kappa=10^{-18}\delta^a$ as in Section~\ref{sec:transfer}. First consider a rational metric with positive minimum separation. Use dyadic scales from a largest scale exceeding $8\Gamma\diam(X\cup\F)/\kappa$ down to a scale below the minimum positive distance, where $\Gamma=20\lceil d_0\rceil$. At each scale $s$ use Lemma~\ref{lem:parts} with $L=s/4$. Intersect each part with the parts at all larger scales to obtain a hierarchy. By the separation bound, a pair at distance $r>0$ is separated at some scale at least $4\Gamma r/\kappa$ with probability at most
\[
 \sum_{s\ge4\Gamma r/\kappa}\Gamma r/s\le\kappa/2.
\]
Otherwise the smallest part containing both points has scale at most $8\Gamma r/\kappa$. We use only the marginal probability bound at each scale, so the common distribution of Lemma~\ref{lem:parts} suffices.

In each part at scale $s$ take a maximal subset at pairwise distances greater than $\tau s$, for $\tau=\kappa^2/(100\Gamma)$. These are the portals of the part. Use a fresh copy at each occurrence and put a clique on the portals of each part. Join every portal to all portals of its parent. All edges have their original lengths. Singleton leaves represent the original terminals. A part has at most $(4/\tau)^{d_0}$ portals. Its portals and those of its parent separate its descendants from the rest of the graph. This is the property we need to optimize over the hierarchy.

To connect $x$ to a nearest portal in the common part, follow portals closest to $x$ up the hierarchy. The edge to scale $u$ costs at most $\tau u+\tau u/2$, so the total is at most $3\tau s$. The two final portals are at distance at most $r+2\tau s$. Thus
\[
 D(x,y)\le r+8\tau s\le(1+\kappa)r .
\]
Every path has length at least the original distance. Hence the graph distances satisfy~\eqref{eq:pair}. For each guess we make the moves of Section~\ref{sec:transfer}, attaching a leaf of length $l_x$ for each moved demand. Theorem~\ref{thm:lift} gives a comparison solution of cost at most $(1+20\delta)P$ for at least one choice in the support. We try them all.

It remains to choose centers on this hierarchy. At each part we record distances from the portals to the closest open centers inside and outside the part. The two counts specify how many centers and inliers belong to the part. Appendix~\ref{sec:portaldp} gives the recurrence and proves that rounding the distances costs a factor at most $1+\delta$. Thus the best feasible answer, evaluated on the original points, costs at most $(1+\delta)(1+20\delta)P\le(1+22\delta)P$.

The bags used in Lemma~\ref{lem:tw} have size at most $2(4/\tau)^{d_0}+2=(2d_0/\delta)^{O(d_0)}$. There are polynomially many scales in the input length. The support enumeration of Lemma~\ref{lem:parts} and the dynamic program therefore take $2^{(2d_0/\eps)^{O(d_0)}}N^{O(1)}$ time, now counting the input bits in $N$. Here we used $(\log(2N))^q\le (O(q))^q N$ for $q\ge1$.

\subsection{Stopping After Logarithmically Many Scales}
The number of levels above depends on the ratio between the largest and smallest distances. Only pairs at distance at most $3T$ enter Theorem~\ref{thm:lift}, so we can stop at the top at a multiple of $T$. At the bottom we can afford an additive error of order $\delta T/n$ per point.

\begin{corollary}\label{cor:det-fast}
For fixed dimension and accuracy, both problems in Euclidean space admit deterministic near-linear time approximation schemes in the arithmetic model, including freely placed centers. More generally, in a doubling metric there is an algorithm that always obtains a $(1+\eps)$-approximation and runs in expected time
\[
 N\left(\frac{2\log(2N)}{\eps}\right)^{(2d_0/\eps)^{O(d_0)}} .
\]
In Euclidean space the same bound holds deterministically with $d_0=O(d)$.
\end{corollary}
\begin{proof}
Use $\delta=\eps/1000$ and the guesses and reference sites of Section~\ref{sec:fastnets}. For the portal construction take a largest scale $s_{\max}$ between $24\Gamma T/\kappa$ and $48\Gamma T/\kappa$. Halve the scale until the first $s_{\min}\le\delta T/(100n)$. This gives $h'=O(\log(2n\Gamma/(\kappa\delta)))$ levels. Allow distinct top parts to remain disconnected. At every scale $s$ use $L=s/4$ in Lemma~\ref{lem:parts}, and enumerate its family of color orders and common radius ratios with $q=\lceil40d_0h'/\kappa\rceil$.

Terminate at the bottom by attaching each terminal to its nearest portal in the last part. For the analysis only, also join every pair of terminals of the same bottom part by an edge of its original length. The resulting distances dominate $d$. We do not construct these cliques.

Declare pairs within one bottom part good. For every other pair at distance $r>0$, declare it good if it has a common part and the least scale of such a part is at most $8\Gamma r/\kappa$. For $r\le3T$ the top scale is at least $4\Gamma r/\kappa$. Unless a partition at some scale at least $4\Gamma r/\kappa$ separates the pair, the pair is good. By the discretized estimate of Lemma~\ref{lem:parts}, the failure probability is at most
\[
 \sum_{s\ge4\Gamma r/\kappa}\frac{\Gamma r}{s}
       +\frac{5d_0h'}{q}\le\kappa/2+\kappa/8 .
\]
Within a bottom part the extra edges give exact distances. Otherwise the portal path above proves the $(1+\kappa)$ guarantee for good pairs. Theorem~\ref{thm:lift} uses only the failure bound and the distance guarantee on good pairs, so we may use this more conservative test for moving demands. The part identifiers at the $h'$ levels suffice for the test.

It remains to remove the auxiliary edges. Any path entering and leaving a bottom part through portals can bypass its entire excursion using the direct edge between those portals. If the path starts or ends there, its terminal can instead reach any prescribed exit portal by way of its own nearest portal, at cost at most $2s_{\min}$. Two terminals in the same bottom part can connect through their nearest portals at cost at most $3s_{\min}$. Thus deleting all auxiliary edges adds at most $4s_{\min}$ per assignment. This applies also to moved demands, whose initial leaf edges stay unchanged. By Minkowski's inequality the increase in the $a$th root of the cost is at most
\[
 4n^{1/a}s_{\min}\le \delta T/25\le (2\delta/25)P^{1/a}.
\]
Here $T^a=t\le U\le2P$. The best enumerated graph therefore has a feasible comparison of cost at most $(1+22\delta)P$. Apply Theorem~\ref{thm:fasttw} at accuracy $\delta$ and take the cheapest feasible answer. The resulting factor is at most $1+24\delta$.

For the time bound, use the range reporting of Section~\ref{sec:fastnets} at radius $6L$ to construct the colorings, and at radius $2L$ to implement each partition. Refining partitions requires just sorting by the parent and current part identifiers. Each portal list can be built greedily by scanning the points of its part against the list so far. The constructed graph has at most $(2d_0/\delta)^{O(d_0)}Nh'$ vertices and edges and maximum bag size $(2d_0/\delta)^{O(d_0)}$. This includes the terminal edges and the leaves for moved demands. Theorem~\ref{thm:fasttw}, the $O(\log^3(2N))$ scale guesses and the $c!q$ trials fit the stated bound. Every choice of the auxiliary data structures with their guaranteed properties gives the approximation. Only their construction time need be random.

In fixed Euclidean dimension the deterministic well-separated pair decomposition described in Section~\ref{sec:fastnets} makes every step deterministic. For unrestricted centers use the candidate list in Section~\ref{sec:continuous}, whose additional factor $(1+2\delta)^a$ fits the stated accuracy after taking the list and the subsequent algorithm at sufficiently small constant multiples of $\eps$.
\end{proof}

\subsection{Euclidean Space of Fixed Dimension}
We finish the deterministic bit-complexity argument. The case of supplied centers follows by doubling after rounding the distances as described below. For freely placed centers even an enumeration of all relevant diameter guesses keeps the polynomial exponent independent of dimension and accuracy.

Consider any cluster of positive diameter $D_0$ in $\mathbb R^d$, and write $r$ for the $a$th root of its average cost at an optimal center $o$. Then $D_0/(2n)\le r\le D_0$ by the triangle inequality and comparison with a member of the cluster. At least one member $x$ lies within $r$ of $o$. For every positive input pair distance try its smallest dyadic upper bound and successive halvings through $\lceil\log_2(4n)\rceil$ steps. One of the resulting radii $R$ satisfies $r\le R\le2r$. Around each input point $x$ take a grid covering the cube $x+[-R,R]^d$ with mesh at most $\delta R/(2d)$, including its boundary. It contains a site within $\delta r$ of $o$. Include the input points as well. Minkowski's inequality gives cost at most $(1+\delta)^a$ times the optimum, with the same inliers. The list has size $(O(d/\delta))^d n^3\log(2n)$.

For rational input coordinates round all pair distances, including distances between sites, up to multiples of one dyadic number smaller than $\delta$ times the smallest positive distance. Coincident locations are kept together. Squared-distance comparisons suffice to perform the rounding. The ceiling is subadditive, so we still have a metric, with distances increased by at most a factor $1+\delta$. Two halvings in the original metric suffice for one in the rounded metric, and hence the doubling dimension remains $O(d)$. These losses are absorbed by $\delta=\eps/1000$.

Together with the randomized scheme in Section~\ref{sec:continuous} and Corollary~\ref{cor:det-fast}, this proves Theorem~\ref{thm:main}.

\bibliographystyle{alpha}
\bibliography{main}
\appendix
\section{Proof of the Scalar Inequality}\label{sec:certificates}
This appendix proves Lemma~\ref{lem:scalar}. We reduce the check for both powers to polynomials on a unit cube. The case of squared costs gives the shorter calculation. The median case requires an additional cancellation at $x=1$.

\subsection{The Common Reduction}
We may assume $y\ge x$. Increasing $y$ to $x$ when $y<x$ decreases the right side of~\eqref{eq:scalar}, and the left side is nondecreasing in $y$. Indeed the subtracted positive part in the first line decreases, and the slope of the terms in the second line is $rB(1-s/2)(d^a+1)\ge0$. Write $y=x+v(1-x)$ for $0\le v\le1$.

For fixed remaining variables the left side is piecewise affine in $\lambda$. At $\lambda=0$ it is independent of $z$. For $0\le z\le1$ the last subtracted positive part vanishes, since $J>H$, and the other endpoint is $\lambda=1$. For $z\ge1$ consider also the endpoint $1/z^a$ and the breakpoint $(J-H)/(Jz^a-H)$. Write $\lambda=L t^a/E$ and $z=Z/t$ to obtain four cases, all with $0\le w\le1$:
\[
\begin{array}{c|cccc|c}
 \text{case}&L&E&t&Z&\big((1-\lambda)H-J(1-\lambda z^a)\big)_+\\ \hline
 0&0&1&1&1&0\\
 1&1&1&w&1&(1-\lambda)H\\
 2&J-H&J-Hw^a&w&1&0\\
 3&1&1&1&w&0
\end{array}
\]
The limiting values at $w=0$ in cases 1 and 2 are included after clearing denominators. To bound $h(d^a)$ from above we prove the inequality for both $h_0(H-Jd^a)$, $h_0=0,1$. Together with the two choices of $s$ this leaves sixteen cases per power. Finally write $d=D/(1-D)$.

\subsection{Squared Costs}\label{sec:square}
Set $f=1-D$. The variables in order are $x,v,D,u,w$, all in $[0,1]$. For $j=9,10$ let
\[
 T_j(b)=\sum_{i=0}^j\frac{(-x)^i}{i!(i+b)},\qquad
 A_+=9-8T_9(1),\quad B_-=8T_9(2),\quad B_+=8T_{10}(2).
\]
By the alternating Taylor bounds inside the integrals, $A\le A_+$ and $0<B_-\le B\le B_+$. Put $\alpha_+=A_++B_+(y-x)$, $q_0=1-9B_+u/80$, $b_0=1-B_-s/10$, and $r_0=E-Lt^2(1-u)$. These use opposite ends of the interval $B_-/10\le P\le 9B_+/80$. Since $B_+\le4$, $q_0>0$. We can upper bound the positive costs on the left of~\eqref{eq:scalar} using $\alpha_+,B_+$ and replacing $(1-Ps)/(1-Pu)$ by $b_0/q_0$. In the subtracted term use either zero or $z^2-\alpha_+d^2$ as a lower bound on $(z^2-\alpha d^2)_+$. On the right use $B_-$. Clearing $E f^2 q_0^2$ gives the following polynomials, indexed by $i=0,1$:
\begin{align*}
 U={}& E\big[6D^2+3f^2+B_-(y-x)^2f^2-h_0(Hf^2-JD^2)\big]\\
 &+\one_{\{\text{case }1\}}(E-Lt^2)Hf^2
 -r_0(\alpha_+D^2+B_+yf^2)-\tfrac s2 B_+(E-yr_0)(D^2+f^2),\\
 F_i={}& q_0^2 U
 -L(1-u)\left[\big((q_0+b_0)Dt+b_0 f Z\big)^2
       -i q_0^2\big(f^2 Z^2-\alpha_+ D^2 t^2\big)\right].
\end{align*}
At every point it suffices that at least one of $F_0,F_1$ be nonnegative. They coincide in case 0.

\paragraph{Exact sign check.}
For each variable take the maximum of its degrees in the two polynomials. The degrees are $(31,2,2,3,2)$ except in case 0 where they are $(31,2,2,2,0)$. In each coordinate with degree $m$ convert a line of power coefficients $(a_j)_{j=0}^m$ to
\[
 b_i=\sum_{j=0}^i a_j\frac{\binom{i}{j}}{\binom{m}{j}},\qquad 0\le i\le m.
\]
Indeed the monomial $t^j$ has precisely these coefficients for the unit vector at $j$ in the basis $\binom mi t^i(1-t)^{m-i}$, by the binomial theorem. The resulting tensor represents the polynomial in a basis of nonnegative functions summing to one. Certify the box if either polynomial has all coefficients nonnegative.

Otherwise bisect one variable and test the two children. Cycle through $D,w,u,D,v,x$, starting at $D$ and skipping degree-zero coordinates. To bisect, replace each line of coefficients $b_i$ by the two boundary lines of the triangular array
\[
 b_i^{(0)}=b_i,\qquad b_i^{(j+1)}=(b_i^{(j)}+b_{i+1}^{(j)})/2.
\]
The left line has entry $b_0^{(i)}$ at $i$ and the right line has $b_i^{(m-i)}$. Substituting $t/2$ and $(1+t)/2$ in the Bernstein basis verifies these two formulas. All operations use rational numbers, or integers after clearing common positive denominators.

Here are the resulting numbers of certified leaves, with columns indexed by the case above. All branches terminate within sixteen positions of the indicated cycle, counting repetitions and skips.
\[
 \begin{array}{cc|rrrr}
 s&h_0&0&1&2&3\\\hline
 0&0&1&50&50&51\\
 0&1&1&10&21&7\\
 1&0&1&19&24&21\\
 1&1&9&18&28&20
 \end{array}
\]
For example, in case 0 with $h_0=s=0$ the initial tensor suffices. The supplementary program \texttt{check\_squares.py} implements this recurrence. A second implementation, \texttt{confirm\_squares.py}, reconstructs the Bernstein coefficients from exact rational evaluation at interior nodes by interpolation. It obtains the same 331 leaves. This proves~\eqref{eq:scalar} for $a=2$.

\subsection{Linear Costs}\label{sec:med-row}
For $a=1$ we first rearrange the expression to preserve the cancellation at $x=1$. Subtract $2d+1$ from the left side of~\eqref{eq:scalar}, omitting its two terms involving $H$. Using $1-r=\lambda(1-u)$ and $1/(1-Pu)=1+Pu/(1-Pu)$ gives
\begin{align*}
 &r\big[By-1+Ps(1-y)(d+1)\big]+rd(\alpha-2+P)\\
 &\quad+\lambda(1-u)\left[(1-Ps)(z-1)+\frac{Pu(1-Ps)z}{1-Pu}-(z-\alpha d)_+\right]\\
 &\quad-dP\left[r-\frac{\lambda(1-u)u(1-Ps)}{1-Pu}\right].
\end{align*}
Here $(1+x)(\alpha-2+P)=X[Bv(1+x)-(1-P)]$ by $(1+x)A+xB-1=3x$ from Section~\ref{sec:comparison}. This form preserves the cancellation at $x=1$.

Use $T_j$ from Section~\ref{sec:square}, $A_+=3-2T_9(1)$, $B_-=2T_9(2)$, $B_+=2T_{10}(2)$, $P_\pm=B_\pm/2$ and $\alpha_+=A_++B_+vX$. In the last line use
\begin{align*}
 r-\frac{\lambda(1-u)u(1-Ps)}{1-Pu}
 &\ge r-\frac{\lambda(1-u)u(1-P_-s)}{1-P_+u}\\
 &=1-\lambda+\lambda u\frac{(1-P_+)u+P_-s(1-u)}{1-P_+u}\ge0,
\end{align*}
and replace its outside factor $P$ by $P_-$. In the first line substitute the identity for $(1+x)(\alpha-2+P)$ above. In the first two lines replace $B,P$ by $B_+,P_+$ except that the numerator $1-Ps$ uses $P_-$, as does the factor $1-Ps$ multiplying $z-1$ if $z\ge1$. For $z\le1$ the latter factor uses $P_+$. These choices all increase the bound. Use $i(z-\alpha_+d)$ with $i=0,1$ as lower bounds on $(z-\alpha d)_+$, use $h_0(H-d)$ for $h(d)$ with both $h_0=0,1$, and use $B_-$ on the right.

Clear the residual right side minus the resulting upper bound by the factor $(1+x)(1-D)E(1-P_+u)$. This gives two polynomials indexed by $i$. In case 0 the polynomials coincide. The square for $(X,u)$ is covered by the two substitutions
\[
 (X,u)=(T,TU)\qquad\text{and}\qquad (X,u)=(TU,U),\qquad 0\le T,U\le1 .
\]
Use precisely the coefficient conversion and bisection recurrence in Section~\ref{sec:square}, with variables $(T,v,D,U,w)$ in place of $(x,v,D,u,w)$. Each leaf has at least one polynomial with all coefficients nonnegative. The numbers of leaves, in pairs for the two substitutions in order, are
\[
 \begin{array}{cc|rrrr}
 s&h_0&0&1&2&3\\\hline
 0&0&(1,1)&(207,100)&(260,100)&(47,1)\\
 0&1&(1,1)&(16,12)&(16,12)&(16,12)\\
 1&0&(1,1)&(7,1)&(7,1)&(1,1)\\
 1&1&(1,1)&(16,12)&(16,12)&(19,14)
 \end{array}
\]
All branches terminate within 22 cycle positions. The program \texttt{check\_median.py} reproduces these counts. This proves~\eqref{eq:scalar} for $a=1$ and completes the proof of Lemma~\ref{lem:scalar}.

\section{Dynamic Programming on the Portal Hierarchy}\label{sec:portaldp}
Consider the graph of Section~\ref{sec:applications}. The portals of a part and those of its parent form a \emph{bag}. We also use a bag for each terminal and its incident portals, and a two-vertex bag for each added leaf. A bag tree with an empty root can accommodate several connected components. We need only the following properties. Each edge has both ends in some bag, the bags containing any given vertex form a nonempty connected subtree, and each demand or candidate label belongs to one bag containing its vertex. In particular, auxiliary vertices are never candidate centers.

Let $N$ count the vertices, edges and labels in this appendix. We are given $O(N)$ bags of size at most $w+1$. We first give a direct dynamic program that is useful for rational inputs, and then show how to avoid a polynomial overhead for the two counts.

\begin{lemma}\label{lem:tw}
Given the above bags, we can deterministically find a $(1+\delta)$-approximation in time $(\log(2N)/\delta)^{O(w+1)}N^{O(1)}$, up to polynomial factors in the input bit length.
\end{lemma}
\begin{proof}
We first balance the hierarchy so that a distance estimate undergoes only logarithmically many rounding steps.

\paragraph{A shallow tree.}
For clarity we give the balancing argument. Contract an edge when a bag is contained in its neighbor, retaining the larger bag. There are now at most $N+1$ bags, since each nonroot bag introduces at least one new vertex. Replace high-degree nodes by trees of copies of their bags to obtain maximum degree three with $O(N)$ nodes. Assign each label to one bag containing its vertex. By inserting copies and attaching leaves we may arrange maximum degree three and at most one label per node.

Recursively split this tree into connected subtrees, each with at most two edges to the outside. To split a subtree take a centroid, a node whose removal leaves components of size at most half. If there are two outside edges, use instead the node on the path between their inside endpoints closest to the centroid. Make this node the root of the recursive piece and recurse on its remaining components. Each component inherits at most one outside edge and acquires one new edge leaving it. A component of size more than half must be the branch toward the old centroid, with no inherited outside edge. The very next split there is a centroid split. Thus the new depth is $O(\log(2N))$ and the branching is at most three.

At the new node keep the original bag of the split node and include the intersections across the at most two edges leaving its recursive piece. This multiplies bag size by at most three. The three properties above still hold. Indeed, a vertex occurring both inside and outside a piece occurs in an intersection on its boundary by connectedness in the original tree. If it occurs in two child pieces it belongs to the separating split bag. If it occurs in a child and on a boundary edge of the parent, then it is in the child boundary intersection as well. These observations give connectedness by induction. The original bags still cover every edge and every assigned label.

\paragraph{Inside and outside distances.}
Use global graph distances, denoted by $D$. For each bag $B_v$ store two vectors on its vertices. The inside vector gives distances to the nearest chosen site with label in the subtree of $v$. The outside vector uses the complementary labels. An empty set gives infinity. They are computed by passing a vector $q$ at an adjacent bag $B_u$ to a vertex $x$ of $B_v$ via
\begin{equation}\label{eq:message}
 \min_{y\in B_u}\{D(x,y)+q(y)\}.
\end{equation}
For the inside vector take the minimum over messages from all children and the local site if chosen. For the outside vector of a child take the minimum at the parent over its outside vector, the sibling messages and the local chosen site, then pass this minimum to the child. Set the root outside vector to infinity. The formula is exact before rounding. A path to a site on the other side of a tree edge meets the separating bag, since all graph edges are covered and vertex occurrences are connected. Conversely every term is a valid upper bound by the triangle inequality.

At a demand label take the smaller of the two entries for its vertex. The local choice is to serve at this distance or omit, and at a site label it is to open or stay closed. A table entry for the two vectors and two subtree counts stores the minimum total cost. For each choice at the node, enumerate the child entries, check the vector equations just given and add their counts and costs to the local contribution. At the root require at most $k$ openings and service $m$. For any set of chosen sites, the inward equations determine all inside vectors and the outward equations then determine all outside vectors. Thus local consistency suffices.

\paragraph{Rounding the messages.}
Write $P_G$ for the optimum in the portal graph, including the leaf lengths. When the optimum is finite and positive, guess $R$ between its $a$th root and twice that value by trying each positive demand--site distance times powers of two up to $2n$. Zero cost is tested separately. Let $H_0$ be the depth of the new tree and $K=10(H_0+2)$. The computation of a single distance by the preceding equations follows a path up and then down the tree with at most $K$ vector operations. Round after each operation, including local distances. Use zero, infinity and the positive levels
\[
 \tau(1+\gamma)^i,\qquad
 \tau=\frac{\delta R}{100nK},\qquad
 \gamma=\frac{\delta}{100K},\qquad i=0,1,\ldots
\]
through the first level at least $4R$. Round upward and send larger values to infinity. There are $O(\gamma^{-1}\log(4R/\tau))$ finite levels.

The rounded estimates always dominate the true ones. To bound the increase, follow an exact shortest path to a chosen site for a demand of the comparison solution. At each separating bag use a vertex on that path in~\eqref{eq:message}. Any finite step before truncation increases a value $s$ to at most $(1+\gamma)s+\tau$. By induction, after $j\le K$ operations an exact path segment of length $s$ has estimate at most $(1+\gamma)^j(s+j\tau)$. All such segments have length at most $R$, so the bound is below $4R$ and no relevant term is truncated. With $P_G$ the optimum in this graph, Minkowski's inequality bounds the $a$th root of the computed cost by
\begin{align*}
 (1+\gamma)^K(P_G^{1/a}+n^{1/a}K\tau)
 &\le e^{\delta/100}(1+\delta/50)P_G^{1/a}\\
 &\le (1+\delta)^{1/a}P_G^{1/a}.
\end{align*}
The table can only improve on this rounded comparison. Evaluate the recovered sites in the true metric and take the best answer over guesses. Failure to find any finite answer detects infeasibility when zero cost was excluded.

The number of vector entries per bag is $O(w+1)$ and the degree is bounded. The two counts add only a polynomial factor. The rounded levels are rational of polynomial encoding length for fixed $\delta$. This proves the lemma.
\end{proof}

\subsection{Combining the Counts in Near-Linear Time}\label{sec:fasttw}
The direct program keeps an exact count of both centers and inliers. Combining two such tables can take quadratic time even for a single count. In Section~\ref{sec:merge} the subproblems were independent once we fixed the counts. Here a point can be served by a center outside its part. To round interpolated solutions we will preserve the distances at the portals through which such assignments pass.

\begin{theorem}\label{thm:fasttw}
Given the above bags, we can deterministically find a $(1+\eps)$-approximation using $N(\log(2N)/\eps)^{O(w+1)}$ operations in the arithmetic model of Section~\ref{sec:fast}.
\end{theorem}
\begin{proof}
Take $\delta=\eps/1000$. We retain the rounded inside and outside vectors of Lemma~\ref{lem:tw}. First we describe the distance computations, then the tables and their reconstruction.

\paragraph{Obtaining local distances.}
Balance the resulting tree as in Lemma~\ref{lem:tw}, computing subtree sizes and the path projection by traversals taking linear time per recursion depth. Replace each node with three children by two copies of its bag to obtain a binary tree. Keep the local label at just one copy. Write $H$ for the number of levels and $b$ for the largest bag size, so $H=O(\log(2N))$ and $b=O(w+1)$.

For each graph edge assign its length to a bag containing its endpoints. Such bags can be found by sorting the pairs listed inside the bags and merging with the edge list. For each directed tree edge compute the distance matrix on the intersection of its bags, restricted to graph edges assigned on the sending side. To compute a message take all-pairs shortest paths in the sending bag using its assigned edges and the other incoming matrices. Every excursion to one of those sides enters and leaves through its intersection. Conversely, each finite matrix entry expands into an actual walk. Two passes suffice. Distances within the union of adjacent bags follow by the same calculation on their union with the other incoming messages. These give every distance needed in~\eqref{eq:message}, in $O(b^3 N)$ work beyond sorting and balancing. Also compute a nearest candidate site for every vertex in a component containing a site by one multisource shortest-path computation.

Use the first edge threshold at which the $k$ largest components containing sites can cover $m$ demands, as in Section~\ref{sec:fastnets}. If the threshold is $r_0>0$, we have $r_0\le P_G^{1/a}\le n^{1/a}N r_0$. Trying dyadic multiples of $r_0$ therefore gives $O(\log(2N))$ guesses for $R$. Threshold zero detects zero cost. Failure even with all edges detects infeasibility.

\paragraph{Tables.}
Fix a guess $R$ and use the distance grid of Lemma~\ref{lem:tw}. Add a grid of cost levels as in~\eqref{eq:costlevel}, with first positive level $\delta R^a/(1000N)$ and multiplicative increment $\delta/(1000(H+1))$. Stop at the first level at least $4R^a$. For each pair of boundary vectors and each cost level form an array indexed by desired service, storing the fewest openings. At a node use all compatible vector transitions of Lemma~\ref{lem:tw} whose local cost plus the child levels fits the level. For each transition convolve the stored child arrays, shifting for the local service and openings, then take the pointwise minimum. For a target below the local service use child indices zero. The finite domain, if nonempty, is a prefix starting at zero, since service can be reduced without affecting the vectors. Ignore empty arrays.

Apply~\eqref{eq:cap} to each resulting array, replacing the surcharge $25$ by
\[
 J=3bH+1 .
\]
Thus each stored array is within $J+1$ of a convex function. A comparison solution can always use the ordinary transitions. For a correct guess, its final cost level is at most
\[
 \exp(\delta/1000)\big((1+\delta)P_G+\delta R^a/1000\big)
 \le (1+2\delta)P_G .
\]
Indeed the distance grid accounts for the factor $1+\delta$, and only the at most $N$ positive local demand costs can require the additive cost rounding. Also $R^a\le4P_G$. Choose a least root level allowing service $m$ with at most $k$ openings and the prescribed infinite outside vector.

\paragraph{Reconstruction one level at a time.}
We explain why the interpolation can be rounded even though the solutions on two sides of a tree edge use each other's sites. Start with probability one at the chosen root entry. At the beginning of each level we have a distribution on entries at each of its nodes. Expand each entry to one ordinary transition or to two transitions in the proportions given by its hull segment. As in Section~\ref{sec:merge} an interpolation decreases the expected number of openings by at least $J$ times its incoming probability. It preserves the two boundary vectors of that entry.

For a transition use the following three quantities in the reduction.
\begin{align*}
 &\text{local openings}+\sum_{\rm children}\text{stored openings},\\
 &\text{local service}+\sum_{\rm children}\text{requested service},\\
 &\text{local cost}+\sum_{\rm children}\text{cost level}.
\end{align*}
Use the linear algebra argument of Lemma~\ref{lem:mix} on all nodes of this level, preserving the sums of their expectations and keeping only positive transitions from the respective supports. At most three nodes now have more than one transition. Call them fractional. Send the resulting marginal distributions on entries to the children and continue. The total number of transitions in excess of one per node after each reduction is at most three, so each child receives at most four entries.

By summing over levels, the expected local service is at least $m$ and the expected sum of local costs is at most the root level. For openings the same argument gives the root count minus the total interpolation savings. Until an interpolation occurs every node has just one transition. Hence either the reconstruction is integral, or the first interpolation has probability one and the total expected local openings are at most $k-J$.

\paragraph{Restoring assignments across fractional bags.}
Open the local sites prescribed at nodes with a single transition. Ignore fractional local openings. Instead, at each fractional node open a nearest candidate for every vertex of its bag that can reach a candidate. There are at most $3bH$ such openings over the whole tree. They are needed only if interpolation occurred. Consequently at most $k$ sites are opened.

At a node with a single transition, every served demand can reach an opened site within its recorded distance. To see this, trace a finite estimate through the minima in~\eqref{eq:message}. Across an edge with two integral endpoints, the prescribed vectors agree. Indeed the child received the single entry specified by the parent, and the child expanded it only into transitions with those same boundary vectors. If the trace ends locally, the prescribed site is open. If it first meets a fractional bag, the relevant vector entry at a vertex $v$ of that bag is at least the distance from $v$ to a nearest candidate. We have opened such a candidate, so we may stop there. This works in both directions along a tree edge.

For completeness, a finite vector entry used in this argument always bounds the distance to some candidate, even if its transition was later discarded. Before any reductions, we can expand a root entry by choosing either supporting transition at every interpolation and continuing recursively. This gives a consistent full system of vector equations, since interpolation mixes entries with the same two vectors. Every transition retained during reconstruction belongs to at least one such expansion. The vector equations in a full system have the claimed property by induction on the inside computation and then on the outside computation. The trace above follows these same acyclic dependencies up to its first fractional bag.

At a fractional demand node the nearest candidate at its vertex costs no more than any of its finite service choices. Give it the fractional service of its retained distribution. Among these demands serve the cheapest ones up to the floor of their total fractional service. Their cost is at most the corresponding fractional cost. Since all other service is integral, we serve at least $m$ demands overall. A final multisource shortest-path computation gives the actual assignments.

\paragraph{Time.}
For each compatible tuple of cost levels and vectors the child arrays have integer entries at most the number of site labels in the respective subtrees. Each array has length at most one plus the number of demand labels there. At any depth these lengths sum to $O(N)$ for fixed states. Theorem 3 of~\cite{BC} therefore costs $\widetilde O((J+1)N)$ per depth and state tuple. The number of tuples is $(\log(2N)/\delta)^{O(w+1)}$. Witnesses for the constantly many entries needed at each node can be recovered by scanning possible transitions and splits of the service count. This has the same total bound, as does the reduction at each depth. Taking the best feasible answer over the guesses proves the theorem.
\end{proof}

\end{document}